\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Unconditional high-energy arithmetic quantum unique ergodicity for SL(d) newforms of varying squarefree level and of d-th-power-free level in prime dimension},
  pdfauthor={Qian Peng and Peiwei Wu}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ComplexField}{\mathbb C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\slie}{\mathfrak{sl}}
\newcommand{\hQ}{\mathfrak h_{\Q}}
\newcommand{\hC}{\mathfrak h_{\ComplexField}}
\newcommand{\bQ}{\mathfrak b_{\Q}}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Sympl}{Sp}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dist}{dist}
\newtheorem{theorem}{Theorem}
\newtheorem*{corollary}{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\allowdisplaybreaks[2]
\title{Unconditional high-energy arithmetic quantum unique ergodicity for $\mathrm{SL}_d$ newforms of varying squarefree level and of $d$-th-power-free level in prime dimension}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove uniform tightness and high-energy arithmetic quantum unique ergodicity for spherical cuspidal
newforms of every squarefree level on congruence quotients of $\mathrm{SL}_d(\mathbb R)$ for $d\ge 4$. In
prime dimension we obtain both conclusions for every $d$-th-power-free level. The number of prime divisors
may tend to infinity, and every fixed prime may eventually divide the level. We work with exact conductor
and trivial central character, projecting squared mass to the space of unimodular lattices. A uniform power
bound for the lower tail of the first minimum follows from a separate supply of unramified or nonresonant
primes of bounded exponent at each parabolic rank. For arbitrary bounded exponents, every vague limit at
high energy is a multiple of Haar probability. This conclusion allows exceptions of unrestricted depth
subject to a counting bound on the exceptional primes. The identification uses a spherical radial equation
at the real place and counts of arithmetic returns to shrinking sets of planes.
At a ramified prime $p$ a rank $k$ can have zero height displacement exactly when $d\mid k v_p(N)$.
We construct escaping functions satisfying the ramified identities at these resonances and prove that they
have nonzero constant terms.
\end{abstract}

\tableofcontents

\section{Results and conventions}\label{sec:1}

Let $d\ge4$ and set
\[
 G=\SL_d(\R),\qquad \Gamma=\SL_d(\Z),\qquad K=\SO(d),\qquad
 X=\Gamma\backslash G .
\]
Write $m_X$ for invariant probability. Our lattices are row lattices $\Lambda=\Z^d g$. For a matrix of
positive determinant put $[A]=(\det A)^{-1/d}A$. At level $N$ the group
\[
 \Gamma_0(N)=\{\gamma\in\Gamma:\gamma_{dj}\equiv0\pmod N\ (1\le j<d)\}
\]
stabilizes the line of the last row modulo $N$. Give $X_0(N)=\Gamma_0(N)\backslash G$ its invariant
probability $m_N$. Let $\pi_N:X_0(N)\to X$ forget the line.

We take norm-one spherical cuspidal $\GL_d$ newforms over $\Q$ with trivial central character. In the real
model $f$ is right $K$-invariant and is a joint eigenfunction of the central differential operators
of~\S~1.4. At each prime $p$ the local vector lies on the new line at the exact conductor exponent
$e=e(p)=v_p(N)$ of the representation. At $e=0$ we use all spherical Hecke equations. Write $E=E(f)$ for the
eigenvalue of $D_2$ in~\S~1.4. We study the probability
\[
 \nu_f=(\pi_N)_*(|f|^2m_N).
\]
The spatial statement on $X/K$ follows by projection. The first successive minimum of $\Lambda$ is denoted
by $\ell_1$. By high energy we mean $E\to+\infty$ with no relation imposed between $E$ and $N$.

\subsubsection*{Two conditions on the levels}
Fix $b\ge1$ and $0<\eta<1$. All threshold and counting constants below are uniform over the family of
levels. A cut is a rank $1\le k<d$. Unless a condition specifies otherwise, the exponents at the remaining
primes are unrestricted.

\begin{description}
\item[(S)] For each cut $k$ and every sufficiently large real $P$, at least $P^\eta$ primes in $[\sqrt P,P]$ satisfy
\[
 e=0\qquad\text{or}\qquad 1\le e\le b,\quad d\nmid ek.
\]
The primes can depend on the cut and the level.
\item[(B)] Fix an absolute $L\ge1$ for which Linnik's least-prime bound in a reduced class modulo $u$ is $O(u^L)$~\cite{Linnik}. For some constant $C$ and all $Y\ge2$ require
\[
 \#\{p\le Y:e(p)>b\}\le C Y^{1/(4L)} .
\]
The bound $b$ here can be enlarged independently of (S). The exceptional set may vary, and depths there can
be arbitrary.
\end{description}

\begin{theorem}[Uniform tightness]\label{thm:tight}
Under (S) there are $C,\beta>0$, independent of level and energy in the family, such that
\[
 \nu_f\{\ell_1<r\}\le C r^\beta\qquad(0<r\le1).
\]
In particular the probabilities are uniformly tight and every fixed positive power of $\log^+(1/\ell_1)$ is
uniformly integrable.
\end{theorem}

\begin{theorem}[High-energy equidistribution]\label{thm:que}
Under (S) and (B), along every sequence with $E\to+\infty$ one has $\nu_f\Rightarrow m_X$. The ordered trace
frame limits defined in~\S~7.2 are also Haar probabilities.
\end{theorem}

\begin{theorem}[Surviving mass]\label{thm:survive}
Under (B) alone, every vague limit of $\nu_f$ as $E\to+\infty$ equals $\lambda m_X$ for some
$0\le\lambda\le1$. The ordered trace frames have the same assertion with the same surviving mass on the
corresponding subsequence.
\end{theorem}

Here vague convergence is tested on continuous compactly supported functions. We write $c$ for the
coefficient of Haar probability in the spatial limit and $\lambda$ for the total mass of the corresponding
limiting lift. The proof gives $c=\lambda$ in Theorem~3 and $\lambda=c=1$ in Theorem~2. In estimates we
also use $c,C$ for positive constants, which can change from line to line.

\begin{corollary}\label{cor:levels}
Theorems~1 and~2 apply to all squarefree levels for every $d\ge4$, and to all $d$-th-power-free levels when
$d\ge4$ is prime. More generally they apply when the positive exponents are bounded and relatively prime to
$d$.
\end{corollary}

\begin{proof}
If $(e,d)=1$, then $d\mid ek$ would imply $d\mid k$. Thus every prime qualifies at every cut. The ordinary
prime number theorem gives $\gg P/\log P$ primes in the window. In the squarefree case take $b=1$, and in
prime dimension the exponents $1,\ldots,d-1$ all qualify. Condition (B) has no exceptions in either case.
\end{proof}

For instance take the product of all primes up to a growing cutoff. Then $\omega(N)$, the number of distinct
prime factors, tends to infinity, and no fixed prime remains unramified. In prime dimension one can
independently prescribe each exponent between $1$ and $d-1$. One may also allow arbitrary positive exponents
on a fixed sequence of primes growing at least geometrically, with exponent one at all other primes in the
product. The exceptional count is then $O(\log Y)$, so both conditions still hold. Different cuts can use
different sets of primes.

Squaring the product changes just one cut in dimension four. For $d=4$ and $e=2$, a line whose
top coordinates have common valuation $\ell$ (capped at $e$) shifts the logarithmic height at
rank $k$ by $(4\ell-2k)\log p/[k(4-k)]$, by~\eqref{eq:5.R}. This never vanishes at $k=1,3$.
At $k=2$ it vanishes for $\ell=1$. Every fixed prime window eventually consists entirely of such
resonant primes. Thus (B) holds with $b=2$ while (S) fails at the middle cut. Theorem~3 still
identifies any mass that remains. Section~15.1 shows how both label distributions can concentrate
on zero shifts with norm one. Section~15.4 gives a different obstruction at unbounded depth.

\paragraph{Related work.}
Our \href{https://doi.org/10.5281/zenodo.25870138}{fixed-level work on $\SL_d$} treats arbitrary compact
types on a single congruence quotient using signed boundary estimates, cone counts, entropy and symplectic
compression. Our \href{https://doi.org/10.5281/zenodo.25869479}{work on $\SL_3$ at cube-free level}
uses ramified incidence and equality of marginals as the level varies. Here we obtain estimates uniform
in the level for spherical newforms in dimension $d\ge4$. We allow the prime supply to vary with the cut
and treat the additional obstruction from two blocks of equal dimension. We give the arguments needed
here without assuming the results of either paper.

\subsubsection*{Structure of the proof}
\paragraph{How much mass remains?}
For each form, the tail estimate of Section~2 lets us maximize over heights and cuts in Section~5. The preliminary estimate may depend on the form. At the maximizing cut, (S) supplies either enough ramified reversals
with nonzero shifts or enough unramified equations. In the first case the equality of the other
label marginals lets us sum the tilted norms in~\S~5.2. In the second, a signed boundary
estimate controls adjoints, and the separated translates in~\S\S~5--6 force a contradiction.
This bounds the maximum uniformly and proves Theorem~1 without a high-energy limit.

\paragraph{Which measure survives?}
Under (B), normalize a nonzero limit and fix its momentum as in~\S~7.2. A rational plane alone
forgets scale. Sections~7.3--7.6 retain its primitive exterior vector and use a radial equation
to rule out the finite lists of rational planes that arise in~\S~13. Sections~8--11 bound returns
to shrinking cones and obtain a unipotent symmetry. For equal blocks the first digit supplies
a strict saving, except for a conjugate pair of planes where we choose inert primes.
Sections~12--14 then identify Haar probability. Restoring the mass, including the zero case,
gives Theorem~3. Theorem~1 then gives full mass in Theorem~2.

\paragraph{A shortcut under (S).}
For Theorem~2 we can shorten the exclusion of rational lists. For column dimension
$l$ use the cut $d-l$ and the two alternatives below. The first uses the two marginals
in~\eqref{eq:8.6}. The second uses the marked vector of~\S~8.1 in the exact, $\sigma=0$ case
of~\S\S~3--6. This replaces~\S\S~7.3--7.6. The cone estimate still uses (B).
No estimate towards the Ramanujan conjecture enters the proof.

\paragraph{Notation.}
We write $\Lambda$ for a row lattice, $\Lambda(z)$ for the local generating polynomial
of~\S~1.3 and $\Lambda$ in the momentum coordinates of~\S~7.2 for the ordered diagonal spectrum.

\subsubsection*{Stabilizing the exponents}
Given a sequence, pass diagonally to a subsequence on which at each fixed prime the exponents are eventually
a fixed nonnegative integer or tend to infinity. These are the stabilized exponents, with infinity allowed.
Call a prime \emph{good} if its exponent is zero, and \emph{ramified} if its exponent is positive. Condition
(B) passes to the stabilized data by testing each finite initial interval. In the identification argument it
would suffice that every stabilized subsequence satisfy such a bound with its own constants.

For Theorem~2 one can omit~\S\S~7.3--7.6. In fact, under (S), for each $k$ at least one of the following holds.
\begin{enumerate}
\item Infinitely many fixed primes have finite positive stabilized $e$ with $d\nmid ek$.
\item For arbitrarily large $P$ there are at least $P^\eta$ stabilized good primes in $[\sqrt P,P]$.
\end{enumerate}
Inspect one fixed interval at a time. Membership in each of the finitely many relevant categories
stabilizes. If the first option fails, all sufficiently large intervals get their supply from good primes.
Section~6 excludes equivariant finite lists of proper rational subspaces under these alternatives using the
limit laws of~\S~8. The
passage to a weak limit always uses fixed correspondences of finite degree.

\subsection{Lines, hyperplanes and exact conductor}\label{sec:1.1}

For $q=p^e$ with $e>0$ attach to a frame $\Lambda$ a free rank-one summand $L$ of $\Lambda/q\Lambda$.
Equivalently take a primitive row modulo units. A hyperplane $H$ is the kernel of a primitive column modulo
units. At all primes dividing $N$ use the product of the uniform line probabilities. This is precisely the
measure on $X_0(N)$ over $m_X$. Elementary elimination over local rings, lifting the resulting shears and
the Chinese remainder theorem give transitivity of $\SL_d(\Z)$ on the label lists, with the asserted
stabilizer. Signed switches and pair-unit scalings are products of shears, as follows from the three
parameters $u,-1/u,u$ in alternating shears. In this notation $f$ is a finite array $F$ with norm squared
averaged over its labels. Pulling the array to $G$ uses coefficients in the moving row basis. In particular
a change from $g$ to $\gamma g$ changes a row label to $L\gamma^{-1}$.

More explicitly, for a unit $u$ in a local coefficient ring, the product of the upper, lower and upper
elementary shears with these parameters in a coordinate pair is
\[
 \begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix}.
\]
Multiplication by the inverse of this product for $u=1$ gives $\diag(u,u^{-1})$. A primitive row has a unit
pivot. Move it to the last place, clear the other entries and adjust the pivot by a pair scaling. A shear in
one local factor lifts to a single integral shear trivial in the other factors. This proves the assertion
about the cover, including its uniform conditional measures. The array convention is
\[
 \begin{gathered}
 F(\gamma g,(L_p\gamma^{-1})_p)=F(g,(L_p)_p),\\
 \int_X \operatorname{Av}_{(L_p)} |F(g,(L_p)_p)|^2\,dm_X(g)=1.
\end{gathered}
\]

Use the generic newform theorem of Jacquet, Piatetski-Shapiro and Shalika~\cite{JPSS} with Jacquet's
correction~\cite{Jacquet}. The fixed space for the last-row mirabolic congruence subgroup has dimension
one at the conductor and vanishes at every lower exponent. The dimension at the conductor is also the
case $j=0$ of Reeder's fixed-space formula~\cite{Reeder} stated in~\S~15.2. Cuspidal $\GL_d$ factors are
generic by the global Whittaker expansion and local factorization~\cite{Shalika}. A central unit adjusts
the last entry of the row, so the statement at the
conductor gives the full $K_0$ line with this central character. Thus for each $e>0$ the array has mean
zero on the lifts of each line modulo $p^{e-1}$, the reduction at $e=1$ being a singleton. This average is
the preceding compact projection with the other variables fixed.

To see the projection explicitly, let $K_1(p^j)$ fix the last coordinate row modulo $p^j$ and let
$K_0(p^j)$ fix its projective class, with both
groups equal to $\GL_d(\Z_p)$ at $j=0$. An element of $K_0(p^j)$ has last row congruent to a unit times the
last coordinate row. Dividing by this central unit gives an element of $K_1(p^j)$. This proves equality of
the two fixed spaces for trivial central character. The orbit of any lift under the preceding stabilizer is
the whole reduction fiber by the same pivot elimination, with shears congruent to the identity at the
preceding modulus when $j\ge2$. Averaging over the stabilizer thus gives the asserted zero sum.

It is the conductor of the representation that excludes oldforms. Even a vector of least level $N$ is
excluded if its representation has smaller conductor. The zero sum alone is weaker. For example, in an
unramified generic representation with trivial central character the $K_0(1)$- and $K_0(p)$-fixed spaces
have dimensions $1$ and $d$ by Reeder's formula. The orthogonal complement of the former in the latter
has dimension $d-1$ and satisfies the zero sum. An unchanged pullback from lower level has the same
projected density at every multiple level. Fixed energy also fails the hypothesis of Theorem~2.

Let $\Lambda_L$ be the preimage of $L$. The reversal $\mathcal R_p$ takes
\[
(\Lambda,L)\longmapsto \bigl(q^{-(d-1)/d}\Lambda_L,\ H=q\Lambda/q\Lambda_L\bigr)
\]
with the same real scaling on the label. The inverse takes the hyperplane preimage and divides lengths by
$q^{1/d}$, since the two preimages compose to $q\Lambda$. This is an isomorphism between the two marked
spaces. It preserves probability by equality of the label counts and local left invariance. At the other
primes use inclusion before real scaling, an isomorphism there. Distinct-prime operations commute by
localization. In an adapted basis the forward matrix is $T=\diag(q,\ldots,q,1)$. Conjugation $u\mapsto
TuT^{-1}$ carries the line stabilizer onto the hyperplane
stabilizer. Indeed the bottom-left block is divided by $q$ and the upper-right block is multiplied by $q$.
Thus the translated vector spans the hyperplane fixed line. In adelic terms, rational left invariance
identifies evaluation at $[T]^{-1}g$ with translation on the finite right by $T$. This is the direction from
the line function to its expression on the hyperplane cover. The away factors preserve the standard labels.
Positive real scalar normalization acts trivially. The real component description follows by taking a basis
of the rational lattice specified by the finite factors and using integral lifting of the labels, since
local level groups have all unit determinants.

\begin{lemma}[Incidence isometry]
Write $I$ for the incidence sum from lines to hyperplanes and $P_e$ for subtraction of the mean on the last
reduction fiber. Put
\[
J=q^{-(d-2)/2} I P_e .
\]
With uniform probability on both label sets, $J$ is a contraction, unitary between the two last-fiber
mean-zero spaces, with each entry bounded in modulus by $q^{-(d-2)/2}$.
\end{lemma}

\begin{proof}
Lift line functions to unit-invariant functions on primitive vectors, extended by zero, and take the finite
Fourier transform with kernel $q^{-d/2} \exp(2\pi i x\cdot y/q)$. For $e\ge 2$ the lift of a mean-zero
function sums to zero above each vector of the preceding modulus. For $e=1$ its total sum is zero. Hence
its transform vanishes off primitive columns. The transform has the analogous zero means by inversion and
vanishing of the original on nonprimitive vectors. Summation over the units in each line gives
\[
q\,\ind_{x\cdot y\equiv 0\bmod q} - (q/p)\,\ind_{x\cdot y\equiv 0\bmod(q/p)} .
\]
The second term drops out by the fiber sums. The first term, multiplied by $q^{-d/2}$, gives exactly the
normalization in $J$. Each line has $q-q/p$ primitive generators and the same count holds on the column
side. Plancherel therefore gives the isometry in the averaged norms. Fourier inversion gives surjectivity,
since reflection acts trivially on unit-invariant functions. For general inputs the entry bound follows by
subtracting an average of zeros and ones. Incidence commutes with change of lattice basis and with coprime
transports.
\end{proof}

Applying $J$ at a fixed frame is a finite sum of compact translates giving a hyperplane-fixed vector in the
same local representation. It has norm one globally by the lemma. The image and the function transported by
$\mathcal R_p$ have identical factors away from $p$ and have their $p$-components in the same
one-dimensional fixed space. This gives, with a scalar $\varepsilon_p$ of modulus one,
\begin{equation}
F(x,L)=\varepsilon_p (J_p F)(y,H),\qquad (y,H)=\mathcal R_p(x,L).
\tag{1.R}\label{eq:1.R}
\end{equation}
Other labels are understood after transport. The relation is valid after applying $J$ at any other selected
primes and after a common linear packet operation at infinity. In particular summing out one prime gives the
same marginal on all other labels in the two models. The two labels at the same prime are related by
reversal. Independence of those labels would give a different law.

\subsection{Correspondences at an unramified prime}\label{sec:1.2}

For $p$ not dividing $N$, a type $a_1\ge \cdots \ge a_d$ consists of the row lattices of that elementary
type at $p$ and standard elsewhere, with determinant $p^{\sum a_i}$. Take a rational basis matrix $A$ of
each with this determinant. Its entries and inverse are integral away from $p$. Evaluate at $[A]g$ with
every other label transported by $A^{-1}$ on rows. Representatives differing by left $\Gamma$ give identical
evaluations. Scalars $pI$ act trivially on the projective labels. Multiple local specifications give a
unique global lattice by intersection after clearing denominators. The two projections of a correspondence
are finite covers, with equal lifted Haar measures by local left translation. Adjunction is reversal and
composition counts lattice chains. The product of two local lists commutes by dualizing the finite abelian
endpoint quotient after clearing common scalars, which exchanges the two subquotients. Distinct primes
commute by primary decomposition. All these sums are bounded and normal. There is no progression condition
depending on $N$.

Put
\[
D(a)=\sum_{i<j}(a_i-a_j),\qquad \rho(a)=D(a)/2.
\]
Write $C_p(a)$ for the sum with coefficient $p^{-\rho(a)}$ per lattice. Scalar shifts of $a$ are immaterial.
Define $G_p(n,r)$ to be zero outside $0\le r\le n$ and otherwise the Gaussian coefficient counting
$r$-planes. Counting ordered independent rows and dividing by the number of bases gives
\[
G_p(n,r)=\prod_{i=0}^{r-1}\frac{p^{n-i}-1}{p^{r-i}-1}\asymp_d p^{r(n-r)}\qquad(n\le d).
\]
Let the distinct exponents have multiplicities $b_1,\ldots,b_l$ in descending order. Put
$F_n=\prod_{i=1}^n(1-p^{-i}), F_0=1$. The exact number of local row lattices is
\begin{equation}
p^{D(a)} F_d \bigg/ \prod_{j=1}^{l} F_{b_j}.
\tag{1.1}\label{eq:1.1}
\end{equation}
For $T=\diag(p^{a_i})$, the stabilizer of the rows of $T$ in $\GL_d(\Z_p)$ acting on the right is given by
$T u T^{-1}$ integral invertible. Thus $u_{ij}$ is divisible by $p^{\max(0,a_j-a_i)}$. At the first digit
this is an upper block parabolic. If $r_0$ is the number of pairs $i<j$ with unequal exponents, its index
is $p^{r_0} F_d/ \prod F_{b_j}$, by counting invertible diagonal blocks and the unrestricted entries above
them. Each further required digit is independent because invertibility is already decided. They contribute a
factor $p^{D(a)-r_0}$. This proves~\eqref{eq:1.1}, including the all-equal case. Unit determinant factors
can be absorbed by diagonal units in the stabilizer, so restricting the compact changes to $\SL$ does not
change the index. In particular using $\GL_d(\Z_p)$ here imposes no density of rational units. At fixed
determinant representatives the global basis change is integral of determinant one. The same argument in
each Levi block gives the counts in~\S~3.

For a partition $a$ with nonnegative entries put
\[
|a|=\sum_i a_i,\quad n(a)=\sum_i(i-1)a_i,\quad 2n(a)=(d-1)|a|-D(a).
\]
The number $f_p(a)$ of complete index-$p$ flags in the group of type $a$ is comparable to $p^{n(a)}$ for
bounded $|a|$. Explicitly $f_p(0)=1$. For each positive entry $j$, in descending order, let $r(j)$ be the
last position of its equal block. Let $a[j]$ shorten entry $j$ by one and sort. Then
\begin{equation}
f_p(a)=\sum_{a_j>0} p^{j-1} f_p(a[j]),\qquad n(a)-n(a[j])=r(j)-1.
\tag{1.2}\label{eq:1.2}
\end{equation}
In fact maximal subgroups are kernels of nonzero maps to the prime field modulo scalars. Normalize the last
nonzero coordinate $j$ to $1$. Earlier cyclic generators have order at least that of generator $j$, so
subtracting suitable multiples of $j$ kills all their images by a group automorphism. This proves the kernel
type. Sorting puts the shortened entry at the end of its old block, proving the difference formula. Each
summand costs at most the claimed upper power by induction. Taking the last positive entry at each stage
attains the lower power with coefficient one. The choice count uses $j$ and the exponent difference uses
$r(j)$, which can be different.

For a fixed list of integral step types $a(t)$ with endpoint $c$, every path refines in exactly $\prod
f_p(a(t))$ ways to complete flags. Refinements of distinct paths are disjoint, since the intermediate sizes
are prescribed. Thus path multiplicity is at most
\begin{equation}
\frac{f_p(c)}{\prod_t f_p(a(t))}\ll p^{n(c)-\sum_t n(a(t))}=p^{\sum_t \rho(a(t))-\rho(c)}.
\tag{1.3}\label{eq:1.3}
\end{equation}
Here $|c|$ is the sum of the cleared step sizes. Dividing by the flag counts of the steps is essential. For
example a step of integral type $(2,1,\ldots,1,0)$ costs $n=(d-1)(d-2)/2$. Multiplication by all step
weights gives $O(p^{-\rho(c)})$ per endpoint. This also proves bounded product coefficients for any bounded
list of normalized types, including inverses after clearing. There are boundedly many final types. For later
use the partial flags of a given block pattern cost the first-digit index in~\eqref{eq:1.1}, not the
complete flags in~\eqref{eq:1.2}.

\subsection{Spherical parameters}\label{sec:1.3}

Let $T_s$ be the elementary $C_p(1^{s},0^{d-s})$, with $T_0=T_d=I, T_s^*=T_{d-s}$. Its weight is
$p^{-s(d-s)/2}$. Here the superscripts inside $C_p$ denote repetition. The spherical algebra is generated by
these with scalar translations inverted. For example form a partition by adding its columns. Their product
has that top type with positive coefficient and lower types in dominance order by the minor inequalities for
products. Induct at fixed total size. Thus elementary scalar equations suffice when given.

For the eigenvalues $\lambda_s$ of the $T_s$ define the multiset $\alpha$ by
\[
\Lambda(z)=\sum_{s=0}^d\lambda_s z^s=\prod_{i=1}^d(1+\alpha_i z),\qquad R=\max_i|\alpha_i|.
\]
The product of the $\alpha_i$ is $1$. The multiset is invariant under reciprocal conjugation by adjunction.
Thus $R\ge 1$ also bounds inverse moduli, with no assertion that $R$ is one. Here $\alpha_i$ are the factors
in $\Lambda$, so its zeros are $-1/\alpha_i$. By~\eqref{eq:1.1} and the elementary monic root bound $R\le
p^C$. The same arguments hold on any finite-norm marked vector with the same equations.

\subsection{The real operators}\label{sec:1.4}

Let $\mathfrak{g}$ be the trace-zero real matrices, with symmetric and skew subspaces $\mathfrak
p,\mathfrak k$. Use the Frobenius metric and orthonormal bases $\mathcal S$ and $\mathcal Z$ of these two
spaces. Write $R_v$
for differentiation at $g\exp(tv)$. Identify $\mathfrak{g}$ with its dual by the nondegenerate trace
pairing, using Lebesgue measures in orthonormal coordinates (the identification flips the skew sign). For
$j=2,\ldots,d$ take the polynomial $p_j(\xi)=\tr(\xi^j)$, replace each linear factor $\tr(\xi v)$ by
$-iR_v$, and symmetrize the order of the factors. This defines $D_j$ independently of the polynomial
expression by linearity on symmetric tensors. These operators commute with all $R_v$ by differentiation of
conjugation invariance, are formally self-adjoint by reversal of the symmetrized products, and have the
indicated real principal symbols. The trace form has positive sign on symmetric matrices and negative sign
on skew matrices. In particular
\[
D_2=-\sum_{S\in\mathcal S} R_S^2+\sum_{Z\in\mathcal Z} R_Z^2.
\]
These choices fix the joint Maass convention. Changes by lower order central terms give the same eigenvector
condition. On spherical functions these are invariant operators on $G/K$ with the indicated horizontal
symbols. The compact Casimir $-\sum_{Z\in\mathcal Z} R_Z^2$ acts by $\kappa=0$. If $D_2 f=E f$, the full elliptic sum
$-\sum_{v\in\mathcal S\cup\mathcal Z} R_v^2$ acts by $E+2\kappa$. On a fixed type divergence of the Laplace energy is
equivalently $E\to +\infty$.

We record the domain details. If a smooth $L^2$ vector $u$ has this full elliptic sum in $L^2$,
integrating against $\chi^2u$ on compact supports bounds $\sum\|\chi R_v u\|_2^2$ by twice the
product of the two $L^2$ norms plus a constant times $\sum\|(R_v\chi)u\|_2^2$, by integration by
parts and absorption. Use cutoffs equal to one on increasing distance balls, with bounded derivatives
tending uniformly to zero, in the quotient of the left-invariant metric. Closed balls are compact, as
bounded-length paths lift with matrix and inverse norms bounded exponentially by length, by the differential
inequality along a path. Lipschitz radial cutoffs suffice by smooth approximation in local charts. Passing
to the limit gives finite energy and its exact integral identity. Hence $E$ is real and the squared full
gradient norm of $f$ is $E+2\kappa$. Every ordered right derivative of $f$ is also in $L^2$. Induct on
order, since $D_2$ commutes with the derivatives and compact differentiations of an order-$r$ word can be
moved to the right by Lie brackets. Thus the full elliptic sum on these words is a finite combination of
words of the same order on $f$. The same integration argument applies to each word. This also proves that
all $D_j$ eigenvalues are real, by moving one derivative at a time between $L^2$ words with these cutoffs.

In particular, writing $\mathcal D=-\sum_{v\in\mathcal S\cup\mathcal Z}R_v^2$, the induction uses
\[
 \mathcal D R_{v_1}\cdots R_{v_j} f
 = E R_{v_1}\cdots R_{v_j}f
 -2\sum_{Z\in\mathcal Z} R_Z^2 R_{v_1}\cdots R_{v_j} f .
\]
Every term in the last sum is a linear combination of words of length $j$ on $f$ after commuting the two
compact derivatives to the right and using $R_Z f=0$. Thus applying the energy estimate at order $j$ gives
all derivatives at order $j+1$.

\section{Geometry of a marked gap}\label{sec:2}

Mark a primitive rank $k$ sublattice of the unimodular lattice $\Lambda$, with $1\le k<d$, and put $m=d-k$.
In coordinates adapted to its real span write the frame, up to orthogonal changes, as
\[
\begin{pmatrix} I_m&u\\0&I_k\end{pmatrix}\begin{pmatrix}a&0\\0&b\end{pmatrix}.
\]
The bottom lattice $B$ has basis $b$ and the projected upper lattice $A$ has basis $a$. Allow simultaneous
positive rescaling of $a,b$, usually taking $\det a\det b=1$. We can orient the two bases with positive
determinants and account for the two orientations of the mark by a fixed multiplier. One may equivalently
keep the ambient rotation and divide by its compact block redundancy. The variable $u$ ranges over the real
$m$ by $k$ matrices modulo the integral matrices on the base, with corresponding permutations of the labels.
Define
\[
D=\frac{\ell_1(A)}{\ell_k(B)}=\frac{\text{minimum length in } A}{\text{last successive minimum in } B}.
\]
The last minimum is the least radius of a closed ball centered at zero containing $k$ independent vectors.
If $D>1$ the mark is unique as an
unoriented sublattice, since all rows outside the mark have length at least $\ell_1(A)>\ell_k(B)$, and
primitivity recovers the mark from its span. The stabilizer in $\Gamma$ of the oriented mark has diagonal
blocks $\SL_m(\Z), \SL_k(\Z)$ and integral upper translations, by integral basis completion. Therefore
unfolding on $D>T\ge 1$ gives bounded multiplicity, independent of $T$. The volume element in these
variables, up to a constant, is
\[
\Delta^{-1}\,du\,dh,\qquad \Delta=\frac{(\det a)^k}{(\det b)^m},
\]
where $dh$ is Haar measure on the two linear groups modulo common scale, with an additional compact rotation
probability understood, dividing by the block redundancy. Indeed conjugation on the translations has
Jacobian $\Delta$, so this is left invariant on the block triangular group. Together with right compact
invariance this determines the quotient volume, as that triangular group is transitive on the symmetric
space.

Here are useful elementary lattice estimates. In dimension $l$ take a shortest primitive row, project away
from it, and repeat. The projected minimum is at least $(\sqrt3/2)$ times the removed length by reducing the
parallel component modulo the row. Lift the recursively chosen basis, reducing the coefficients in the
orthogonalized directions successively to absolute value at most $1/2$ of the corresponding lengths. These
rows form a basis by primitivity at each step. The orthogonalized lengths $h_i$ satisfy $h_{i+1} \ge
(\sqrt3/2)h_i$, so the first $i$ basis rows have norms $O_l(h_i)$. Conversely any $i$ independent vectors
include one outside the first $i-1$ directions and hence one of length $\ge h_i$. Thus $h_i$ and the $i$-th
minimum $\ell_i$ are comparable. The volume is comparable to the product of the minima, and the inverse
basis has norm $O_l(1/\ell_1)$ by triangular inversion. This also proves the following facts.

\begin{enumerate}
\item At $\ell_1\ge r, 0<r\le 1$, a unimodular frame has a representative and inverse of norms $\le C
r^{-C}$. A right exponential chart of radius $c r^C$ is injective, by conjugating any identification into
the integral matrices. There are coverings by at most $C(r\varepsilon)^{-C}$ sets of diameter $\varepsilon$
for $0<\varepsilon<1$, by subdivision in these representatives. These sets can be taken inside local
product charts with the same polynomial bounds by taking a finer mesh. This proves compactness on a lower
bound for the minimum.

\item The least covolume of a primitive rank $i$ sublattice is comparable to $\ell_1\cdots\ell_i$. Indeed
use the basis estimate in that sublattice for the lower bound and saturate $i$ shortest independent vectors
for the upper bound. This covolume is the length of its primitive decomposable vector in the $i$-th exterior
power. More generally every nonzero integral exterior vector has length $\ge c_l\ell_1\cdots\ell_i$ in that
lattice, by the triangular orthogonalization and bounded inverse of the unit triangular factor (or by the
least singular value of the exterior power).

\item When $\ell_{k+1}/\ell_k$ is large, saturate the $k$ short independent vectors. Its last minimum is
$\ell_k$. Reduce the parallel component of a lift of a shortest projected vector in a bounded fundamental
parallelepiped of the mark of radius $O_d(\ell_k)$. It follows that $D\ge c_d\ell_{k+1}/\ell_k$. If no $D$
exceeds $T$, all adjacent ratios are $O_d(T)$, so $\ell_1\ge c_d T^{-(d-1)/2}$, by the volume estimate. This
uses every rank of the exterior-power filtration, including $k=2$ for $d=4$.
\end{enumerate}

Equivalently mark the rational $m$-dimensional column space $R$ annihilated by the bottom rows before
multiplying by $g$. A rational change of basis matrix $A$ acts on this space by $R\mapsto AR$. The reference
column space is the first $m$ coordinates. The marked space has counting fibers over $X$. Use the two
orientations of a mark with half weight each, so the reference stabilizer has determinant-one diagonal
blocks. It has unrestricted integral upper translations. In a branch choose an adapted upper block
triangular basis by taking the projected lattice and bottom intersection first and then lifting. Thus one
can use reference-preserving matrices in the marked calculation, with both block determinants of the form
$p^i$ with $i\in\Z$.

\subsection{An individual tail estimate}\label{sec:2.1}

Write $E_f$ for the unweighted pullback of $f$ to the marked space, with the actual measure just described.
Its squared norm on $D>T\ge 1$ is the mass of the gap event at this cut. For each form we need only
\begin{equation}
\|\ind_{D>T} E_f\|^2\ll_f T^{-1/2}.
\tag{2.0}\label{eq:2.0}
\end{equation}
Subtract the mean over the unipotent torus. In reduced bases a derivative in this torus is a right
derivative with coefficient $a^{-1} (du) b$, up to an orthogonal conjugation, of norm $O(1/D)$. One can do
this on the principal $N$ cover, keeping all the translates in the averaged array. On it the zero
coefficient vanishes on each sheet by cuspidality. Unfolding the period cell with the normalized average
gives the original integral because the array norm is periodic at period one. Nonzero torus frequencies
have squared length at least $(2\pi/N)^2$. Thus the torus Poincar\'e inequality gives, for the
orthonormal basis $\mathcal B$ of $\mathfrak g$,
\[
 \|\ind_{D>T}E_f\|^2
 \ll_d \frac{N^2}{T^2}\sum_{v\in\mathcal B}\|R_v f\|_{L^2(m_N)}^2 .
\]
The derivative bound is uniform in the torus coordinate and the restriction $D>T$ depends only
on the diagonal blocks. Dropping it after this estimate costs at most the multiplicity of the
gap region. Section~1.4 bounds the right side by $O_d(N^2 E/T^2)$, giving~\eqref{eq:2.0}
for $T\ge1$. Only attainment of the maximum below uses this form-dependent bound.

\subsection{A height for comparing the cuts}\label{sec:2.2}

In addition to $D$ use
\[
y=\frac{(\det a)^{1/m}}{(\det b)^{1/k}}.
\]
With total volume one, $\log y=-d\log(\det b)/(km)$. Put $S_k(t)$ equal to the squared marked norm of $E_f$
on $D>1, \log y\ge t$. Take $S(t)$ to be the maximum over cuts $k$ for this one form for $t\ge0$. Use the
same section measures throughout. These functions are continuous by the relative scale integration and the
finite number of cuts. Every $S_k(t)$ is at most one by uniqueness of the gap mark.

Let $h_j=-\log(\ell_1\cdots\ell_j)$ for the ambient successive minima, $h_0=0$. We have $h_d=O_d(1)$. Put
$f_j=j(d-j)/d$, including zero at the ends. For $D>1, h_k=f_k\log y+O_d(1)$ and
\[
2h_k-h_{k-1}-h_{k+1}=\log(\ell_{k+1}/\ell_k)=\log D+O_d(1).
\]
Indeed the first $k$ minima are those of $B$. A lift of a shortest projected vector can be reduced modulo
$B$ to have parallel part of length $O_d(\ell_k)$. This proves the second comparison. Conversely a large
adjacent ratio gives a $D>1$ mark with the same comparisons, by Section~2.

Maximize $h_j/f_j$ over interior ranks and call the maximum $L$. Since
$2f_j-f_{j-1}-f_{j+1}=2/d$, the logarithmic gap at a maximizing rank is at least $2L/d-O_d(1)$.
An occurrence in $S_k(t)$ gives $L\ge t-O_d(1)$. Summing~\eqref{eq:2.0} over the possible maximizing
ranks therefore gives $S(t)=O_f(e^{-t/d})$.

We also need to control a mark near the boundary $D=1$ at large height. Choose $0<c_1<1/4$
so that $2c_1(f_{k-1}+f_{k+1})<1/d$ for every cut and take $0<c_0<1/d$. For large $u$,
\begin{equation}
\big\|\ind_{\{1<D\le\exp(c_0 u),\ \log y\ge u\}} E_f\big\|^2\le C_d S((1+c_1)u).
\tag{2.1}\label{eq:2.1}
\end{equation}
Indeed if $L\le(1+2c_1)u$, the second difference at $k$ gives
$\log D\ge(2/d-2c_1(f_{k-1}+f_{k+1}))u-O_d(1)>c_0u$.
Otherwise the maximizing rank gives a gap mark with $\log y\ge(1+c_1)u$, absorbing the bounded
error in $c_1u$. Unfold over these ranks. Both restrictions on the left are independent of the
translation torus coordinate.

\section{Parabolic operators at a good prime}\label{sec:3}

The calculation has two inputs. For Theorem~1 the pullback $E_f$ on all marks is locally square
integrable and its equations hold as finite sums, with the level labels permuted at every move.
For the second alternative of~\S~1 we use a finite-norm marked section. Section~8.1 constructs it
directly from limiting Gram measures, independently of this calculation. In that application
evaluation incorporates the square root of a density. In both cases we use only composition,
change of variables for squared norms and finite-index counting over the same group $\Gamma$.

\subsection{Levi moves and the integral projection}\label{sec:3.1}

Here and in~\S~4 fix one reference mark. Denote the upper radical by $n(u)$ and the block diagonal Levi by
$\diag(R,S)$. At $p$ use the local group of upper block matrices with block determinants in $p^{\Z}$, and
the compact group of integral radical and determinant-one integral diagonal blocks. These compact factors
suffice by~\eqref{eq:1.1}. We describe explicitly the unitary space in which to remove and restore radical
invariance.

Allow smaller open compact conditions $J$ in this compact group. Restrict the arithmetic stabilizer of~\S~2
by that $p$-condition, and multiply the measure of its fundamental set by $\vol(J)$, with the first compact
group of volume one. Pullbacks are isometric inclusions, by reduction surjectivity and residue lifting for
the radical. Complete the increasing union over shrinking principal conditions. The arithmetic stabilizer is
dense in the compact group. Rational parabolic elements integral with integral inverse outside $p$, with the
indicated positive $p$-power block determinants, are dense in the local group. Indeed the diagonal powers
are available and compact special linear changes and radical digits approximate the remaining lattice data
by elimination and scaling. Equivalently use elementary shears with parameters in $\Z[1/p]$ and the diagonal
powers.

For a rational move $r$ let $U_r$ act by evaluation at $[r]g$, including the density transport if present,
times
\[
p^{-(ik-jm)/2}\qquad\text{for }\det R=p^i,\quad\det S=p^j.
\]
To check unitarity, on vectors fixed by $J$ take the output subgroup $J'=r^{-1} J r$, shrinking $J$ first
so that both groups are integral. The corresponding arithmetic subgroups are conjugate, since all other
compact and level conditions are preserved. The conjugation $J' \mapsto J$ multiplies volume by
$p^{-ik+jm}$, from $u\mapsto R u S^{-1}$ over $\Q_p$, the special linear factors being unimodular with
conjugation preserving Haar. Thus the squared norm before normalization changes by
$\vol(J')/\vol(J)=p^{ik-jm}$. This proves the assertion, independently of shrinking. Products obey $U_r
U_s=U_{sr}$.
Continuity on the dense union follows from invariance under small open groups, giving the local unitary
action in this order. A common scalar $pI$ acts trivially. The fixed space for the original compact group is
exactly the original space, by finite averaging at each smaller normal level. Cutoffs invariant by the
original arithmetic group act by multiplication throughout. This construction uses a dense union of spaces
with smaller compact conditions, so no single nonintegral move has been treated as a globally defined map of
the original quotient.

First impose only invariance under the compact Levi. Write $P$ for orthogonal projection to integral radical
invariance, which commutes with the compact Levi. By the spectral theorem for the additive group of $p$-adic
matrices, the radical has a projection measure with characters $u\mapsto \chi(\tr(Fu))$, where $F$ is a
matrix with $k$ rows and $m$ columns over $\Q_p$ and $\chi$ of conductor $\Z_p$. Equivalently diagonalize
the finite abelian groups between smaller and larger radical lattices and take the consistent projections.
$P$ keeps integral $F$. Under $U_{\diag(R,S)}$ a character $F$ goes to $S^{-1} F R$ by conjugation. The
statements about characters hold for spectral projections, without a pure point assumption. In particular
the projection for integral support is used on the whole space before restricting it to compact Levi fixed
vectors. Individual character projections need not preserve those fixed vectors.

On the compact Levi fixed space put

\begin{itemize}
\item $A_i$ equal to the sum of $U_{\diag(R,I)}$ for upper row sublattices of elementary index $p^i$ with
coefficient $p^{-i(m-i)/2}$.

\item $C_j$ equal to the sum of $U_{\diag(I,S)}$ for bottom row superlattices of elementary relative index
$p^j$ with coefficient $p^{-j(k-j)/2}$.
\end{itemize}

Here $C_j$ is local block notation, distinct from $C_p(a)$. Compact changes of the chosen bases on the left
act trivially on the evaluated vector. The sums preserve compact Levi invariance. They commute, including
with their uncompressed adjoints, by lattice counts as in~\S~1. For adjunction, on compact-fixed pairings
each branch of a double coset has the same pairing, and inversion has the same degree by~\eqref{eq:1.1}. The
norm of each sum is bounded by $p^C$. Each preserves integral support by the character rule. We use the same
letters on the integral space. There
\[
\begin{gathered}
 Z=A_m=C_k,\quad L=Z^*,\quad LZ=I,\quad ZL=\ind_{\{p\mid F\}},\\
 X_i=A_i^*=L A_{m-i},\qquad Y_j=C_j^*=L C_{k-j}.
\end{gathered}
\]
Indeed before compression $Z$ is unitary and multiplies the character by $p$. The reverse elementary list is
the complementary list scaled by $Z^{-1}$. For instance on the upper factor inverting an elementary matrix
of index $p^i$ and multiplying it by $p$ gives the complementary index $p^{m-i}$. Compress by $P$ at the
end. All the $X_i,Y_j$ commute by adjunction of the commuting forward restrictions. Index zero means
identity. Since $Z$ multiplies characters by $p$, the orthogonal projection $Q_{p,j}=Z_p^j L_p^j$ keeps
precisely $p^j\mid F_p$. This also follows from the full-space identity $Z^j P Z^{-j}$ before restricting
back.

At different primes use the same construction with the finitely many extra compact conditions imposed
together. To clarify the discrete determinant issue, a dilation at $p$ is generally a diagonal unit at a
different prime $l$ and need not have block determinants one there. It normalizes the integral compact
kernel at $l$ and all the radical lattices $l^j$ times the integral one. In detail $Q_{l,j}$ averages over
$l^{-j}$ times the radical lattice, which on the original level means the fractional translations $n(u/l^j)$
modulo integral period, entry by entry. Conjugating by the $p$-dilation permutes these residues since $p$ is
a unit modulo $l^j$. This proves commutation with $Z_p$ and by adjunction with $L_p$. Two enlarged radical
averages commute directly by addition. This argument needs no independent approximation of local unit
determinants. All these projections commute with $D$ and $y$ cutoffs, since radical translations leave both
unchanged. The zero character is included at every level.

We distinguish the operator $Z_p$ at $p$ from the ring $\Z_p$ of $p$-adic integers.
To check the projection formula directly, let $\chi$ be trivial on $\Z_p$ and nontrivial on $p^{-1}\Z_p$.
The integral of $\chi(\tr(Fu))$ over $p^{-j}\operatorname{Mat}_{m,k}(\Z_p)$ with Haar probability is $1$ if
$p^j\mid F$ and $0$ otherwise, by translating by a matrix on which the character is nontrivial in the second
case. On the original compact-fixed space this average is a finite sum over residue classes. This
description also applies to sections with the density transport of~\S~8.1.

\subsection{Decomposition of the elementary correspondences}\label{sec:3.2}

On the marked space the transported $T_s$ is exactly
\begin{equation}
T_s=\sum_{i+j=s}Y_j A_i.
\tag{3.1}\label{eq:3.1}
\end{equation}
To check this, choose upper and bottom sublattice bases $R,S$ of elementary indices $p^i,p^j$. The
admissible upper right blocks $w$ modulo rows of $S$ are the maps from the projected sublattice modulo $p$
times the original upper lattice to the bottom quotient. There are $p^{(m-i)j}$ of them. They are precisely
$R u$ modulo rows of $S$ for integral $p$-adic $u$. Indeed the map is arbitrary on the reduction of the $R$
rows, of dimension $m-i$, and vanishes on the relations. Take integral representatives. Their changes by
integral bottom rows are basis changes, including transport on the labels. In $Y_j A_i$, after the two Levi
evaluations the output projection averages over $u$, hence over exactly these blocks with equal weights.
There is no intermediate loss because $A_i$ preserves integral support. The per-branch exponent is
\[
-\frac{i(m-i)}2-\frac{j(k-j)}2-\frac{ik-jm}2-(m-i)j=-\frac{s(d-s)}2.
\]
This proves the identity, also for a transported mark by the adapted lists of~\S~2. All formulas may
alternatively be read on ordinary Fourier coefficients on the real period-$N$ torus. The average just
computed is why replacing the integral projection by two independent intermediate projections on arbitrary
rational arrays would require justification.

For clarity about these transports, every rational parabolic move just used acts at the level primes by a
bijection of the projective labels, including for fractional radical moves. On the dense union in~\S~3.1 the
smaller arithmetic subgroups impose only the auxiliary $p$-condition on the base lattice. Their elements
retain the ordinary label action. Equivariance of the array under the full arithmetic stabilizer therefore
gives invariance under the small compact conditions used to extend the normalized action. In the finite
residue calculation for a different prime $l$, conjugation gives the indicated residue permutation up to
integral translations, which act trivially with transport included. This avoids any assertion that a prime
in the window has trivial reduction modulo $N$.

\subsection{Polynomial consequences for the spherical system}\label{sec:3.3}

Let $v$ have $T_s$ eigenvalues $\lambda_s$ for all $s$. Write $Y(z)=\sum Y_j z^j$ and let $D_i(Y)$ be the
$i$-th coefficient of the formal series $\Lambda(z)/Y(z)$. Here $D_i(Y)$ is a polynomial in backward
operators, unrelated to the real differential operators. Solving~\eqref{eq:3.1} from the left gives
\begin{equation}
\begin{aligned}
 A_i v&=D_i(Y)v &&(0\le i\le d,\ A_i=0\ \text{for } i>m),\\
 X_i v&=L D_{m-i}(Y)v &&(0\le i\le m).
\end{aligned}
\tag{3.2}\label{eq:3.2}
\end{equation}
Indeed use $D_0=1$ and $D_i=\lambda_i- \sum_{1\le j\le\min(k,i)} Y_j D_{i-j}$. In the commutative
polynomial ring of backward generators modulo the ideal annihilating $v$,
\begin{equation}
\begin{gathered}
 D(z)Y(z)=\Lambda(z),\qquad D(z)=\sum_{i=0}^m D_i(Y)z^i,\\
 D_m(Y)L=1,\qquad X_i=L D_{m-i}(Y).
\end{gathered}
\tag{3.3}\label{eq:3.3}
\end{equation}
For the equality involving the leading coefficient use $D_m(Y)v=Zv$ and $LZ=I$. No backward operator has
been moved past a forward one in the triangular substitution.

The following monic annihilators on $v$ include repeated roots. Use $e_j$ for elementary symmetric functions.
\begin{equation}
\begin{aligned}
 Y_j&:\quad\prod_{|I|=k}(x-e_j(\alpha_I)),\\
 X_i&:\quad\prod_{|I|=m}(x-e_i((1/\alpha)_I)).
\end{aligned}
\tag{3.4}\label{eq:3.4}
\end{equation}
For $L=Y_k$ these roots are the $k$-fold products. To prove both identities take independent lists
$\beta_1,\ldots,\beta_m$ and $\gamma_1,\ldots,\gamma_k$. Form the first product
in~\eqref{eq:3.4} on their union. Its coefficients are symmetric in the union and evaluation
at $e_j(\gamma)$ kills the factor indexed by the second list. By separate symmetry and algebraic
independence this is an identity in the elementary functions of the two lists. Substitute
$D_i(Y),Y_j$ using~\eqref{eq:3.3}. For the second product take reciprocals and evaluate at
\[
 e_i(\beta_1^{-1},\ldots,\beta_m^{-1})=\frac{e_{m-i}(\beta)}{e_m(\beta)} .
\]
Both top elementary functions are units after substitution since their product is one.
The quotient becomes $X_i$. These polynomial identities hold even in a quotient ring with nilpotents.

For each generator of positive index $i$ the operator divided by $R^i$ therefore has a monic annihilator of
degree at most $h=d\cdot 2^d$ with bounded coefficients. For $L$ before division the constant term has
modulus one since the list of products has product one. All its coefficients are bounded by $2^h R^{kh}$.

\section{The boundary estimate with signs}\label{sec:4}

\begin{lemma}[Signed boundary estimate]
For a family $T_i=Y_i$ of size $n=k$ or $T_i=X_i$ of size $n=m$, on the integral space we have
\begin{equation}
\|T_i^*v\|^2\le\|T_i v\|^2+C_d\sum_{0\le j<i}\|T_j^*v\|^2.
\tag{4.1}\label{eq:4.1}
\end{equation}
\end{lemma}
\begin{proof}
Before compression the operator underlying $T_i$ sums over elementary index $p^i$ sublattices, using bottom
lattices for $Y$ and dual upper lattices for $X$. In the latter case use $R\mapsto R^{-\top}$ on lattice
bases and the transposed character. It is normal, and its adjoint preserves integral support. Hence the
difference of the first two squared norms is exactly the lost squared norm of the uncompressed sublattice
sum on nonintegral characters.

Here is the pair expansion, including why the coefficients apply to arbitrary unitary transports. For any
lattice $E$ in the moving row space take $v(E)$ to be the unitary evaluation of $v$ at its basis, with
determinant fixed to the power of $p$ specified by the lattice. In the dual convention use the inverse
transpose. At an ambient spectral matrix $F$ (transposed in the dual case) this vector is supported where
$E\subset D_0$, with
\[
D_0=\{x\in\Q_p^n:xF\ \text{is integral}\}.
\]
This follows from the character rule of~\S~3. Use the projection measure of the radical to pair two such
vectors. A bounded weight in $F$ integrates against their complex spectral pairing. The quotient $D_0/pD_0$
is a finite-dimensional prime-field space, even with a kernel, by splitting off the $\Q_p$ kernel. The rank
of a lattice $B\subset D_0$ means the dimension of its image there, equivalently the rank of the map from
$B$ to the target modulo $p$.

Expand the lost squared norm at the standard intermediate lattice $B$, with input lattices $E,E'$ elementary
sublattices. The loss tests $B$ not contained in $D_0$. In the reverse form
\[
Q_j(\varphi)=\langle\varphi(\operatorname{rank} B)\,T_j^*v,T_j^*v\rangle
\]
at the standard $B$ use elementary enlargements as inputs and the indicated real rank multiplier. Both
expansions can be reindexed with the first input $E$ standard and the intermediate $B$ varying. Indeed
changing all lattices by the same right basis move $h$ applies the same unitary to both vectors and
transports $F$ to $h^{-1} F$, preserving all incidence and rank conditions. In the dual convention $h$
denotes the change of dual basis. The stabilizer acts transitively on the possible first neighbors, and also
on the reversed neighbors, with the same number by~\eqref{eq:1.1}. Thus after summing over the second
neighbor one can exchange fixed center and first input with no factor. This proves the reindexing of
spectral pairings, without a common real Fourier density assumption.

For a contributing pair put $I=E\cap E', S=E+ E'$. Both inputs are integral for the spectral matrix being
tested. We have
\[
pS\subset I,\quad [S:E]=[S:E']=[E:I]=[E':I]=p^l,\quad 2l\le n.
\]
Write $r$ for the rank of $I$. In the loss $B$ lies between $S$ and $p^{-1} I$, with $[B:S]=p^{i-l}$.
Multiplication by $p$ identifies the choices with $(i-l)$-spaces in $I/pS$. The integral choices are
precisely the subspaces in the kernel of the map to $D_0/pD_0$. The lost pair coefficient is therefore
\begin{equation}
p^{-i(n-i)}\big(G_p(n-2l,i-l)-G_p(n-2l-r,i-l)\big).
\tag{4.2}\label{eq:4.2}
\end{equation}
It vanishes for $l\ge i$ and is $O_d(p^{-l(n-l)})$ otherwise, since $i(n-i)-(i-l)(n-i-l)=l(n-l)$.

In the reverse form $Q_j(\varphi)$ we need $pS\subset B\subset I$ with codimension $j-l$ in $I$.
There are no choices for $l>j$. Otherwise put $M=n-2l$ and $u=M-(j-l)$. The number of
$u$-planes in $I/pS$ having image dimension $z$ under the rank $r$ map is
\[
 G_p(r,z)G_p(M-r,u-z)\,p^{z(M-r-u+z)} .
\]
Choose the image, the intersection with the kernel and a graph into the remaining kernel quotient.
At $l=j$ only the full plane occurs, giving coefficient $p^{-j(n-j)}\varphi(r)$. For $l<j$
the counts sum to $G_p(M,u)$. After multiplication by $p^{-j(n-j)}$ the resulting bound is
$O_d(\|\varphi\|_\infty p^{-l(n-l)})$.

Subtract $Q_j(\varphi_j)$ for $j$ descending from $\min(i-1,\lfloor n/2\rfloor)$ to $0$.
At $l=j$ take $\varphi_j(r)$ to be the remaining coefficient times $p^{j(n-j)}$.
Set it to zero for $r>n-2j$, which can matter at lower $l$. The bounds just proved give
$\|\varphi_j\|_\infty\le C_d$ by induction. Cancellation in every spectral pairing expresses
the loss as a sum of these signed forms. Only now apply
$|Q_j(\varphi_j)|\le\|\varphi_j\|_\infty\|T_j^*v\|^2$ to obtain~\eqref{eq:4.1}.
\end{proof}

\paragraph{Why a sign is needed.}
Take $(p,n,i,l,r)=(2,4,2,0,2)$. Of the $35$ two-planes just one lies in the kernel,
so~\eqref{eq:4.2} gives $34/16=17/8$. The preceding step of elimination, at $l=1$,
counts the lines outside a kernel in dimension two and divides by $2$, giving
$\varphi_1(1)=1$ and $\varphi_1(2)=3/2$. Of the $15$ hyperplanes, the three containing
the kernel have image rank one, and the other twelve have rank two. Thus the reverse term
contributes $(3+12\cdot 3/2)/8=21/8$. Cancellation forces $\varphi_0(2)=-1/2$.

\section{Localization and the large-root alternative}\label{sec:5}

Take $h=d\cdot 2^d$ as in~\S~3, $\varepsilon=\eta/(1000dh), \delta=\varepsilon/(100(b+1)d)$. Consider
\[
\max_{t\ge0} S(t)e^{F_0(t)},\qquad F_0(u)=\delta u-(1+u)^{7/8}.
\]
Section~2 gives attainment for every nonzero tail. Suppose the maximizing heights $t$ are
unbounded as the form varies. At each maximum choose a cut $k$ attaining $S(t)$. Put
\[
\sigma=\delta-\tfrac78(1+t)^{-1/8},\qquad P=\exp(t^{3/4}),\qquad w=\frac{t^{3/4}}{20d}.
\]
Here $\sigma=F_0'(t)$ and eventually $\delta/2\le\sigma\le\delta$.
Since $F_0''(u)=\tfrac{7}{64}(1+u)^{-9/8}>0$, maximality and Taylor's formula on
$t/3\le u\le3t$ give $S(u)/S(t)\le\exp(F_0(t)-F_0(u))$ and hence
\begin{equation}
\frac{S(u)}{S(t)}\le\exp\big(-\sigma(u-t)-c t^{-9/8}(u-t)^2\big).
\tag{5.1}\label{eq:5.1}
\end{equation}
For $v=f$ write
\[
F(v)=\ind_{\{D>1,\ t/2\le x\le 2t\}}\frac{\exp(\sigma(x-t)/2)}{\sqrt{S(t)}}E_v,\quad x=\log y.
\]
Two widths will be useful. Take $w'=t^{3/4}/(20d^2)$ and let $v_0$ be either $w$ or $w'$.
The squared norm on $u\le x<u+1$ is at most
\[
 e^{\sigma(u+1-t)} S(u)/S(t)
 \le \exp\big(\sigma-ct^{-9/8}(u-t)^2\big).
\]
Thus $\|F(f)\|=O(\sqrt t)$. Outside $|x-t|\le v_0$ the relevant strips satisfy
$|u-t|\ge v_0-1$. Since $t^{-9/8}v_0^2\asymp_d t^{3/8}$, their total norm is
$O(\exp(-c't^{3/8}))$. Inside, the squared norm is at least $1-S(t+v_0)/S(t)=1-o(1)$
by restricting to $t\le x\le t+v_0$ at the maximizing cut.
This central estimate absorbs powers of $t$. We will need stronger estimates at the two remote
cutoffs to absorb powers of $P$.

\subsection{Local identities after truncation}\label{sec:5.1}

Use good primes $\sqrt P\le p\le P$. Fixed polynomial identities in~\S~3 on $E_v$ continue to hold on
$F(v)$, with errors in norm $O_A(P^{-A})$ for every fixed $A$, after the substitutions
\begin{equation}
\begin{aligned}
 A_i&\mapsto p^{-\sigma i/(2m)} A_i,& X_i&\mapsto p^{\sigma i/(2m)} X_i,\\
 C_j&\mapsto p^{-\sigma j/(2k)} C_j,& Y_j&\mapsto p^{\sigma j/(2k)} Y_j,\\
 Z&\mapsto p^{-\sigma/2}Z,& L&\mapsto p^{\sigma/2}L.
\end{aligned}
\tag{5.2}\label{eq:5.2}
\end{equation}
Indeed each forward letter evaluates at $x$ increased by $(i/n) \log p$ for the corresponding block size
$n$. The reverse sign applies to its adjoint. A fixed word changes $x$ and $\log D$ by at most $C\log P$ by
elementary inclusions. Its norm, its absolute branch sum bound and the scalar coefficients used here are at
most $P^C$. For a branch evaluating at $x+\Delta x$, moving the exponential weight through evaluation
multiplies that branch by $\exp(-\sigma\Delta x/2)$. This gives the signs in~\eqref{eq:5.2}. Outside a
boundary neighborhood each comparison is either an exact identity or zero. In the neighborhood only retained
inputs within twice that width of a boundary are relevant. At the $x$ endpoints~\eqref{eq:5.1} saves
$\exp(-c t^{7/8})$ up to polynomial factors. At the $D$ boundary use~\eqref{eq:2.1} on unit strips
with~\eqref{eq:5.1} at $(1+c_1)u$. This saves $\exp(-c''t)$ after weighting, since $\sigma \ge \delta/2$.
Both savings absorb every fixed power of $P$. This proof uses no norm of the discarded input on $D\le 1$.
Further multiplication by any bounded number of letters preserves negligibility in the stated sense.

\subsection{Ramified reversals at the maximum}\label{sec:5.2}

For a primitive line generator $(z,w_0)$ in adapted coordinates let $\ell$ be the common valuation
of the upper entries $z$, capped at $e$. Exactly the multiples of $p^{e-\ell}$ kill $z$ modulo $p^e$,
so the line meets the bottom module in $p^\ell$ elements. The new bottom lattice contains $p^e B$
with index $p^\ell$ and has index $p^{ek-\ell}$ in $B$. The ambient index is $p^{e(d-1)}$,
leaving projected index $p^{e(d-1)-(ek-\ell)}$. Common normalization cancels in $y$.
Subtracting the two mean log indices gives
\begin{equation}
x_{\mathrm{target}}-x_{\mathrm{source}}=s\log p,\qquad s=\frac{d\ell-ek}{km}.
\tag{5.R}\label{eq:5.R}
\end{equation}
Indeed $s=(e(d-1)-(ek-\ell))/m-(ek-\ell)/k$. The inverse move has displacement $-s\log p$.
The lattice inclusions in the bottom and projected spaces bound the change factor of $D$ between
$p^{-e}$ and $p^e$. These formulas hold on transported marks even if the target loses its gap.
We have $|s|\le e$, and $|s|\ge1/(km)$ when $d\nmid ek$. Section~15.1 determines when
zero is attained.

For $t$ in the hypothetical sequence of unbounded maxima, let $u$ be $F(f)$ normalized to norm one. Mixed
line and hyperplane models of $u$ use $J$ on the indicated coordinates and have identical total norm. With
all other labels in any of these models,~\eqref{eq:1.R} for $u$ is the same equality with the factor
$p^{-\sigma s/2}$ on the right, up to an error of norm $O_A(P^{-A})$ for every fixed $A$.
Indeed the reversal preserves measure including the marks. Since $|s|\le e$ and
$0<\sigma\le\delta$, the edge multiplier $p^{-\sigma s/2}$ and its inverse are at most
$P^{\delta b/2}$ for $e\le b$. The cutoffs agree away from the boundary neighborhoods.
On a mismatch only the retained side contributes, already in its tilted norm. The remote
savings of~\S~5.1 absorb the multiplier in either direction, uniformly for $e\le b$.

Transporting a downward term to a larger unweighted tail would lose a power of $p$. We instead sum the
tilted squared norms. Suppose $n\ge P^\eta/2$ primes of the window are ramified primes satisfying (S) at
this cut. On $s>0$ the squared multiplier is at most $p^{-\sigma/(km)}=o(1)$ uniformly,
so the norm-one target gives line mass $o(1)$. For each such prime let $R_p$ be the event on
the hyperplane side where the inverse move has positive displacement exponent $\gamma=-s$. Put
\[
a_p=\ind_{R_p}\,p^{\sigma\gamma},\qquad W=\sum_p a_p
\]
on the all-hyperplane array. The variable $a_p$ is zero off $R_p$. The tilted equality gives $\int
a_p|u_{\mathrm{planes}}|^{2} \le 1+o(1)$, with the marked base and all label averages understood. At a
source in the mixed model with a line only at $p$, keep its negative shifts with $\sum_{l\ne p} a_l\le 4n$.
The marginal over the $p$-label equals that of the all-hyperplane model since both arrays have the
last-fiber zero means. The expectation of the sum over the other primes is at most $n(1+o(1))$. Markov's
inequality discards at most $1/4+o(1)$ of the squared mass, and the positive shifts cost $o(1)$. This
retains at least $1/2$ of the squared norm per $p$.

Now restrict to $|x-t|\le w'$. The narrower strip estimate of~\S~5 costs $o(1)$ in norm,
leaving squared mass at least $1/3$ per prime. Every retained source leaves this strip since
$\gamma \log p\ge t^{3/4}/(2d^2)$. At this target all the other $a_l$ are unchanged. The rational
inclusion at $p$ identifies both the mark and the labels integrally at $l$. The newly included $a_p$ is at
most $P^{\delta b}=o(n)$. Thus $W\le 5n$ at every used target. After change of variable and summing over
$p$, the retained squared norm is at most
\[
\int_{\{|x-t|>w',\, W\le 5n\}} W\,|u_{\mathrm{planes}}|^2+o(n)=o(n).
\]
Each prime has just one inverse. For $s=-\gamma$, squaring the multiplier gives exactly
$p^{\sigma\gamma}$, and Cauchy--Schwarz absorbs the negligible errors even after multiplication
by $P^{\delta b}$. The all-hyperplane array has the original $x$ marginal, so the integral is
$o(n)$ by the strip estimate and $W\le5n$. This contradicts the lower bound $n/3$.

Consequently under~(S) at least $P^\eta/2$ good primes must be available at an unbounded sequence of maxima.
We now exclude this possibility.

\subsection{A vector estimate and separated displacements}\label{sec:5.3}

We use the same argument in the two Hilbert spaces. In the cutoff setting assume $R\ge p^\varepsilon$. In
the finite-norm setting take any sequence of such primes tending to infinity, put $\sigma=0$ and use a
fixed unit marked vector with the good spherical equations. In each family of~\S~4 take the normalized
backward generators
\[
B_i=q^i T_i,\qquad q=p^{\sigma/(2n)}/R\le 1,\qquad B_0=I.
\]
In both settings $q$ tends to zero. Equation~\eqref{eq:4.1} and induction give, uniformly,
\begin{equation}
\|B_i^*u\|\le C_d\sum_{j\le i}q^{i-j}\|B_j u\|.
\tag{5.3}\label{eq:5.3}
\end{equation}
Consider a unit input $u$ on which each generator has the bounded monic recurrence of~\S~3, exact or with
the negligible errors of~\S~5.1. In the cutoff setting this can be $F(v)$ divided by its norm if the latter
is bounded below. For the finite input the recurrences apply directly.

All fixed words of backward generators acting on $u$ have bounded norm. Indeed take $M_*$ to be the largest
norm among monomials having each exponent less than its corresponding recurrence degree, including the empty
one. By commutation and monic reduction, applying any bounded number of extra letters on this list costs
$O(M_*)$ since $M_*\ge 1$. For a listed monomial $B_i V$,
\[
\|B_i V u\|^2\le\|V u\|\,\|B_i^*B_i V u\|\le C M_*\|V u\|.
\]
For a monomial of length $r$ the ratio of its norm to $M_*$ is at most $C_r M_*^{-2^{-r}}$. Indeed it is
$1/M_*$ for the empty word and the last estimate takes a square root at each step. At a maximizing monomial
this proves $M_*=O(1)$. This proof controls constants uniformly even at multiple polynomial roots.
Equation~\eqref{eq:5.3} also controls one additional adjoint on any such word.

Suppose now $u$ is concentrated in norm up to $o(1)$ on an $x$ interval $J$ of width $<(\log p)/(2d)$. This
holds for the central cutoff strip. For a fixed finite-norm input take $|x| \le (\log p)/(5d)$, using
continuity from below of its squared norm. For any fixed backward word $V, V u$ is concentrated up to $o(1)$
on $J$ translated forward by the sum of its positive displacements. Indeed for any output set $I$ in $x$,
\[
\|\ind_I B_i V u\|^2\le\|\ind_{I-(i/n)\log p}V u\|\,\|B_i^* B_i V u\|.
\]
This follows by moving the projection through the fixed shift. Iterate on the complement of the translated
interval, using the bounds just proved. For a single generator the translates for consecutive powers are
disjoint. Applying the monic relation on the highest translate gives $\| B_i^a u\|=o(1)$ for its
degree $a$. Descend to exponent one using
\[
\|B_i^j u\|^2\le\|B_i^{j-1}u\|\,\|B_i^* B_i^j u\|.
\]
If $B_i^j u$ has small norm, every further single backward letter on it has small norm by the same Cauchy
inequality and the bounded-word result. For the descent specifically,~\eqref{eq:5.3} on $B_i^{j-1}u$ has top
term $\| B_i^j u\|$ and all lower terms $O(q)$. Hence the inequality at $j-1$ gives the next small
norm, as long as $j\ge 2$. Consequently
\begin{equation}
\begin{gathered}
 \|V u\|=o(1)\quad\text{for every nonempty backward word }V,\\
 \|B_i^*u\|=o(1)\quad(i>0).
\end{gathered}
\tag{5.4}\label{eq:5.4}
\end{equation}
All these conclusions are along the hypothesized large primes. The bounded-word result alone holds also for
nonconcentrated unit inputs with the same recurrences.

\subsection{Exclusion of large roots}\label{sec:5.4}

Use $u=F(f)/\|F(f)\|$ at the tail maximum, or the exact unit marked input at $\sigma=0$.
Choose a parameter $\alpha_*$ with $|\alpha_*|=R$. Then $\Lambda(-1/\alpha_*)=0$.
Since $\lambda_0=1$, the triangle inequality gives $1\le\sum_{s=1}^d|\lambda_s|/R^s$.
Hence $|\lambda_s|/R^s\ge 1/d$ for some $1\le s\le d$. Divide~\eqref{eq:3.2} for this $s$,
twisted by~\eqref{eq:5.2}, by $R^s$. In $D_s(Y)$ the constant is $\lambda_s$ and the other terms after
division are bounded coefficients times nonempty normalized backward words by weighted homogeneity. The
left side for $s\le m$ is $p^{-\sigma s/m} B_s^* u$ in the $X$ family and for $s>m$ it is zero. This
contradicts~\eqref{eq:5.4}. Thus eventually every good prime in the maximizing window has
$R<p^\varepsilon$. In the finite-section setting there can be only finitely many exceptional good primes.

\section{Weighted residuals and tightness}\label{sec:6}

At the remaining good primes take the common monic polynomial for $L$ of~\S~3.3. Divide by its constant term
and in the maximum case make the substitution~\eqref{eq:5.2}. Let $u$ be the normalized $F(f)$ or the fixed
unit marked section. Pad degrees to $h$. In the window $\sqrt P\le p\le P$ we have
\begin{equation}
\begin{gathered}
 \sum_{i=0}^h b_{p,i} L_p^i u=r_p,\qquad b_{p,0}=1,\\
 |b_{p,i}|^2\le P^{\eta/3},\qquad \sup_p\|r_p\|=o(1).
\end{gathered}
\tag{6.1}\label{eq:6.1}
\end{equation}
Indeed the untwisted bound is $2^h p^{kh\varepsilon}$, and the tilt adds $p^{\sigma i/2}$, with the positive
sign. In the finite-norm case the error is zero. Take $J=[t-w,t+w]$ at the maximum and $|x| \le \log
P/(10d)$ in the finite-norm case. Both choices have mass $1-o(1)$ and width less than every $\log p$ in the
window.

Use the following adaptive weighting. It permits any bounded degree, supremum residual $o(1)$ on a unit
input, and maximum squared coefficient $o(L_0)$, where $L_0$ is the number of primes. It does not require a
bound on the unmodified Satake coefficients at discarded primes. Work with the commuting projections
$Q_{p,i}$ of~\S~3 and put
\[
W=\sum_{p,i}|b_{p,i}|^2 Q_{p,i}\ge L_0 I .
\]
On a joint label of divisibilities, $W$ adds just the squared coefficients selected by that
label. It commutes with height. Transporting the squared norm of $L_p^j u$ back to the input
keeps $Q_{p,j}$ and subtracts $j\log p$ from the output height, by $LZ=I$ and $Q_i=Z^iL^i$.
On $Q_{p,a}-Q_{p,a+1}$ with $a\ge j$, the output depth is $a-j$ at $p$ and unchanged elsewhere.
Writing $W'$ for the output weight, we get
\[
 W-W'=\sum_{a-j<i\le a}|b_{p,i}|^2
\]
with zero padding. On the limiting intersection of all $Q_{p,a}$ the shift is unitary,
infinite depth stays infinite and $W'=W$. Thus the loss is at most
$(h+1)\max |b_{p,i}|^2=o(L_0)$ by~\eqref{eq:6.1}, since $L_0\ge P^\eta/2$ in either window
after the finite exclusions in option 2. The reciprocal weights have ratio $1+o(1)$ uniformly.

Set $E_{p,i}=\ind_{J+i\log p}$. Isolate term $i$ in~\eqref{eq:6.1} on that band.
Cauchy--Schwarz gives
\[
\begin{aligned}
 |b_{p,i}|^2\|W^{-1/2}E_{p,i}L_p^i u\|^2
 &\le (h+1)\Big(\|W^{-1/2}E_{p,i}r_p\|^2\\
 &\qquad{}+\sum_{j\ne i}|b_{p,j}|^2
 \|W^{-1/2} E_{p,i}L_p^j u\|^2\Big).
\end{aligned}
\]
Sum over $p,i$. Transport back and replace the reciprocal output weight by the input weight.
Since $\sum_{p,j}|b_{p,j}|^2 W^{-1} Q_{p,j}=I$, the left side is
\[
 (1+o(1))\sum_{p,i}|b_{p,i}|^2\|W^{-1/2}Q_{p,i}\ind_J u\|^2
 =(1+o(1))\|\ind_J u\|^2=1+o(1).
\]
For each fixed $i$, every $j\ne i$ gives the band $J+(i-j)\log p\subset J^c$. Enlarge to
$J^c$ and use the same identity to bound the sum of these terms by
$(1+o(1))\|\ind_{J^c}u\|^2$. The residual terms for that $i$ sum to at most
$\sup_p\|r_p\|^2$ since $W\ge L_0 I$. With $h$ fixed the right side is $o(1)$, a contradiction.

This proves the finite-section assertion of~\S~3 under the good-prime supply of option 2. It also bounds all
maximizing $t$. By the maximum definition $S(t) \le C\exp(-\delta t+(1+t)^{7/8})$ for $t\ge 0$. If
$\ell_1<r$, the maximum of $h_j/f_j$ of~\S~2 is $\ge \log(1/r)/f_1$, and for small $r$ gives a $D>1$ mark
with
$\log y$ at least this large up to a bounded error. Taking the union over cuts proves, for some $\beta>0$,
\begin{equation}
\int_{\ell_1<r}d\nu_f\le C r^\beta,\quad 0<r<1.
\tag{6.2}\label{eq:6.2}
\end{equation}
Since $(1+t)^{7/8}\le \delta t/2+O_\delta(1)$, any fixed $0<\beta\le\delta/(2f_1)$ works
after increasing the constant. The endpoint $r=1$ follows from total mass one, and the compactness
criterion of Section~2 gives tightness. To finish Theorem~1, put $Y=\log^+(1/\ell_1)$. For $a>0$,
\[
 \int_{\{Y>M\}}Y^a\,d\nu_f
 =M^a\nu_f\{Y>M\}+a\int_M^\infty u^{a-1}\nu_f\{Y>u\}\,du .
\]
By~\eqref{eq:6.2} the right side tends uniformly to zero as $M\to\infty$.

\paragraph{Finite marked measures at ramified primes.}

There is also a short ramified argument for marks of finite mass on a limit, independent of this curvature
proof. It uses only the two marginal laws in~\S~8. Suppose an equivariant finite list of rational marks of
this rank exists on a positive measure event, with the list transported by the rational correspondences.
Mark uniformly on that list after restriction. With a ramified prime of stabilized finite exponent not
satisfying $d\mid ek$, the marginal on the marked base is the same at both ends of~\eqref{eq:1.R}. The two
$x$ values differ by at least $\log p/(km)$. Such couplings are impossible for arbitrarily large $p$, since
one fixed bounded $x$ interval has marginal probability greater than $1/2$. This proves the marked exclusion
for option 1 of~\S~1. The argument for a list that may be empty uses the invariant nonempty event only.

\section{Packets and spherical dynamics at the real place}\label{sec:7}

We form scalar packets on each level cover and push their measures to $X$. Equivalently we take the averaged
squared norm of an array of packets. In~\S\S~7.1--7.2, $dm$ denotes probability on the current cover, and
scalar tests are pulled back from $X$.

Until the end of this section $h=E^{-1/2}$ is the semiclassical parameter and $b$ denotes a real smooth
compactly supported $\Ad(K)$-invariant bump on $\mathfrak{g}$ with $\int b^2=1$. Set
$b_h(v)=h^{-l/4}b(v/\sqrt h)$ in dimension $l=d^2-1$ and
\[
\begin{aligned}
 J_h(g,\xi)&=(2\pi h)^{-l/2}\int e^{-i\tr(\xi v)/h}b_h(v)f(g\exp v)\,dv,\\
 d\rho_h(g,\xi)&=|J_h(g,\xi)|^2\,dm(g)\,d\xi.
\end{aligned}
\]
The scalar measure has integral one by Plancherel and right invariance. Its spatial marginal differs from
that of $f$ on each bounded Lipschitz test by $O(\sqrt h)$ times the Lipschitz constant. Indeed the integral
in $\xi$ replaces the squared modulus at $g$ by its $b_h^2$ average at $g\exp v$. Shortest lengths change
by factors $\exp(O(\sqrt h))$, so under~(S),~\eqref{eq:6.2} gives spatial tightness and the logarithmic
moment bound. The second momentum moment for the Frobenius norm is bounded, by differentiating in $v$, using
$h\|\nabla b_h\|_2=O(\sqrt h)$ and $h^2(E+2\kappa)=O(1)$. On the bump support the exponential
derivatives use bounded combinations of right derivatives. Thus there are vague subsequential limits on $X$
times the momentum space, and no mass is lost in momentum over compact sets.

In the skew directions the second moments tend to zero. Differentiating in a unit skew direction $Z$ acts at
$g\exp v$ as $R_Z$ plus a combination of right derivatives with coefficients $O(\| v\|)$, by
smoothness of the exponential differential. The first term has norm bounded by $\kappa^{1/2}$, so the scaled
differentiated packet input has norm $O(\sqrt h)$. Thus any limit is supported on symmetric $\xi$.
The packet satisfies the covariance identity
\[
J_h(gk,k^{-1}\xi k)=J_h(g,\xi).
\]
The skew moment assertion follows by Plancherel for the linear coordinate $\tr(\xi Z)$. For covariance
substitute $v=k^{-1}v'k$ in the packet integral, use the invariance of $b_h$ and remove $k$ on the right of
$f$. These calculations apply before any normalization of the limit.

\subsection{The packet calculus}\label{sec:7.1}

For a smooth compactly supported scalar test $a$ on $X\times \mathfrak{g}$ define
\[
\begin{aligned}
 \widehat a(g,w)&=(2\pi)^{-l}\int e^{-i\tr(\xi w)} a(g,\xi)\,d\xi,\\
 Q_h(a)f(g)&=\int\chi(\sqrt h\,w)\widehat a(g,w)f(g\exp(hw))\,dw,
\end{aligned}
\]
where $\chi$ is smooth, one near zero, supported in a fixed ball. Fourier decay gives integrable bounds for
every fixed number of $g,w$ derivatives of $\widehat{a}$, uniformly in $g$ with arbitrary polynomial weights
in $w$. These follow by integration by parts in $\xi$. The packet inner product
$\langle u,v\rangle=\int u^* v$ is conjugate-linear in the first slot. We have
\begin{equation}
\int a\,d\rho_h=\langle f,Q_h(a)f\rangle+O_a(\sqrt h).
\tag{7.1}\label{eq:7.1}
\end{equation}
Indeed expand $J_h^* a J_h$ using variables $v$ for the conjugated factor and $v+hw$ for the other. After
the frequency integral and change of center $g\mapsto g\exp v$, the expression is
\[
\begin{aligned}
 \int & b_h(v)b_h(v+hw)\overline{f(g)}\,\widehat a(g\exp(-v),w)\\
 &\qquad{}\times f(g\exp(-v)\exp(v+hw))\,dm(g)\,dv\,dw.
\end{aligned}
\]
The region beyond the cutoff costs arbitrary powers of $h$ by decay, Cauchy--Schwarz and right invariance.
Replacing $\widehat{a}$ by $\widehat{a} (g,w)$ costs $O(\sqrt h)$ by its derivative bounds. For the group
displacement, the difference between $\exp(-v) \exp(v+hw)$ and $\exp(hw)$ in a fixed local metric is
$O(\| v\| h\| w\|)$ by smoothness and equality when either variable $v$ or $hw$ is zero. Moving
between them in the argument of $f$ costs at most this length times the $L^2$ full gradient norm by the
fundamental theorem along the path and Haar invariance. This is $O(\sqrt h\| w\|)$ in $L^2$. Finally
$\int b_h(v)b_h(v+hw) dv=1+O(\sqrt h\| w\|)$ by the $L^2$ translation estimate. These errors are
integrable in $w$ and prove~\eqref{eq:7.1}.

Write $P_j=h^j D_j$. For the above tests,
\begin{equation}
\begin{aligned}
 Q_h(a)P_j&=Q_h(ap_j)+O_a(h),\\
 (i/h)[P_j,Q_h(a)]&=Q_h(\mathcal L_j a)+O_a(h),\\
 \mathcal L_j a(g,\xi)&=\left.\frac{d}{dt}\right|_{t=0} a(g\exp(t v_j(\xi)),\xi),\\
 v_j(\xi)&=j\big(\xi^{j-1}-\tr(\xi^{j-1})I/d\big),\quad 2\le j\le d.
\end{aligned}
\tag{7.2}\label{eq:7.2}
\end{equation}
The errors on smooth inputs are bounded by the indicated constants times the $L^2$ norm. Here is a proof
including the effect of noncommuting directions. For a word in $-ihR_X$ applied to $f$ before evaluating it
at $g\exp(hw)$, pass to the $w$ chart. Each factor acts as $-i$ times a $w$ vector field with coefficients
smooth in $hw$, equal to $X$ at zero. This follows by differentiating $\exp(hw) \exp(thX)$ in the chart.
Integrate the word by parts onto $\chi(\sqrt h w) \widehat{a}$. The constant coefficient term gives
multiplication by the product of $\tr(\xi X)$ by the definition of $\widehat{a}$. All remaining terms have a
coefficient difference $O(h\| w\|)$, a coefficient derivative $O(h)$, or a cutoff derivative at $\|
w\| \gg h^{-1/2}$ with rapid Fourier decay. Integrating the supremum norm of these kernels in $w$ gives
$O(h)$ on $L^2$ by right invariance. This proves the first formula also for individual words.

For the second formula $P_j$ commutes with each right translation since its defining tensor is conjugation
invariant. Thus the commutator just differentiates the multiplier $\widehat{a}$ by the product rule. Terms
differentiating it at least twice have a remaining factor $O(h)$ after division by $h$, by the word
estimate. With exactly one derivative, $i/h$ cancels $-ih$ and the remaining part is a word evaluated on the
translated input. More precisely $R_X$ on $g\mapsto f(g\exp(hw))$ gives $R_{\Ad(\exp(-hw))X}$ on $f$ at the
translated point. The resulting $w$-dependent coefficients are smooth in $hw$ with the identical bounds used
above. Replacing them by their values at zero after integration by parts again costs $O(h)$. Summing all
positions of the single derivative gives exactly the trace-gradient of the polynomial on trace-zero
matrices, as displayed in~\eqref{eq:7.2}. These kernel arguments take place in the small group chart around
$I$, regardless of injectivity on the quotient.

\subsection{Limiting conditional flows}\label{sec:7.2}

Let $e_{j,h}$ be the real eigenvalues of $P_j$, with $e_{2,h}=1$. On a convergent packet subsequence with
nonzero limit, first use a nonnegative test with positive limiting integral. The product estimate
and~\eqref{eq:7.1} show $e_{j,h}$ is bounded since the expectation of $Q_h(a)P_j$ is $e_{j,h}$ times the
expectation of $Q_h(a)$. Extract limiting values $e_j$. The commutator expectation vanishes by formal
adjointness, compact $g$ support of the test operator and the eigen-equations. Therefore for a limit $\rho$,
\[
\begin{gathered}
 \operatorname{supp}\rho\subset\{(g,\xi):\xi^\top=\xi,\ p_2(\xi)=1,\ p_j(\xi)=e_j\ \forall j\},\\
 \int\mathcal L_j a\,d\rho=0.
\end{gathered}
\]
For the support assertion use the product formula on all scalar tests and positivity. For clarity, the
product formula gives zero integral of every test times $p_j-e_j$. In particular nonnegative tests times
$(p_j-e_j)^{2}$ integrate to zero against $\rho$. The flows of~\eqref{eq:7.2} are complete with $\xi$ fixed.
Testing with $a$ composed with the flow at an arbitrary finite time and differentiating the integral proves
invariance. In particular this is parallel transport in the moving frame along the indicated horizontal
geodesics on the shell. Divide the limiting measure by its total mass from now on.

By Newton's identities the spectrum is fixed on the shell, which is one $K$ orbit with a real ordered
diagonal representative $\Lambda$. The momentum marginal there is the invariant probability $\omega$ by $K$
covariance. Disintegrate over $\xi$ with this law. The conditional probabilities are invariant by every
indicated flow almost surely, by testing also in $\xi$, taking rational times and using continuity. No
logarithmic moment is used for this disintegration.

At such a $\xi$ translate the frame on the right by a rotation taking the coordinate axes to ordered
eigenvectors. The velocities span all traceless diagonals constant on each equal-eigenvalue block. Indeed
interpolate arbitrary values at the distinct eigenvalues by a polynomial of degree $\le d-1$ and subtract
its trace mean. The constant term drops out. There are at least two blocks since the trace is zero and
$\tr(\xi^2)=1$. Choose a nonempty proper union of blocks of dimension $k$ and put it last by an oriented
signed permutation. Thus in these coordinates there is invariance under
\begin{equation}
a_t=\exp(tH_0),\qquad H_0=\diag(-kI_m,mI_k),\qquad m+k=d.
\tag{7.3}\label{eq:7.3}
\end{equation}
This applies even when gaps inside a limiting block diverge at any slower scale. We use only this
one-parameter group. The ordered trace lift can equivalently be formed by averaging the rotations over the
compact centralizer of $\Lambda$ after diagonalization. A Borel diagonalizer exists by projecting the
coordinate vectors and applying Gram--Schmidt. If diagonalizing the symmetric part at finite $h$, any two
subsequential limits of the rotations at a shell point differ by that centralizer. Averaging over the
limiting centralizer therefore gives the same limiting tests by compactness on the support of the tests. No
ordering within a limiting repeated eigenspace is claimed.

Thus the \emph{ordered trace frame measure} at a nonzero limit is obtained by sending $(x,\xi)$ to $xk_\xi
z$, where $k_\xi^{-1}\xi k_\xi=\Lambda$ and $z$ is uniform in $Z_K(\Lambda)$. This definition also applies
before dividing by the surviving mass. For the zero limit we take the zero measure. Because the map leaves
the projection to $X/K$ unchanged and the rotations lie in a compact group, it preserves total mass,
including in the presence of escape.

\subsection{Clusters of bounded spectral differences}\label{sec:7.3}

For identification without (S) we also need an Archimedean argument that excludes canonical rational
subspaces of the block time even if every available ramified prime has a zero height shift at the relevant
rank. We include the construction because the coarse velocity alone need not exclude such spaces. We work
throughout with a nonzero vague limit before division by its mass.

In~\S\S~7.3--7.4 the index $n$ runs along this subsequence. Symbols $f$ in the test functionals below denote
compact smooth tests on the fixed $X$, pulled to each current cover. Write $dm_n$ for probability on that
cover. The fixed-base transfers only use right derivatives of these tests. The eigenfunction is
$I_n(v^{\circ})$. For the fine lift we write the vector arguments in the opposite order from the packet
inner product of~\S~7.1. The pairings $B_n$, $F_n$ and their limits are linear in the first vector and
conjugate-linear in the second.

We use Harish-Chandra's spherical representation theorem~\cite{Helgason} and the archimedean unitary dual
theorem for $\GL_d(\R)$ in its unitary parabolic induction formulation~\cite{Vogan}. A cyclic normalized
spherical joint eigenvector in a unitary representation generates the irreducible spherical representation
with its character. We apply the unitary dual classification to the $\mathrm{O}(d)$-spherical representation
of the full group, then restrict to $\GL_d(\R)^+=\R_{>0}\SL_d(\R)$ with trivial positive central action.
In this spherical case normalized parabolic induction uses determinant characters with imaginary exponents
on blocks, and complementary pairs of equal-size determinant blocks of exponents $i t+s, i t-s,
0<s<1/2$. One may permute these unitary building blocks and group them by induction in stages. The real
parts of the infinitesimal parameters in fixed dimension are bounded, including the half-sum shifts inside a
determinant block. The spherical vector is the tensor spherical vector in the compact picture. This
formulation also follows from the $\GL$ unitary dual list by compact Frobenius reciprocity, since only
spherical factors can contribute a fixed vector. We need neither a cuspidal local genericity assertion nor
bounds for the distance from a reducibility point.

Extend from $\SL_d$ to the positive determinant group by trivial action of the positive center. The
spherical representation can be realized using the full general linear group with orthogonal fixed vector.
For example induce across the index two extension, taking the orthogonal fixed combination of the spherical
vector on the two components. Conjugation by a reflection acts trivially on the spherical differential
characters (the symbol invariants are the symmetric functions of the eigenvalues of a traceless symmetric
matrix, and one descends by order). Thus by spherical uniqueness the cyclic spherical representation
restricted back is the given one. Equivalently its spherical matrix coefficient on the positive component
agrees there. The full compact model can be taken on $K$ by transitivity on the real flags. In a normalized
parabolic induction of the indicated spherical factors the restriction to the positive component is cyclic
here. Indeed the orthogonal fixed vector is also special-orthogonal fixed, and any additional
special-orthogonal fixed vector would give the determinant-sign compact type. The latter is absent by
compact Frobenius reciprocity since the inducing spherical blocks have no determinant-sign type (for
spherical principal series this follows from the diagonal signs, hence also for their spherical
subquotients). More directly, the closed span of the positive group applied to the vector is stable by a
reflection fixing that vector and normalizing the positive group, so is the whole representation.

Index the sequence by $n$. After subselection group the inducing imaginary parameters with bounded
differences, all intergroup differences tending in absolute value to infinity. There are finitely many
possible block sizes. At least two groups occur since the total weighted mean is zero and bounded parameters
would bound the Laplace eigenvalue by the spherical character formula. Write $t_i$ for the mean within a
group, weighted by the inducing block dimensions, $T_n$ for the block scalar matrix of the $t_i$, and
$\sigma_n$ for the remaining unitary representation of the block Levi, with these scalar twists removed.
The infinitesimal characters of $\sigma_n$ stay bounded. In the compact
model a vector $v$ is a section over $M\backslash K$, where $M$ is the compact block Levi in $K$. Thus
$v(mk)=\sigma_n(m)v(k)$. Its norm squared is the integral of the squared fiber norm with probability base
volume. The unit spherical vector $v^{\circ}$ is constant with value $w_n$, the Levi unit spherical vector.
On writing $kg=u l k'$ with $u$ upper block unipotent, $l$ block diagonal of positive block determinants
locally, the action at $k$ is
\[
\delta_P(l)^{1/2}\exp(i\tr(T_n\log l))\,\sigma_n(l)v(k'),
\]
where $\tr$ on a block logarithm means the logarithm of the determinant times its $t_i$, and $\delta_P$ is
the determinant of conjugation on the upper radical. This is normalized induction by right translations.
Denote the unitary realization into $L^2$ of the current cover by $I_n$, taking $v^{\circ}$ to the
eigenfunction. The scalar right action is the one on that cover. No bound for the geometry of its
fundamental set enters this realization.

For this calculation the compact flags are left cosets $M\backslash K$. The Levi includes the block
orthogonal elements of total determinant one. While differentiating we may work near the identity where each
block determinant is positive. In particular the twist in the action formula is the character $\prod_i|\det
l_i|^{it_i}$, so no choice of a matrix logarithm is required.

Use as fiber tests the vectors $\sigma_n(l)w_n$ for fixed $l$, their derivatives of all orders, and finite
linear combinations. These have uniformly bounded norms and derivative norms locally uniformly in $l$. To
see this at $w_n$, the squared norm of a monomial derivative is obtained by pairing the formal adjoint
product on $w_n$ and averaging the product under the compact Levi. That average is a spherical differential
operator on the Levi, whose eigenvalue is polynomial in its bounded character parameters. For translates
conjugate the Lie derivatives through the translation. Compact parameter integrations with smooth
coefficients are allowed by the same bounds. Pass to a subsequence on which their inner products converge,
first on countable dense parameter sets and then locally smoothly by the bounds. Quotienting null vectors
and completing gives a Hilbert space $H$ with strongly continuous unitary action $\sigma$ of the Levi and
spherical vector $w$. The span of its translates is dense if restricted to the cyclic space, as we do. The
derivative vectors are in that space by uniform Taylor estimates. On each special linear block factor $w$
has a fixed Casimir eigenvalue, the limit of the bounded real spherical eigenvalues, by the same derivative
argument.

Smooth sections used as tests are locally sums of fixed smooth functions times these fiber vectors, in fixed
smooth trivializations with a finite partition of unity. The estimates also hold with smoothly convergent
coefficients and parameters in compact sets. Define for $f$ smooth with compact support in $X$
\[
B_n(f;v,u)=\int f I_n(v)\overline{I_n(u)}\,dm_n.
\]
This has bound $\| f\|_{\infty} \| v\| \| u\|$. We use also $F_n(f;v,z)=B_n(f;v,\delta_z)$, where
$\delta_z$ is the distribution at the identity flag with fiber $z$, so that
pairing against it evaluates $v$ at $1$ against $z$. This is defined by transferring to the compact model
with $I_n^*$, applying to $f I_n(v)$. Evaluation is uniformly bounded by a fixed number of right compact
derivatives of $f$ and $v$ times $\| z\|$. Indeed $I_n^*$ intertwines the right compact action, and
evaluation at the identity on $K$ is bounded by the $L^2$ norms of derivatives of orders through any
integer $>\dim K/2$, also for Hilbert-valued functions by the scalar estimate and orthogonal summation. The
scalar estimate follows in local charts by Fourier inversion and Cauchy--Schwarz with the integrable inverse
Sobolev weight. Compact differentiation in the induced model is just right differentiation on $K$. In
particular these functionals have uniform bounds involving no $t_i$. Covariance and its derivative are valid
with $\delta_z$ by duality on smooth vectors. In particular $f I_n(v)$ is a smooth vector for each $n$ by
the product rule, and $I_n^*$ takes it to a smooth vector. For the parabolic derivative on the
distribution one can first translate this smooth test by $\exp(t X_0)$ and evaluate at the identity.
Evaluation commutes with differentiation by compact Sobolev control. Thus only the induced action at the
fixed flag, not any pointwise value of a distribution on $X$, is used.

\subsection{Evaluation and the bounded-parameter symmetries}\label{sec:7.4}

Write $H_n(k)=k^{-1} T_n k$. In the derived action of a fixed matrix $X_0$ the only unbounded coefficient is
multiplication by $i\tr(H_n(k) X_0)$, as follows by differentiating $kg$ above. Denote the remaining first
order operator by $D_n(X_0)$. Its coefficients and action on the test family have the uniform smooth bounds
just described. For $X_0$ in the upper parabolic, the identity flag is fixed. At that flag $D_n(X_0)$ acts
by
\[
D_0(X_0)=\rho_P(X_0)+d\sigma_n((X_0)_{\mathrm{Levi}}),
\]
where $\rho_P$ is half the trace on the upper radical. The derivative on $\delta_z$ is $\delta$ with fiber
$-D_0(X_0)^{*} z$ plus $i\tr(T_n X_0) z$, by unitarity. Differentiating under right translation therefore
gives
\begin{equation}
\begin{aligned}
 &i F_n\big(f;\tr((H_n-T_n)X_0)v,z\big)\\
 &\quad=-F_n(X_0 f;v,z)-F_n(f;D_n(X_0)v,z)\\
 &\qquad{}+F_n(f;v,D_0(X_0)^*z).
\end{aligned}
\tag{7.L1}\label{eq:7.L1}
\end{equation}
Every entry of $H_n-T_n$ is tested this way. Upper matrix units read the strictly lower entries, symmetry
supplies the transpose entries, and differences of diagonal entries together with trace zero recover the
diagonal. Thus its product with a test $v$ costs only $O(1)$ in $F_n$. The identity $(H_n-T_n)
k^{-1}=k^{-1} T_n- T_n k^{-1}$ now shows that multiplication by any off-block entry of $k^{-1}$ costs
$o(1)$, using
the divergent individual differences. More explicitly, if indices $a,b$ belong to distinct blocks $i,j$,
multiply the test by entries of $k^{-1}$ and sum~\eqref{eq:7.L1} over the coordinate matrices testing the
a-th row. This bounds $(t_j-t_i) F_n(f;(k^{-1})_{ab} v,z)$ by a finite sum of the preceding uniform
seminorms on a coordinate patch. This statement is local in representatives of $M\backslash K$. On a local
section the entries of $H_n$ are intrinsic, and the other scalar multipliers can be cut off there before
applying~\eqref{eq:7.L1}.

Consequently $F_n(f;v,z)=o(1)$ for a uniformly smooth test vanishing at the identity flag. Away from that
flag the off-block entries have no common zero and one divides by the sum of their squares. Near the flag a
subset of those entries gives local coordinates by the skew off-block tangent space, and one writes a
vanishing function as a sum of coordinates times smooth functions by integration of its derivatives along
segments. These operations preserve all the required bounds. It follows that along a further subsequence
\begin{equation}
F_n(f;v,z)\longrightarrow \mu_{v(1),z}(f),
\tag{7.L2}\label{eq:7.L2}
\end{equation}
using the limiting fiber vectors on the right. For precision first use a fixed smooth extension of each test
value in a chart, constant near the flag in that trivialization. Extract on countable dense tests and
compact parameter sets using the uniform bounds. The norm continuity in the limiting fiber norm will also
follow from~\eqref{eq:7.L4} below. For a fiber family tending to zero with all derivative norms the Sobolev
bound already gives zero.

There is one further issue in~\eqref{eq:7.L1}. For a Levi $X_0$ the coefficient multiplying $v$ on the left
must disappear even before dividing by a large parameter. Near the identity put $R=k^{-1}$. Then
\begin{equation}
H_{n,ii}-t_i I=-\sum_{j\ne i} H_{n,ij}\,R_{ji}\,R_{ii}^{-1}.
\tag{7.L3}\label{eq:7.L3}
\end{equation}
This is the $ii$ block of $H_n R=R T_n$. For~\eqref{eq:7.L1} choose $v$ supported in this chart. Every term
on the right of~\eqref{eq:7.L3} is tested by~\eqref{eq:7.L1} for a strictly upper block matrix, using
symmetry. Its new test contains $R_{ji}$ and vanishes at the flag. The other terms of that equation tend to
zero by~\eqref{eq:7.L2}, since the parabolic vector field vanishes there and $D_0$ is zero on the radical.
This proves the required disappearance without any comparison of two different divergent rates.
Equation~\eqref{eq:7.L1} in the limit for a Levi element therefore gives
\[
\mu_{u,z}(X_0 f)+\mu_{d\sigma(X_0)u,z}(f)+\mu_{u,d\sigma(X_0)z}(f)=0.
\]
Indeed $D_0(X_0)^*=\rho_P(X_0)-d\sigma_n(X_0)$ for a real Levi element. Conjugate linearity in the last
argument and the real value of the half-modular character give the two opposite modular contributions. For a
radical element the base vector field at the identity coset and the fiber action there both vanish, so
applying $D_n$ to a uniformly smooth section that vanishes there still gives such a section. This is
precisely the vanishing used with~\eqref{eq:7.L3}.

Here are details ensuring positivity and the interpretation as measures. Resolve the smooth second section
of $B_n$ into evaluations at $k$, by integrating over $K$ with Haar probability. Writing $R_k f(x)=f(xk)$,
compact equivariance gives
\begin{equation}
\lim_n B_n(f;v,u)=\int_K\mu_{v(k),u(k)}(R_k f)\,dk.
\tag{7.L4}\label{eq:7.L4}
\end{equation}
In fact one evaluates the section $I_n^*(f I_n(v))$ at $k$ by right translating it to the identity,
explaining both right translations in the formula. The uniform Sobolev bound permits integration, with
locally uniform convergence for the compact parameter families. For $m$ in $M$ we have $F_n(R_m
f;\pi_n(m)v,\sigma_n(m)z)=F_n(f;v,z)$, since the evaluated section at $m$ is $\sigma_n(m)$ times its value
at $1$. Here $\pi_n$ is the compact-model action. This proves the covariance of the limiting functionals
under $M$ and makes the integrand of~\eqref{eq:7.L4} independent of the coset representative. Thus one can
concentrate the integral on the identity coset using sections with local values a smooth scalar bump of
$L^2$ norm one times fixed fiber vectors, then shrink that bump. Positivity for equal vectors and the
bound $\| f\|_{\infty} \| v\| \| u\|$ give positivity and the bound $\| f\|_{\infty}
\| v(1)\| \| u(1)\|$ for the corresponding fiber pairings (the latter norms mean the fixed fiber
values before multiplication by the bump). Continuity in the translated test follows from the Sobolev bound.
This proves factorization through the limiting norm, and extension to bounded sesquilinear complex measures
on $X$ by uniform density and the representation theorem. To avoid any issue with a zero limiting norm prior
to~\eqref{eq:7.L4}, the evaluation limits may first be indexed by the formal test families. The bump
argument annihilates all null vectors, after which the Hilbert completion is legitimate.

Integrating the differential identity along translated tests and translated fiber vectors gives for the
connected block Levi
\begin{equation}
\mu_{\sigma(l)u,\sigma(l)z}(f)=\mu_{u,z}(R_{l^{-1}} f).
\tag{7.L5}\label{eq:7.L5}
\end{equation}
This follows first for smooth translates by the uniform derivative estimates, then by continuity. The
positive block scalars act on the bounded fiber spherical vector by phases, so preserve $\mu=\mu_{w,w}$. For
right $K$-invariant $f$,~\eqref{eq:7.L4} with the two constant spherical sections gives the original base
limit $\mu(f)$.

In particular, if $l$ is in the connected Levi and $A\subset X$ is Borel, the right side of~\eqref{eq:7.L5}
on its indicator is $\mu_{u,z}(A l)$. This sign of the right translation will give a left action on exterior
vectors.

For an arbitrary compactly supported test, first take its right $K$-average, which leaves its integrals
against the original forms unchanged. The spatial limit is therefore the average of translates of $\mu$ by
$K$. The total mass of $\mu$ is exactly the surviving mass because $K$ is compact. No normalization of the
total operator of the family to the identity is needed. The compact induction calculation is included to
make explicit that the level has no role in its bounds.

\paragraph{Relation to the packet limit.}
 After extraction let $T=\lim h T_n$ where the
semiclassical parameter $h$ depends on $n$. To check boundedness, apply the scaled derived action to
$v^{\circ}$ using an orthonormal basis and take its sum of squared norms. The application before scaling has
leading terms $i\tr(k^{-1}T_n k X_0) w_n$ and remainders bounded in norm by the compact model calculation.
The gradient identity in~\S~1.4 therefore gives $|\sqrt E-\| T_n\||=O(1)$. Thus $\| T\|=1$
and $T$ is constant on every bounded-difference cluster. For any fixed word of operators $-ihR_X$, its
action on $v^{\circ}$ in the model is the product of the corresponding $\tr(k^{-1} hT_n k X)$ times
$v^{\circ}$, with an $O(h)$ error in norm. Apply the displayed derived action successively. Derivatives of
$h H_n(k)$ of any fixed order are bounded, and the remaining operators have bounded test seminorms and an
extra $h$. The same estimates bound all fixed scaled right words on the original eigenfunctions.

For a smooth compact position test $f$ and any polynomial $P$ in the momentum, the packet integral of $f P$
differs by $o(1)$ from the pairing of $f$ times the ordered scaled differential word for $P$ on the
eigenfunction against that eigenfunction. Indeed use Plancherel on the bump in~\S~7 and move the frequency
monomial to the packet input. Each scaled derivative of a bump costs $O(\sqrt h)$ in scaled $L^2$, in the
sense that $h^j$ times the norm of a derivative of order $j$ is $O(h^{j/2})$. The group-chart coefficients
differ from those at zero by $O(\sqrt h)$, and derivatives hitting coefficients cost $h$. Use the fixed word
bounds just obtained and change the center by $\exp v$, changing $f$ by $O(\sqrt h)$. These bounds also give
bounded moments of all fixed even orders and hence justify passage of the polynomial tests through vague
limits on compact position sets. By~\eqref{eq:7.L4} and uniform convergence of the scalar leading
coefficients on $K$, the original packet limit before normalization is the law
\begin{equation}
(xk,k^{-1} T k),\qquad d\mu(x)\,dk.
\tag{7.L6}\label{eq:7.L6}
\end{equation}
This means the image of the product measure. The calculation gives equality for all products $f P$, which
determine the limit by compactness of the momentum shell. Thus these fine directions control the actual
packet limit of~\S~7. One can order the eigenvalues of $T$ by a fixed signed permutation of determinant one. Each coarse
block is a union of the fine clusters.

\subsection{A radial virial argument on exterior vectors}\label{sec:7.5}

\begin{lemma}[Spherical exclusion on an exterior orbit]
Let $G_1=\SL_n(\R)$ with $n\ge 2$, where $n$ now denotes a cluster dimension. Let $0<j<n$. Suppose a strongly
continuous unitary representation $\sigma$ has a smooth $\SO(n)$-fixed vector $w$ with quadratic Casimir
eigenvalue $E_1$. Suppose a positive sesquilinear family of finite measures $\nu_{u,z}$ on the nonzero
simple $j$-vectors in $\R^n$, modulo sign, has variation bounded by $C\| u\|\| z\|$ and
satisfies
\[
\nu_{\sigma(l)u,\sigma(l)z}=l_*\nu_{u,z}.
\]
Then $\nu_{w,w}$ is zero. This holds even if $\sigma$ is reducible and no irreducibility of a fiber
representation below is assumed.
\end{lemma}

\begin{proof}
Lift through the two choices of sign with equal probabilities. The space is now $G_1/H$ where $H$ fixes the
first coordinate $j$-vector, the wedge of the first $j$ unit vectors. In blocks of sizes $j$ and $n-j$, the
group $H$ is the upper
block group with both diagonal determinants one. It is unimodular since both Levi actions on its additive
radical have determinant one. Use invariant volume. For smooth $u,z$ the measures have smooth densities.
Indeed all iterated derivatives as distributions along the fundamental vector fields are finite measures by
covariance and norm differentiation. These fields span, so after a compact cutoff so are all coordinate
derivatives, by smooth linear combinations and the product rule. Euclidean Fourier transformation gives
arbitrary inverse powers at infinity by using sufficiently many such derivatives. Fourier inversion gives
smooth densities and local bounds by finitely many smooth-vector seminorms on $u,z$.

The positive form on smooth vectors given by the density at the identity coset defines a continuous linear
map $J_0$ from the smooth-vector space to the completion of its quotient by the null space. The action of
$H$ on this completion is unitary and strongly continuous by covariance and the seminorm bounds. Denote it
by $\rho$. The function
\[
F(g)=J_0\sigma(g^{-1})w
\]
is smooth, left $\SO(n)$-invariant, and satisfies $F(gh_0)=\rho(h_0^{-1})F(g)$. Its squared norm is the
spherical density on $G_1/H$. It has finite integral, positive if $\nu_{w,w}$ is nonzero. It satisfies the
positive Laplace equation with eigenvalue $E_1$ on $\SO(n) \backslash G_1$ for the trace metric, since the
Casimir computed by left and right translations is the same central operator and compact directions kill the
spherical vector. This can be checked against each continuous linear functional on the quotient Hilbert
space. No smoothness of the family for nonsmooth $u$ is used.

To give the radial equation in arbitrary rank, put
\[
\begin{gathered}
 a(t)=\diag\big(\exp((n-j)t/n)I_j,\exp(-jt/n)I_{n-j}\big),\\
 c^2=j(n-j)/n,\qquad D=j(n-j).
\end{gathered}
\]
Every point of $\SO(n) \backslash G_1$ has coordinates $a(t)h_0$ with $h_0$ in $H$ modulo its left compact
$M=\SO(j) \times \SO(n-j)$, by orthogonalizing the first $j$ columns. The $t$ direction has squared length
$c^2$. At $a(t)h_0$ vary $h_0$ by $\exp(sY)h_0$. Its tangent norm is the Frobenius norm of the symmetric
projection of $\Ad(a(t))Y$. Thus the two symmetric traceless block directions have constant metric, the
upper rectangular entries have squared length $\exp(2t)/2$, and all these parts and the $t$ direction are
orthogonal. The skew block directions disappear. The volume factor is a constant times $\exp(Dt) dt$ times
invariant measure on $M\backslash H$. The same $t$ weight gives the integral of the spherical density on
$G_1/H$ up to a finite constant. In detail Haar in $g=k a(t)h_0$ has this factor times compact Haar and
Haar of $H$, with the common $M$ divided out. This follows from the metric calculation and Haar
disintegration by the left compact. Disintegrating by right $H$ instead gives the claimed density integral.

Let $v(t)=\exp(Dt/2) F(a(t))$, which belongs to $L^2(dt)$ in the quotient Hilbert space. Let $B$ be
minus the sum of the squares of $d\rho(Y)$ on orthonormal symmetric traceless generators in the two diagonal
blocks and $C$ be minus twice the sum on the elementary upper entries. Both are nonnegative as forms. The
equation is
\begin{equation}
-c^{-2}v''+\big(D^2/(4c^2)+B+e^{-2t}C\big)v=E_1 v.
\tag{7.R}\label{eq:7.R}
\end{equation}
For justification, in the orbit variables lift to $H$ with its Haar measure. The inverse metric on
$M$-invariant functions is the sum of squares in the indicated fields $\exp(sY)h_0$ with the inverse length
factors. The resulting expression is $M$-invariant by orthogonal conjugation of the bases, and the fields
have zero divergence by Haar invariance. Integration of the gradient pairing against compact tests on
$M\backslash H$ gives exactly the orbit part stated. The radial positive operator before conjugation is
$-c^{-2}(\partial^2 + D\partial)$, giving~\eqref{eq:7.R}. The orbit derivatives of $F$ are the
infinitesimal unitary actions up to sign at $h_0=1$, and $v$ is smooth with values in the smooth vectors
for $\rho$ by the evaluation bounds.

\emph{Radial virial argument.} Test~\eqref{eq:7.R} against $\chi^2v$ for a real compactly supported smooth
cutoff $\chi$. The cross term in the radial integration by parts is bounded in absolute value by
\[
 \frac1{2c^2}\int\chi^2\|v'\|^2\,dt
 +\frac{2}{c^2}\int|\chi'|^2\|v\|^2\,dt .
\]
The first integral is absorbed on the left. Taking cutoffs one on increasing intervals with bounded
derivative gives global square integrability of $v'$, each block derivative, and $\exp(-t)$ times each upper
derivative. Compare the equation with the one translated by any fixed $s\ne 0$. Pair against $v(t+s)$ and
subtract the adjoint pairing of the translated equation against $v(t)$, first with the same compact cutoff.
The constant and block terms cancel. After integration by parts the derivative-of-cutoff terms tend to zero
by the $L^2$ bounds. Therefore
\[
(1-e^{-2s})\int e^{-2t}\sum_Y\langle d\rho(Y)v(t),d\rho(Y)v(t+s)\rangle\,dt=0
\]
where $Y$ runs over upper entries. The integral is continuous at zero by strong continuity of translations
on $L^2$, applied to the weighted derivatives. Dividing by $1-e^{-2s}$ for $s\ne0$ and taking $s$ to zero
gives $\sum_Y\|e^{-t}d\rho(Y)v\|_{L^2(dt)}^2=0$. Thus each upper derivative vanishes, first almost
everywhere and then everywhere by smoothness. The remaining constant-coefficient equation has no nonzero
$L^2$ solution. For detail take the nonnegative Friedrichs extension of $B$ on the dense smooth vectors.
It agrees there with the differential sum. The equation with $C$ absent holds weakly against compact smooth
functions of $t$ times vectors in the domain of this extension, by pointwise self-adjoint pairing on $v(t)$.
Project onto bounded spectral intervals of $B$ and Fourier transform in $t$. In its spectral variables the
transformed vector is supported on
\[
c^{-2}\xi^2+D^2/(4c^2)+b=E_1,
\]
with $b$ the spectral value of $B$. For each $b$ there are at most two frequencies, a Lebesgue null set.
Fubini and exhaustion of the spectral intervals give $v=0$. This proves the exclusion.
\end{proof}

\subsection{Canonical rational subspaces have zero mass}\label{sec:7.6}

Consider a two-block velocity $H_0$ of~\eqref{eq:7.3} for the leading spectrum $T$. In particular it is
scalar on each fine cluster. Consider any nonempty finite list of proper nonzero rational column subspaces
of a common dimension $l$ assigned as a Borel function of $g H_0 g^{-1}$ in original coordinates,
equivariant under changes of lift, and allow the list to be empty elsewhere. This includes the proper
subspaces produced by the radical and central projectors in~\S~13. We claim that $\mu$ gives the nonempty
event mass zero.

For each listed $R$ take its primitive integral $l$-vector up to sign and apply the exterior power of
$g^{-1}$. Under right translation by the fine Levi $L$ the original generator and its list are unchanged,
and each transformed exterior vector changes by the inverse Levi action. The list in frame coordinates is
independent of the lift. Use the uniform measure on its members, without choosing a member
non-equivariantly. Under any positive block scalar of determinant one the resulting marked finite measure is
stationary by~\eqref{eq:7.L5}. Decompose the exterior space by the numbers $j_i$ of factors from the fine
clusters of dimensions $n_i$. Every nonzero component must have scalar weight zero. Indeed the norm of that
component is multiplied by a fixed positive factor and has stationary finite law, so the event of a nonzero
norm is null if the factor differs from one. A basis of the space of logarithmic scalar directions suffices.
In fact if the block logarithms are $s_i$, the constraint is $\sum_i n_i s_i=0$ and the logarithm of the
multiplier is $-\sum_i j_i s_i$. Vanishing on this hyperplane forces $(j_i)$ to be proportional to $(n_i)$.
Since $\sum_i j_i=l$ and $\sum_i n_i=d$, the proportionality factor is $l/d$. Thus the only possible
multidegree has
\[
j_i=l n_i/d\qquad\text{for every } i .
\]
If some $j_i$ is nonintegral this already proves the claim. Otherwise $0<j_i<n_i$ in each cluster. The
transformed plane splits across the clusters since its exterior line is fixed by all positive block scalars.
For example a single one having distinct values on the clusters supplies all cluster projections by
polynomial interpolation. Its simple exterior vector is therefore a tensor product of simple $j_i$-vectors,
with the actual scale retained.

These conditions on the list are Borel and invariant under $L$. Restrict the full family~\eqref{eq:7.L5} to
the nonempty event on which all members satisfy them. Fix one factor $\SL_{n_i}$. For each transformed
exterior vector in its multidegree expansion, contract all other factors by the first coordinate functional
in a fixed list of coordinate functionals giving a nonzero result. This selection is unchanged by the chosen
factor. The result is a nonzero simple $j_i$-vector up to sign, of definite scale, equivariant by the
inverse action under right translation. Average its point mass over the finite list. Push the restricted
family through this probability kernel. Positivity, the variation bound and the covariance of~\S~7.5 follow
from~\eqref{eq:7.L5}, since applying the kernel at $x l^{-1}$ amounts to the ordinary left action by $l$ on
those exterior vectors. The spherical measure would have positive mass if the nonempty event had positive
mass. This contradicts~\S~7.5 and proves the claim. This step requires the primitive exterior vector itself.
Projective direction alone would discard the radial variable.

Finally~\eqref{eq:7.L6} transfers the assertion to the conditional probabilities of~\S~7.2. For the given
union of leading eigenspaces, the time generator at $(x k, k^{-1} T k)$ in the original rational coordinates
is the one at $x$ for $H_0$, since $k$ cancels. This holds for every diagonalizer respecting that union,
also with the uniform filling of the limiting stabilizer. The countably many needed lists and finitely many
block choices can be tested simultaneously. Thus the assertion holds for the original conditional
probability before the unipotent disintegration, with no arithmetic supply assumption and without tightness.

\section{Correspondence laws for limiting measures}\label{sec:8}

\subsection{A Hilbert space realization}\label{sec:8.1}

Start with a nonzero packet limit, normalize by its mass and condition on momentum as in~\S~7.2.
After rotation we will have a probability $\nu$ with exact spherical vector equations. The
construction uses only the packet identities and fixed finite correspondences. It supplies the
finite-norm input for the second alternative of~\S~1 and the section for the compression in~\S~12.
For Section~11 we need laws that survive a further conditioning, derived in~\S\S~8.3--8.4.

Extract the exponents diagonally as in~\S~1, and let $\mathcal P_0$ be the set of stabilized good primes. Use
$\Delta=\GL_d(\Z[\mathcal P_0^{-1}])^+$ with positive determinant. In particular $\Gamma$ is included. With $h$ as
in~\S~7 and $r\in \Delta$ write $B_{h,r}(g,\xi)$ for the array of $J_h([r]g,\xi)$ pulled back to the labels in the
basis $g$ by sending each row $L$ to $Lr^{-1}$. For each finite list the transport is defined on all
sufficiently late terms, because the indices use only finitely many primes in $\mathcal P_0$. For $p\in \mathcal P_0$ we
then have $B_{h,pr}=B_{h,r}$ since $[pI]=I$ and multiplication by the unit $p^{-1}$ at each prime of
the level fixes every projective label. Returning to the packet convention of~\S~7.1, conjugate-linear
in the first slot, form the limit Gram measures on $G$ times momentum by a further diagonal extraction,
\[
\langle B_{h,r}(g,\xi),B_{h,s}(g,\xi)\rangle\,dg\,d\xi,\qquad r,s\in\Delta,
\]
where the brackets use the averaged norm and $dg$ is the Haar lift of $m_X$. Also extract the spherical
eigenvalues at the fixed good primes, bounded at every fixed type by the weighted degree. Local boundedness
of the measures follows by Cauchy--Schwarz since the diagonals are translates of the spatially lifted packet
measures. Divide all limits by the surviving mass. The limiting matrices are positive by rational complex
linear combinations. Left $\Gamma$ multiplication of an index has no effect by basis covariance. Translating
$g$ by $[a]$ on the left changes the indices $r,s$ to $ra,sa$ because the common extra permutation preserves
the inner product. Every fixed good-prime eigen-equation with indices $Br$ in place of $r$ has zero squared
residual as a measure, by expanding the finite Gram combination and using the converging eigenvalues. This
argument uses that packets commute with the finite operations.

All identities persist for $\omega$-almost every $\xi$ by disintegration. More explicitly the diagonal
conditional measures are the translates of the counting lift of the conditional probability, by uniqueness
on compact exhaustions. Domination by sums of diagonals allows disintegration of each cross measure against
the same law. All equalities and positive inequalities are tested on countably many determining functions.
Right translation by the fixed rotation of~\S~7 preserves them. Write $\nu$ for the resulting frame
probability and $G_{r,s}$ for the conditional Gram measures on $G$.

Take a strictly positive summable weighted sum $\theta$ of the diagonal measures, choosing weights by
exhaustion so it is locally finite. It is quasi-invariant under $\Delta$. Divide the Gram matrix by $\theta$
and complete its formal span modulo null vectors at each $g$ to obtain measurable vectors $v_r(g)$, for
example by enumerated Gram--Schmidt. Write $J_a=d\theta([a] \cdot)/d\theta$. The identities give
\[
\begin{gathered}
 \|v_r\|^2\,d\theta=G_{r,r},\qquad v_{\gamma r}=v_r\quad(\gamma\in\Gamma),\\
 J_a(g)\langle v_r([a]g),v_s([a]g)\rangle=\langle v_{ra}(g),v_{sa}(g)\rangle.
\end{gathered}
\]
Identify the fiber over $[a]g$ isometrically with the fiber over $g$ by sending $v_r([a]g)$ to
$v_{ra}(g)/\sqrt{J_a(g)}$. This is onto by reindexing and the identifications compose by the chain rule.
Evaluation of a section at $[a]g$ includes this transport and multiplication by $\sqrt{J_a(g)}$. It has the
exact change-of-variable property for squared norms on lifted sets. The section $v_1$ is
$\Gamma$-equivariant for these evaluations and has norm one on a fundamental set, with squared measure
$\nu$. The zero residuals give vector equalities by positivity. The same rule with counting fibers applies
if a rational mark $R$ is sent to $aR$. All these identities can be imposed on one conull set by
countability and quasi-invariance.

The scalar identity for the arrays gives $v_{pr}=v_r$ for $p\in \mathcal P_0$ and $r\in\Delta$, in particular
$v_{pI}=v_1$. Since $J_{pI}=1$ and scalars fix the subspace marks, $pI$ acts trivially on the marked
space. Thus $\diag(pI_m,I_k)$ and $\diag(I_m,p^{-1}I_k)$ give the same operator $A_m=C_k$ of~\S~3.

For equivariant sections the norm on a fundamental set is independent of the set. A finite correspondence
has the adjoint obtained by reversal, by splitting into sheets, changing variables as above and using
equivariance on changing the representative. Product lists act by their actual multiplicities since
transports compose. A finite-index change of arithmetic group multiplies a lifted squared norm by the index.
These facts justify the model of~\S\S~3--6, including for arbitrary sections on the mark cover. For
good-prime rational matrices in the lists, equality of the local terminal lattices with the same cleared
determinant gives equality up to the arithmetic group on the left by~\S~1. Intermediate marks are
transported along the same matrices. Hence all identities of the spherical algebra hold on the marked spaces
as well.

In particular suppose at each lift $g$ there is an equivariant finite set of rational marks, possibly empty,
with $R([a]g)=aR(g)$ as sets, for every rational move under consideration. Put the vector $v_1$ equally on
the set, divided by the square root of its size, and zero elsewhere, including on the empty event. At any
target mark every term of an equation either receives the corresponding vector or vanishes together with the
source term. This gives a finite-norm marked solution if the nonempty event has positive probability. The
same construction works for tensor lines. It is unnecessary to condition complex correlations on an
arbitrary dynamical component.

\subsection{A cyclic quotient amplifier}\label{sec:8.2}

Let $U_h$ be the unweighted cyclic quotient sum of index $p^h$ and put $A_h=p^{-h(d-1)/2} U_h$ for $h>0,
A_0=I$. The notation $h$ in this subsection is an integer. On the spherical character let $u_h$ be its
$A_h$ value. Then
\begin{equation}
1+(1-q)\sum_{h\ge1}u_h z^h=\frac{\prod_i(1-q\alpha_i z)}{\prod_i(1-\alpha_i z)},\qquad q=1/p.
\tag{8.1}\label{eq:8.1}
\end{equation}
To see this, let $B_j$ be the sum of all index $p^j$ sublattices with the same per-lattice normalization as
$A_j$. The series $\sum_{j\ge0} B_jz^j$ is the inverse of $\sum_{s=0}^d(-z)^s T_s$. Indeed in a nontrivial
endpoint quotient of generator rank $r$ the intermediate elementary quotient choices give $\sum_s(-1)^s
p^{\binom{s}{2}} G_p(r,s)=0$. This is the expansion of $\prod_{i=0}^{r-1} (1-p^i)$, by the Gaussian
recursion. Replacing $(-z)^s$ by $(-qz)^s$ gives $\prod_{i=0}^{r-1} (1-q p^i)$, zero for $r\ge 2$ and $1-q$
for $r=1$. This proves~\eqref{eq:8.1}.

In the product at total index $p^j$ the weight for an elementary step of index $p^s$ followed by the
unrestricted step is
\[
 p^{-s(d-s)/2-(j-s)(d-1)/2}=p^{-j(d-1)/2}p^{\binom s2}.
\]
The elementary quotients factor through the quotient modulo $p$ of the endpoint group, giving $G_p(r,s)$
choices. A group of generator rank one is cyclic. Passing to the character and using
$\sum_s(-z)^s\lambda_s=\prod_i(1-\alpha_i z)$ proves the formula with the stated normalization.

For all sufficiently large stabilized good $p$ some $h$ among $d,2d,\ldots,d^2$ has
\begin{equation}
|u_h|\ge c_d>0.
\tag{8.2}\label{eq:8.2}
\end{equation}
Otherwise take a sequence with all these values tending to zero, and pass to a limit $\beta_i$ of
$\alpha_i/R$. Some $|\beta_i|=1$. By~\eqref{eq:8.1} the coefficients of $z^{jd}$ in $\prod (1-\beta_i
z)^{-1}$ vanish for $1\le j\le d$, on dividing the original coefficients by $R^{jd}$. Average this rational
function over $z\mapsto \zeta z, \zeta^d=1$. The result in $w=z^d$ has denominator $\prod (1-\beta_i^d w)$
of degree at most $d$ and numerator of degree at most $d$, by taking the common product over rotations. It
tends to zero at infinity since at least one $\beta_i$ is nonzero. The first $d$ vanishing coefficients and
constant $1$ force it identically $1$ by multiplication by the denominator, a contradiction. Each $A_h$ used
in~\eqref{eq:8.2} becomes a determinant-one operator on division of its representatives by $p^{h/d}$. Apply
the argument directly to the limiting characters, choosing one such $h$ at each prime.

We will need also the exact product with the reverse sum. Write $S_a=C_p(a,0,\ldots,0,-a), S_0=I$. For
$h\ge 1$,
\begin{equation}
A_h A_h^*=(1+q+\cdots+q^{d-1}) I+(1-q)\sum_{a=1}^{h-1} S_a+S_h.
\tag{8.3}\label{eq:8.3}
\end{equation}
In fact with equal-volume endpoints $L,L'$ and bottom lattice $B$, both $L/B,L'/B$ are cyclic of order
$p^h$. At $I=L\cap L'$ the two indices are $p^a$ with cyclic quotients, giving precisely the displayed
type. The scalar multiplicity is~\eqref{eq:1.1} for $(h,0,\ldots,0)$. At $a=h$ there is one path. For
$0<a<h$ put $u=h-a$. A surjection $I\to \Z/p^u$ with kernel $B$ must take $p^a$ times each endpoint
generator to
a unit. This is necessary and sufficient for the extensions to be cyclic, by reduction modulo $p$ or the
order of the generator. In elementary divisor coordinates for $L,L'$ these are two distinct basis directions
of $I$. Thus there are $p^{du}(1-q)^{2}$ choices before division by $p^u(1-q)$ unit generators. Normalizing
gives~\eqref{eq:8.3}. In particular the sum of squared weights in either $A_h$ fiber is bounded uniformly.

\subsection{Conditioning and the path bound}\label{sec:8.3}

Use the chosen directed $A_h$ edges on $X$ with source and target $s,t$ and weight $w_p=p^{-h(d-1)/2}$. For
a probability $\nu$ let $\nu_s,\nu_t$ be counting lifts, each copying it on every sheet of the respective
finite cover. Our $\nu$ satisfies
\begin{equation}
\gamma_p\le\sqrt{\nu_s\nu_t},\qquad w_p\,s_*\gamma_p\ge c_d\nu
\tag{8.4}\label{eq:8.4}
\end{equation}
for some positive measures $\gamma_p$. The square root is the geometric mean of densities relative to the
sum. Use the product of the transported endpoint norms against the common lifted reference on each sheet and
apply the vector equation and the triangle inequality. This measure is well defined by~\S~8.1. Equivalently
the upper bound is all the inequalities $2\gamma_p\le r\nu_s+ r^{-1}\nu_t$ for rational $r>0$.

Suppose a measurable label $F$ with values in a standard Borel space agrees at both ends on
the common part $\sqrt{\nu_s\nu_t}$ almost everywhere for each chosen prime. Then the conditional
probabilities given $F$ retain~\eqref{eq:8.4}. Indeed write
$\gamma_p=a\nu_s=b\nu_t$ with $ab\le1$, taking both densities zero off the common part.
The common-part condition means that $F\circ s=F\circ t$ almost everywhere for
$\sqrt{\nu_s\nu_t}$. Hence for every Borel label set $D$,
\[
 \ind_{\{F\circ s\in D\}}a\,d\nu_s
 =\ind_{\{F\circ t\in D\}}b\,d\nu_t .
\]
Both counting lifts disintegrate over $F_*\nu$, using their respective endpoints. Uniqueness
therefore gives the same conditional edge measure from both densities. Their product bound
persists, and the lower bound disintegrates using the source label. Countably many determining
tests suffice. Invariance under a group preserving $\nu$ and the label descends by uniqueness
for a countable dense subgroup and then by continuity.

For any $L$ selected primes and a Borel set $E$, suppose $R(E)$ bounds at each $x$ in $E$ the total product
weight of paths
\[
x\longrightarrow y\longleftarrow z,\qquad z\in E,
\]
with independently chosen primes. Then
\begin{equation}
\nu(E)\le\frac{R(E)}{(c_d L)^2}.
\tag{8.5}\label{eq:8.5}
\end{equation}
Indeed $(c_d L\nu(E))^{2}$ is at most the integral against $\nu(y)$ of the square of the sum over incoming
edges of $w_p\ind_E(s) b$. Expand and use $2bb' \le b^2+(b')^{2}$ and symmetry. Since
$b^2\,d\nu_t=ab\,d\nu_s\le d\nu_s$ the result is at most $R(E)\nu(E)$. The same proof applies to every
probability satisfying~\eqref{eq:8.4}.

\subsection{Both ramified marginals and a bound for returns}\label{sec:8.4}

Fix a prime with stabilized finite $e>0$. On the base with momentum form a positive matrix measure $M_p$ by
taking the outer product in the line coordinate of the packet, averaging over every other label. Use
orthonormal line coordinates, dividing entries of the value array by the square root of the number of lines.
Thus its trace is the base packet measure. The hyperplane matrix is $J M_p J^*$, with the same trace by
the last-digit condition. The diagonal of $M_p$, as a measure on the line cover, is carried by reversal
exactly to the diagonal of $J M_p J^*$ on the hyperplane cover, by~\eqref{eq:1.R}. These statements pass
to vague limits on the fixed covers, using positivity, domination by the trace and properness in both
directions. The matrices can be treated in local basis charts with permutation transitions, or on the fixed
principal $q$ cover. Normalize by surviving mass and disintegrate over momentum as above, then rotate. Thus
for the resulting probability $\nu$ on $X$ there is a positive matrix field $M_p(x)$ of trace one, supported
on the last-fiber zero-mean space, with the equality of measures
\begin{equation}
(\mathcal R_p)_*(\diag M_p\,d\nu)=\diag(J M_p J^*)\,d\nu.
\tag{8.6}\label{eq:8.6}
\end{equation}
Both diagonal laws on the correspondence are dominated by the respective counting lifts, so their common
measure is carried by the common part. Consequently~\eqref{eq:8.6} holds on almost every conditional
probability given any common label in the sense of~\S~8.3 for this cover, using the same matrix field. This
follows by multiplying the two sides by indicators of label sets and uniqueness of disintegration. It holds
jointly with~\eqref{eq:8.4} over countably many fixed primes. The eigen-equations of~\S~8.1 need not descend
under this later conditioning.

\paragraph{Which law is used where?}
The plane measure $\Phi$ in~\S~11.1 will agree on the common part of each of these covers.
Thus the law given $\Phi$ has the two estimates needed for~\eqref{eq:10.1}, even if that law
is not stationary. Section~11.3 applies the cone bound before restricting to the initial atom.
Conditioning instead on the translation subspace $W$ determined by $\Phi$ gives components
invariant under $u(W)$. We use the original $\nu$ for the vector arguments of~\S\S~12--13
and return to the $W$ components in~\S~14.

Here is the estimate used below. On a Borel set $E$ choose lifts in a bounded set, and allow a collection of
lines and a collection of hyperplanes at each source for each of $n$ distinct stabilized ramified primes.
Assume that for each choice of direction, whenever two sources in $E$ have a common target with distinct
primes, the corresponding labels at both sources are allowed. For the forward direction use the line map,
for the backward use the hyperplane map. Write $P_L$ and $P_H$ for the coordinate projections onto allowed
labels. Suppose at every such point and prime
\[
\|P_H J P_L\|\le\theta<1.
\]
Then on every probability $\tau$ carrying~\eqref{eq:8.6} we have
\begin{equation}
\tau(E)\le \frac{2}{n(1-\theta)}.
\tag{8.7}\label{eq:8.7}
\end{equation}
Indeed for each direction the target sets from disallowed labels are disjoint over the primes. Each target
law for that restriction is bounded by $\tau$ since the full target marginal is $\tau$. Their total mass
summed over primes is therefore at most one per direction. For a unit vector $v$ put $a=P_Lv$ and
$b_0=P_HJv$. The adjoint of the map $v\mapsto (a,b_0)$ has norm squared at most $1+\theta$, by expanding
$\|
a+ J^* b_0\|^{2}$ on the two indicated coordinate spaces and using the cross norm. Thus for any density
matrix at $x$ the total of the two allowed probabilities is $\le 1+\theta$. The discarded probabilities sum
to at least $1-\theta$. Integrating gives~\eqref{eq:8.7}. One can work inside a single compact chart for
$E$. More generally take a Borel choice of representative from finitely many charts, so the allowed sets
used below are measurable. Finite covering maps send Borel subsets to Borel subsets by a countable sheet
partition.

Each line is recovered from its associated row lattice by reduction modulo $q$. A hyperplane has the same
property. Thus useful bounds can be obtained from
\begin{equation}
\|P_H J P_L\|\le q^{-(d-2)/2}\sqrt{\#\{\text{allowed lines}\}\cdot\#\{\text{allowed hyperplanes}\}}.
\tag{8.8}\label{eq:8.8}
\end{equation}
This uses the sum of squares of the indicated entries. It avoids counting all two-step terminal lattices for
a single ramified prime. That count can be too expensive in large dimension.

\subsection{Supplementary two-step estimate}\label{sec:8.5}

The cone proof in~\S~10.5 uses~\eqref{eq:8.7} directly. We give a second estimate here because
its positive kernel retains the complex pairings between distinct ramified primes.
At finite level let $U_p$ act on line arrays by evaluating $J_p$ at the reversed endpoint with transport of other
labels. This is a contraction, and $V_p=\varepsilon_p^2 U_p^2$ satisfies $V_p\Psi=V_p^* \Psi=\Psi$ for the
packets $\Psi$ by~\eqref{eq:1.R} and equality of norms. For a specified spatial endpoint the block of
$V_p$ has norm at most $q^{-(d-2)/2}$. Indeed before real normalization write the chain $\Lambda \supset
Y\supset Z$, each index $q^{d-1}$. Each $Y$ determines a different initial line. The terminal hyperplanes
in $Z$ are different too since their preimages are $qY$. Hence the block is a partial permutation weighted
by single middle entries of $J$, composed with the terminal contraction $J$. Other labels use the same
transport from $Z\subset \Lambda$. The reverse block has the same bound and after scalar clearing its
index is $q^2$. For distinct primes $p,r$ with powers $q,u$, the block of $V_p V_r^*$ has norm at most
$(qu)^{-(d-2)/2}$ by uniqueness of the intermediate lattice separating the prime parts.

For scalar inputs $a$, take maps $a\mapsto a\Psi$ at index $0$ and $a\mapsto V_p^*(a\Psi)$ at the other
indices, with the common momentum variable. The pairings $Q_{ij}(a,b)$ use the Gram convention
of~\S~8.1, conjugate-linear in $a$ and linear in $b$. They give a positive matrix on every finite input
list and satisfy
\[
\begin{gathered}
 Q_{00}(a,b)=\int\bar a b\,d\nu,\qquad Q_{pp}(a,a)\le\int|a|^2\,d\nu,\\
 Q_{0p}(1,a)=\int a\,d\nu
\end{gathered}
\]
with $\nu$ the current packet probability. On distinct prime pairs the variation of the representing complex
measure is $\le (qu)^{-(d-2)/2} \sqrt{\nu_s\nu_t}$ on the correspondence grouped by spatial endpoints. This
follows from the block estimate, Cauchy--Schwarz and equal Haar densities on the two sheets. Fixed indices
and determinants make the normalization of a terminal lattice unambiguous. For each of the remaining pairs,
summing over paths gives an analogous finite bound depending on the fixed prime powers. The inequalities
pass to diagonal
vague limits via all positive rational arithmetic-mean bounds as in~\S~8.3. Properness allows one compact
test and a constant on the other side. Positivity passes first on compact tests, then on bounded Borel tests
by $L^2$ approximation using finite degrees and the bounds. Normalize by surviving mass. For an agreeing
label on all these covers, disintegrate the complex measures using their two densities against the counting
lifts, as for~\eqref{eq:8.4}. For positivity and the displayed identities multiply all test inputs by the
same indicator of a label set and use countably many rational combinations of determining tests, then the
same $L^2$ extension. This proves preservation of the positive kernel including under the conditioning
of~\S~11.

In particular if $D$ bounds the number of terminal frames in $E$ from each frame of $E$ for each ordered
distinct pair, Cauchy--Schwarz against the unit index-$0$ input and the arithmetic mean of the lifts give
\[
n^2\tau(E)^2\le \sum_{p,r} Q_{pr}(\ind_E,\ind_E)\le\big(n+n(n-1)D/q_{\min}^{d-2}\big)\tau(E).
\]
Neither estimate requires the matrix of entrywise absolute values of a whole transport operator
to be contractive.

\section{Counting constrained lattices one digit at a time}\label{sec:9}

We count local lattices constrained by a finite list of subspaces. The list will vary as a cone shrinks.
Throughout this section, lattice images are column images. To count row lattices transpose the matrices and
use the annihilator configuration. This distinction matters for a nonsplit algebra.

\subsection{Equality in a slope inequality}\label{sec:9.1}

Over an algebraically closed field, a configuration consists of a finite-dimensional space $D$ and a fixed
finite nonempty indexed list of subspaces $V_i$. Write $\deg B$ for the average of $\dim(B\cap V_i)$. Say
the configuration is semistable of slope $q$ if
\begin{equation}
\deg D=q\dim D,\qquad\deg B\le q\dim B\quad\text{for every }B.
\tag{9.1}\label{eq:9.1}
\end{equation}
Call equality subspaces tight. We will start with dimension $d$ and all member dimensions $k, 0<k<d$, so
$q=k/d$. Intersections give the structure on a subspace and images on a quotient. For $C\subset B$ the
induced degree of $B/C$ is $\deg B-\deg C$, since $B$ contains $C$. Thus tight subspaces and quotients by
them are semistable of the same slope. Conversely an extension of two such configurations is semistable if
the subspace and quotient carry exactly the induced lists, by bounding the degree of a test subspace by the
sum for its intersection and image.

A morphism is a linear map sending each indexed member into the corresponding one. Between semistable
objects of the same slope its kernel and image are tight and it sends each member onto the intersection of
the target member with the image. Indeed the two degree bounds for kernel and image must sum to equality by
rank-nullity on the members, so every deficit is zero. Degree is supermodular, since sums of intersections
are contained in intersections with sums. Sums and intersections of tight spaces are therefore tight and the
induced lists on sums are sums member by member.

Filter by tight subspaces with simple factors, meaning no nonzero proper tight subspace. The multiset of
factors up to isomorphism is independent of the filtration. To check this compare first simple subobjects.
If distinct they have zero intersection, and in their sum the quotients by each are the other, with the
indicated lists by equality. Apply induction in both quotients and the quotient by the sum. Nonzero
morphisms between simples are isomorphisms and endomorphisms of a simple are scalars by taking an
eigenvalue. Filtering source and target and successively restricting to a subobject or projecting to a
quotient therefore bounds the dimension of the morphism space by the sum of products of corresponding
multiplicities. The kernels in these bounds factor through the respective quotient or subobject with its
induced list.

Write $n_t$ for the dimension of a simple type and $a_t$ for its multiplicity in $D$. If $n_t=1$ the same
subset of indices carries its whole line at every occurrence. There is both a present and an absent index
because $0<q<1$. By additivity of dimensions along the filtration at those indices,
\[
a_t\le\min(k,d-k)\le d/2.
\]
For $n_t\ge 2$ we have $a_t\le d/n_t$. Hence $a_t/n_t\le d/2$ in every case. For a tight $B$ of dimension
$r$ with multiplicities $s_t$, put $x_t=s_t/a_t$. Then
\begin{equation}
\begin{aligned}
 \dim\operatorname{Hom}(B,D/B)&\le\sum_t s_t(a_t-s_t)\\
 &\le (d/2)\sum_t n_t a_t x_t(1-x_t)\le r(d-r)/2.
\end{aligned}
\tag{9.2}\label{eq:9.2}
\end{equation}
The last inequality is concavity with weights $n_t a_t/d$. For $r=1$ or $d-1$ the first bound is at most
$\lfloor d/2\rfloor-1$ by the single line in the subobject or quotient. Dualizing and taking annihilators
gives~\eqref{eq:9.1} with slope $1-q$, by the intersection dimension formula.

\subsection{The number of tight choices at one step}\label{sec:9.2}

Allow the members to be defined over an extension of the prime field. Assume~\eqref{eq:9.1} over the
algebraic closure. There are $O(p^{r(d-r)/2})$ prime-field $r$-spaces that are tight, and $O(p^{\lfloor
d/2\rfloor-1})$ for $r=1,d-1$. The constants here depend only on $d$ and the list length.

Indeed stratify by all the intersection dimensions. In any Grassmann graph chart use minors for the required
lower bounds. At a point of the indicated exact dimensions, the tangent vectors satisfying the linearized
equations are maps $B\to D/B$ carrying $B\cap V_i$ into $(B+V_i)/B$. To check this, project a varying basis
of $B$ into $D/V_i$. At a matrix of rank $l$, the derivatives of the size $l+1$ minors force the map on its
kernel into its image, as is seen using an invertible $l$-minor and the complementary Schur block. This also
holds at rank zero. Thus the tangent bound is~\eqref{eq:9.2}. For an integer upper bound $b$ on that tangent
dimension, choose a nonsingular Jacobian minor of size $r(d-r)-b$. Fix the other $b$ coordinates in the
prime field. The selected equations in the remaining variables have that point as an isolated simple zero.
The affine B\'ezout bound~\cite{Fulton} for isolated zeros bounds their number by the product of the degrees
over the algebraic closure, even in the presence of other positive-dimensional components. There are
boundedly many charts, strata and minors. This proves the estimate without requiring descent of the
equations themselves to the prime field.

\subsection{Why later digits satisfy the same bound}\label{sec:9.3}

Let $\mathcal{O}$ be the integers of a finite unramified extension of $\Q_p$, with uniformizer $p$. Suppose
a list of $k$-planes over its fraction field, reduced by intersection with $L_0=\mathcal{O}^d$ and passage
modulo $p$, satisfies~\eqref{eq:9.1} geometrically. Fix an upper bound on the spread of the elementary
exponents. Consider nonsingular matrices $A$ over $\Q_p$ preserving the planes. Multiply by a scalar
$p$-power to make the least elementary exponent zero and write $a$ for the descending exponents. Up to the
preceding homothety, the number of distinct column lattices of this type obtained at $p$ is
\begin{equation}
\begin{cases}
 O(p^{\rho(a)-h/2})&\text{for a cyclic step of index }p^h\text{ or its reverse},\\
 O(p^{\rho(a)})&\text{in general}.
\end{cases}
\tag{9.3}\label{eq:9.3}
\end{equation}
In the cyclic estimate the actual saving per digit is $(d-1)/2- (\lfloor d/2\rfloor-1) \ge 1/2$.

For any lattice $L$ use the reductions of $L\cap V_i$ in $L/pL$. They have the original dimensions by
saturation. Put $L'=A L_0$ and take the canonical chain
\[
L_j=L'+p^j L_0,\qquad 0\le j\le a_1.
\]
Initially the configuration on $L_0$ is semistable. Suppose this holds for $L_{j-1}$. The next subspace
$B=L_j/p L_{j-1}$ in $L_{j-1}/p L_{j-1}$ is exactly the image of $A$ from $L_0$ modulo $p$ into this
target,
since $p L_{j-1}=p L' + p^j L_0$. This is a morphism for the lists. Thus $B$ is tight and each member maps
onto its intersection with $B$.

For clarity let $L=L_{j-1}, L^{+}=L_j$. There is an exact sequence
\[
0\longrightarrow (L/pL)/B \xrightarrow{\ p\ } L^+/pL^+\longrightarrow B\longrightarrow 0
\]
where the first map is multiplication by $p$. The member reduced on $L^{+}$ maps onto $B$ intersected with
the member on $L$. Indeed any representative in $L\cap V_i$ whose reduction belongs to $B$ already belongs
to $L^{+}$. The kernel on members is the image of $p(L\cap V_i)$, exactly the quotient member on the left.
Thus the new list is semistable by the extension property. This proves the induction, also after residue
field extension.

At step $j$ put $c_j=\#\{i: a_i\ge j\}$. The dimension of $B$ is $d-c_j$ by diagonal form. The subspace to
count is defined over the prime field in a basis of the underlying $\Z_p$ lattice, since the matrices and
the chain descend. Each such $B$ determines the next lattice by inverse image. The exponent sum from~\S~9.2
is
\[
\tfrac12\sum_{j=1}^{a_1}c_j(d-c_j)=\tfrac12\sum_{i<l}(a_i-a_l)=\rho(a).
\]
Each pair is counted once per separating digit. At a cyclic inclusion or its reverse every nontrivial
dimension is $d-1$ or $1$, giving the improvement. This proves~\eqref{eq:9.3} for bounded $a_1$. There is no
flag multiplicity to insert in this chain. For comparison, with no constraint each step has at most
$G_p(d,c_j)$ choices, giving power $D(a)$ as in the exact stabilizer calculation. These steps count digits
of a lattice, whereas~\eqref{eq:1.3} counts paths to an already fixed lattice.

\section{A two-block cone estimate}\label{sec:10}

\begin{proposition}[Uniform cone bound]
For the flow~\eqref{eq:7.3} and a lift $g$ put $V(g)=g(0\oplus \R^k)$, a column plane. Use the distance
between orthogonal projections. Assume (B) for the stabilized exponents and fix a compact set $\mathcal
C\subset G$ for the test lifts. If $\nu$ is a probability invariant under $a_t$, then for $\nu$-almost
every center with lift $g$ and for every probability $\tau'$ carrying~\eqref{eq:8.4} for the good primes
and~\eqref{eq:8.6}
for the finite positive exponents,
\begin{equation}
\tau'\big\{\Gamma g': g'\in\mathcal C,\ \operatorname{dist}(V(g'),V(g))<r\big\}\le C r^\alpha
\tag{10.1}\label{eq:10.1}
\end{equation}
for $0<r\le1$ and some $\alpha>0$. The constants can be chosen uniformly on sets with bounded lifts,
bounded inverses and uniform lower constant in~\eqref{eq:10.2} below. No stationarity assumption is needed
on $\tau'$.
\end{proposition}

\subsection{The arithmetic slope}\label{sec:10.1}

Fix $\eta>0$ sufficiently small in terms of $d$ for this argument, independently of the parameter in (S).
Almost every point satisfies
\begin{equation}
\ell_1(g a_n)\ge c(g)e^{-\eta n}\qquad\text{for all integers }n\ge0,
\tag{10.2}\label{eq:10.2}
\end{equation}
by the following bounded-increment argument. Write $L=\log^{+}(1/\ell_1)$. Its difference over one step is
bounded and has integral zero on every invariant set, by truncating $L$ from above and using dominated
convergence on the differences. The pointwise ergodic theorem and telescoping give $L(g a_n)/n\to 0$ almost
surely. The same estimate with exponent $C_d\eta$ holds for the dual and every exterior power, by Section~2.
Use $\eta$ so small that these exponents are less than $1/4$. In the column convention $g^{-1} \Z^d$ is the
dual lattice, transposed.

For a proper nonzero $l$-dimensional rational column space $R$ of height $H$ (the norm of its primitive
integral exterior vector $u$), consider the decomposition of $(\bigwedge^l g^{-1})u$ by the number $j$ of
last-block factors. Under $a_n^{-1}$ these parts scale by $\exp((kl-dj)n)$. Consequently the sum of norms of
the parts with $j\le kl/d$ is at least $c' (1+H)^{-C'}$ on a compact set of $g$ with
uniform~\eqref{eq:10.2}. Indeed take $n$ the ceiling of $C\log(2+H)$ plus a sufficiently large constant. The
strictly contracting parts are $\le C_g H e^{-n}$, smaller than half the lower bound from~\eqref{eq:10.2}.
The expanding factors grow at most exponentially in $n$. All constants can be fixed on the indicated sets.
In particular the following slope constraint holds also for polynomial-height rational spaces in an
asymptotic argument.

We argue by contradiction to the uniform power bound~\eqref{eq:10.1}. Fix the compact bounds and the
positive lower constant in~\eqref{eq:10.2}. For growing integers $j$ choose counterexamples with radius
$r_j<\exp(-j^2)$ and mass greater than $r_j^{1/j}$, which is possible if no uniform power bound holds. In
fact, at exponent $1/j$ a violation with constant $e^j$ already forces $r_j<e^{-j^2}$, since a probability
is at most one. Put $P=r_j^{-1/\sqrt j}$. Thus $P$ tends to infinity, the radii are smaller than every
fixed inverse power of $P$, and the cone masses exceed $P^{-1/\sqrt j}$.

Allow all positive-determinant integral return matrices $D_0$ mapping a lift in the specified cone and
compact bounds to another up to determinant normalization. For any fixed $C$ we may use all with entries
$\le P^C$ in absolute value. They take the center plane into itself up to $O(P^C r_j)$ in off-plane
projection on unit vectors. Indeed change the input plane to the initial plane, whose image is the terminal
plane, then use the two angle bounds. This collection includes the cleared returns along two edges through a
common neighbor whenever the prime sizes are polynomial in $P$ with fixed exponent and the local depths are
bounded. To see the height bound, choose the same clearing at fixed types and primes. The determinant is
then polynomially bounded, and the normalized real matrix is the terminal lift times the inverse initial
lift, including the needed integral basis change. We need this freedom in the polynomial exponent for the
quadratic case below.

Take a nonprincipal ultrafilter on this sequence. Real sequences bounded by a fixed power of $P$ on a filter
set, modulo those smaller than every inverse power on filter sets, give a field $E$. Every nonzero class has
a representative bounded below by an inverse power on a filter set, hence an inverse there. Rational
sequences with numerators and denominators of polynomial size form a subfield $F$, since a nonzero fraction
of this size is separated from zero by an inverse power. Every finite list of polynomial identities and
nonvanishings over $F$ holds exactly for representatives on a filter set.

The centers give a $k$-space $V$ over $E$. For every $F$-subspace $R$ of $F^d$,
\begin{equation}
\dim(V\cap R_E)\le q\dim R,\qquad q=k/d.
\tag{10.3}\label{eq:10.3}
\end{equation}
Indeed a basis gives rational spaces with primitive exterior vectors of polynomial height after clearing
denominators. The low-$j$ components above cannot all vanish in $E$, even after dividing the exterior vector
by its height. A larger intersection would make all those components zero, by extending a basis of the
intersection. Let $\mathcal A$ be the unital $F$-algebra generated by all sequences of returns of polynomial
size, with arbitrary fixed exponents allowed for the individual sequences. Its elements preserve $V$ because
every fixed power of $P$ times $r_j$ represents zero in $E$. Choose a finite $F$-basis from products of the
generators. Its representative matrices have polynomial height. For each fixed $C$ on a filter set these
representatives span over $\Q$ every actual return bounded by $P^C$. Otherwise choose one unspanned return
at each failing index and use identities elsewhere. A nonvanishing rank minor of bounded polynomial height
witnesses independence over $F$, a contradiction. The same argument ensures that any fixed finite collection
of exponents can be used together. This choice precedes the determination of a large prime range.

\subsection{Construction of a finite semistable configuration}\label{sec:10.2}

We supply the finiteness argument, since preserving just one arbitrary reduction of $V$ would not
give~\eqref{eq:9.1}. Work in an algebraically closed overfield containing $E$ and enough independent
transcendentals. Let $K_1$ be the algebraic closure of $F$ there. Take the irreducible algebraic locus of
$V$ over $F$ in the Grassmannian, given by all its polynomial relations. Over $K_1$ its finitely many
irreducible components $Z_1,\ldots,Z_s$ are permuted transitively by Galois. Indeed a proper orbit union
would descend to a proper closed subset over $F$ by descent of its homogeneous ideal, contradicting
irreducibility. Each component consists of $\mathcal A$-invariant planes. The point $V$ is generic on one
component over $K_1$ by equality of transcendence degrees under algebraic extension.

For $B$ over $K_1$ define $\deg B$ by averaging the generic intersection dimensions with the $s$ components.
For any fixed finite list of spaces $B$ these generic values occur simultaneously on a dense open of each
component, by minors. Degree is supermodular and Galois invariant. Its values have denominator dividing $s$.
A positive maximum of $\deg B-q\dim B$ would have a unique maximizing space of largest dimension, since two
different ones give a larger sum space also attaining the maximum. It would descend to $F$ by row reduction.
For $F$-spaces all the generic dimensions agree and equal the dimension at $V$,
contradicting~\eqref{eq:10.3}. Thus~\eqref{eq:9.1} holds in this generic sense.

Choose a filtration of $K_1^d$ by tight spaces with simple successive subquotients for this degree, refining
whenever there is an intermediate tight space. On each component the induced families in each subquotient
are rational maps on a dense open where all relevant ranks are constant. The generic inequalities on each
simple factor are strict at every nonzero proper test space. They continue to hold generically for test
spaces defined over a larger algebraically closed field, where the generic member is taken independently
over the test space. In detail, for a given test space, having at least specified generic intersection
dimensions on the several components is a closed rank condition on the test space. On charts require the
corresponding minors after substitution to vanish identically in each component's function field, a system
over $K_1$ by expansion in a basis of the finite span of the coefficient functions. A solution in an
extension therefore gives one over $K_1$ by the Nullstellensatz. This proves the strict assertion, with
deficit at least $1/(sd)$ since the slope is $k/d$.

Choose $t$ independent generic points on each component over $K_1$, jointly generic on the product of the
components with these multiplicities, with $t>2d^4$. Repetitions on zero-dimensional components are
allowed. At those points the filtration still has the required total degrees at each stage. For an arbitrary
test space in one of its simple factors, its coordinates add at most $d^2$ to transcendence degree over
$K_1$. At most $d^2$ of the $st$ points can therefore cease to be generic on their own component over
those coordinates. Indeed the full tuple loses at most $d^2$ in relative transcendence degree, and its
relative degree is at most the sum of the individual relative degrees. A nongeneric point loses at least
one. The average possible increase of intersection dimension is at most $d^3/(st)<1/(sd)$. Thus each
simple subquotient with the sampled list is semistable. By the extension argument of~\S~9 the full sampled
configuration is semistable. This use of simple factors avoids a possible jump at a moving equality
subspace.

There is a useful refinement for $d=2g$ and $k=g$. Unless the geometric locus consists of precisely two
points, the sampled list can be taken so that \emph{each member occurs at strictly fewer than half of the
indices}. Positive-dimensional components have distinct jointly generic samples. For a zero-dimensional
locus all points occur equally often and a singleton is impossible by~\eqref{eq:10.3} applied to the
descended plane. In the two-point case the planes are complementary by semistability applied to their
intersection. We will use primes that do not split this pair.

\subsection{Transfer to local fields}\label{sec:10.3}

Only the following finite data are now required. The list consists of $k$-spaces preserved by the chosen
algebra basis, with~\eqref{eq:9.1} holding over the algebraic closure. Use affine Grassmann charts with
identity pivot minors. Invariance is polynomial. Retain the nonzero minors witnessing all distinct pairs of
sampled members by adjoining their inverses as variables. Failure of~\eqref{eq:9.1} is a finite union over
dimensions, charts and tuples of lower bounds on the intersection dimensions whose average is too large.
Each failure system is given by minors. Its emptiness has a finite certificate expressing $1$ in the
equation ideal, by the Nullstellensatz. Keep the certificates of the degrees that worked for the sampled
tuple. Thus existence of a list with these certificates is a finite polynomial system over $F$ in the list
coordinates and the certificate coefficients. It has a solution over $K_1$, again by the Nullstellensatz.

Use a primitive element of one finite extension of $F$ for that solution. Retain a monic defining polynomial
with nonzero discriminant and power-basis coordinates of the data. Reducing the identities by the polynomial
is a finite list of identities over $F$. They transfer exactly on a filter set. All rational heights in this
fixed list are bounded by fixed powers of $P$ there. Exclude primes dividing denominators or the numerator
of the discriminant, and any denominators in the chosen basis matrices. The product of the excluded integers
has polynomial size, giving $O(\log P)$ exclusions. At every other prime there is a simple root over a
finite residue extension, lifting by Hensel's lemma to its unramified ring. The identity pivots ensure
saturated reductions, the identities give exact invariant planes in characteristic zero, and the
certificates give geometric semistability after reduction. No irreducibility of the specialized polynomial
is necessary. For any fixed power range all its actual returns preserve the planes on a filter set by the
spanning assertion. The dual annihilators reduce to the annihilators of the reductions by the unit pivots.

In the exceptional two-point case the coordinates in affine pivot charts are defined over a quadratic
extension of $F$. Indeed the orbit has two elements, and the conjugates have the same pivot positions. If
$P_1,P_2$ are the projections for the complementary planes, conjugation interchanges them. Taking a
generator $\sqrt a$ of the quadratic extension, the product $\sqrt a(P_1-P_2)$ is fixed by conjugation. Thus
there is an $F$-matrix $D$ acting by $\sqrt a$ on one plane and $-\sqrt a$ on the other for some nonsquare
$a\in F$. It commutes with the basis of $\mathcal A$, with $D^2=a I$. Transfer these rational identities
exactly. The rational representatives $a_j$ are nonsquares on a filter set. Otherwise rational square roots
of polynomial height would give a square root in $F$. The quadratic fields of the $a_j$ have discriminants
of polynomial size in $P$ by clearing denominators and removing squares. Exclude also primes of denominators
of $D$ and primes of the numerator and denominator of $a_j$.

\paragraph{Inert primes for a varying quadratic field.}

In the exceptional case we need many inert primes for a field that varies with the index.
The algebra of returns was chosen for all fixed polynomial ranges in~\S~10.1. We can therefore
choose an integer $A\ge 3$ now so that the absolute field discriminant $D_*$ is at most $P^A$
on a filter set. By quadratic reciprocity choose a reduced class modulo $D_*$ on which the
quadratic character is $-1$. Take an auxiliary prime $l$ in $(P^A,2P^A]$ by the prime number
theorem. Combining our class with each nonzero residue modulo $l$ gives $l-1\gg P^A$
distinct reduced classes modulo $D_*l\le2P^{2A}$. Linnik's theorem~\cite{Linnik} supplies
a distinct inert prime in each class up to $Y=C_L P^{2AL}$. Condition (B) removes at most
\[
 C Y^{1/(4L)}\ll P^{A/2}.
\]
Discarding also primes $\le P$ and the $O(\log P)$ exclusions leaves at least $P^2$ choices.
At each retained prime the reduction of $D$ has no eigenline over the prime field. Each
nonsingular integral return in the fixed power range commutes with $D$, as does its adjugate.
Neither can reduce to rank one, since its image would be such a line.

Outside this case remove the exclusions and exceptions of (B) from $[P,2P]$. In either case
we have at least $P^{1/2}$ usable primes of polynomial size on a filter set. Their size and $b$
now fix the range of returns to which we apply the spanning assertion.

\subsection{Strict counts for the two ramified directions}\label{sec:10.4}

At a selected prime, a ramified first move of depth $e$ gives a row lattice of type $(e,\ldots,e,0)$ or
$(e,0,\ldots,0)$. In a return through a second, distinct prime, the local row lattice of the return at the
first prime is exactly this lattice up to a known homothety. This follows because the second change of row
basis and the final integral basis change are units there. Use minimal integral clearing at each prime. For
two forward edges to the common neighbor take the reversal at the second prime, and likewise with the
directions exchanged. Thus a possible initial label is counted by the row lattices of this type of the
returns. Use~\S~9 on transposes and the annihilator list. In particular for either direction the count is
\[
O\big(p^{e(\min(k,d-k)-1)}\big).
\]
Indeed the single line factor of a tight subspace of dimension one or a tight quotient of dimension one has
multiplicity at most $\min(k,d-k)$ by~\S~9.1, and this applies at every digit with the same member
dimensions. If $k\ne d/2$ this is strictly better than $p^{e(d-2)/2}$, by at least $p^{1/2}$ as a factor.

Let $k=d/2=g$. In the inert case both counts vanish by the rank-one test, applied to the return for a line
and to its adjugate for a hyperplane. In the other case take the reduction of that rank-one matrix, writing
it as $u v$ with a column $u$ and row $v$ over the prime field. It preserves the sampled members, by
invariance in characteristic zero and saturation, including for the adjugate. For each member either it
contains $u$ or it lies in $\ker v$. At most half can contain $u$ by~\eqref{eq:9.1}, and at most half can
lie in $\ker v$ by its dual. These two sets of indices must therefore be complementary halves.
Fix the half in $\ker v$. It contains two distinct $g$-planes, whose span has dimension at
least $g+1$. Its annihilator has dimension at most $g-1$. The other half constrains $u$ to an
intersection of dimension at most $g-1$ as well. Independence over the prime field persists
under extension, so in each space the number of prime-field directions is at most
\[
 \frac{p^{g-1}-1}{p-1}=O(p^{g-2}).
\]
There are boundedly many choices of halves. A first label uses just one projective count.
For a line lattice take the row span of the reduction, determined by $v$. For a hyperplane
lattice take the left kernel of the reduced adjugate $uv$, determined by $wu=0$ for rows $w$.
Indeed the product with the adjugate vanishes modulo $p$ and the dimensions agree.
By Section~9 each later digit costs $O(p^{g-1})$. Hence the exponent in either count comes from
\[
 p^{g-2}p^{(e-1)(g-1)}=p^{e(g-1)-1}.
\]
Thus even in the balanced case the two-sided norm in~\eqref{eq:8.8} tends to zero.

\subsection{Proof of the cone bound}\label{sec:10.5}

At least half the usable primes are of one kind, good or ramified. In the ramified case use as allowed sets
the local first labels occurring in returns through distinct primes in the relevant direction, over the
entire cone in the specified lifts. They can even be enlarged to all labels arising from the bounded
integral matrices preserving the specialized lists, with the commuting condition in the inert case. The
bounds of~\S~10.4 and~\eqref{eq:8.8} give $\theta=O(P^{-1/2})$, so~\eqref{eq:8.7} contradicts the lower
mass bound.

In the good case use the cyclic sums selected in~\S~8.2.

For distinct primes the local endpoints determine the terminal row lattice and the intermediate lattice by
primary decomposition, since at one prime the other move is an integral unit. This assertion uses left
multiplication on the moving row basis, so the first local row lattice is unchanged by the second prime. At
each prime the endpoint is a cyclic inclusion or the reverse up to homothety. Thus~\eqref{eq:9.3} with the
weights saves at least $p^{-1/2}$ and similarly at the other prime. For equal primes,~\eqref{eq:8.3}
or~\eqref{eq:1.3} gives weight $O(p^{-\rho(a)})$ per endpoint of type $a$, with boundedly many types. The
weak part of~\eqref{eq:9.3} pays for all of them including the diagonal. Consequently~\eqref{eq:8.5} bounds
the cone probability by
\[
O(1/L_0+1/P),\qquad L_0\ge P^{1/2}/2\quad\text{primes used}.
\]
This again contradicts the counterexamples. Products of equal primes here use all their cleared step types
from~\eqref{eq:8.3}, with bounds uniform since $d$ is fixed. This proves~\eqref{eq:10.1} because
$P^{-1/2}=o(P^{-1/\sqrt j})$ along the chosen sequence. The argument allows a different probability $\tau'$
for each cone, with the same stabilized prime categories and subject only to the specified laws.

\section{Conditional entropy forces a unipotent symmetry}\label{sec:11}

Assume (B) and let $\nu$ be any probability on $X$ with the laws~\eqref{eq:8.4}
and~\eqref{eq:8.6} as in~\S~10, invariant under $a_t$. Let $T$ be right translation by $a_1$, and $U$ the
additive matrix group
\[
u(v)=\begin{pmatrix} I_m & v\\0&I_k\end{pmatrix},\qquad T(xu(v))=(Tx)u(e^d v).
\]
We will obtain invariance of the conditional measures along $U$ under a nonzero linear subspace of
translations. We include the details of the conditioning, because ordinary positive entropy alone would not
give this conclusion by the argument below.

\subsection{Measures on the expanding planes}\label{sec:11.1}

There is a measurable map $\Phi(x)$ to positive locally finite nonzero measures on $\R^{mk}$ up to positive
scalar, with zero in their support. It has the following properties.

\begin{itemize}
\item $\Phi(Tx)$ is the pushforward of $\Phi(x)$ by $v\mapsto \exp(d)v$. The analogous relation holds almost
surely for every fixed real time.

\item In any of a countable family of small product charts $x=s(z)u(v)$ with $v$ in an open ball, $\Phi(x)$
on the local plane is the conditional measure in the $v$ coordinate, centered at $v$, up to scalar. On a
common conull set, if $x'=xu(w)$ in the same plaque (same $z$), then $\Phi(x')$ is the translate of
$\Phi(x)$ by $-w$ on the whole plane.

\item $\Phi$ satisfies the common-label condition in~\S~8.3. Also, any measurable $T$-invariant label is
constant almost surely along the conditional measures on the local plaques. The last assertion by itself
does not imply the common-label condition in~\S~8.3 for an arbitrary invariant label.
\end{itemize}

Here and below measures modulo scale can be represented by dividing by the mass of the open unit ball. This
is a standard Borel description, using integrals of a countable family of continuous compactly supported
functions.

Use countably many relatively compact product boxes with smaller interiors still covering the space. Such
boxes are obtained from a local section of $G/U$ and small balls in $U$. Include their integer time
translates, with the plane coordinates dilated by the time action. Disintegrate the restriction of $\nu$ in
each box over its transverse coordinate. Almost every point is in the support of its plaque conditional. On
overlaps the conditionals are proportional on common subplaques, after the plane coordinate change. In
detail, on a product region of the overlap the transverse coordinates are related by a local diffeomorphism
and plane coordinates by a translation depending on the transverse coordinate. Restrict the two
disintegrations to this region and normalize on its plane sections. Uniqueness gives identical probabilities
at almost every point of the region. One can use countably many such regions, allowing finite unions of
rational plane balls over a small common transverse neighborhood wherever the transition uses a single
branch. In particular for a point in both boxes, equality up to one scalar holds on any compact subball of
the common plane domain connected to that point through the domain. Cover that subball and a connecting path
by finitely many small balls with the same transition branch on a common transverse neighborhood, including
a neighborhood of the point. The transition is a translation there by uniqueness along the $U$ action. Using
the union in the preceding restriction gives one scalar even across gaps in the support. Exhaustion gives
consistency on the connected overlap at the point. This argument removes only countably many null sets.

Almost every $x$ has $T^{-n}x$ in a fixed smaller box for arbitrarily large positive $n$, by recurrence on
each member of the countable cover. Recall that for an invertible probability-preserving transformation the
nonreturning part of a set has disjoint successive translates and is null, which also gives infinitely many
returns. The corresponding translated boxes give centered balls of radii tending to infinity in the plane of
$x$. Their conditionals are just the dilated original ones by invariance. The preceding compatibility on
common centered balls constructs $\Phi$ by normalization on the unit ball and exhaustion. This is measurable
by choosing the first adequate box for each integer radius. For integer covariance, each expanding box at
$x$ corresponds under $T$ to one at $Tx$ and the conditionals correspond by plane dilation up to
normalization. The construction agrees with any added countable charts by the same compatibility. Adding the
translates by a fixed real time proves that covariance as well. For two conull points on a common local
plaque, an arbitrarily large centered ball from the first construction contains the second point in its
interior with arbitrarily large margin. Both use the same conditional on this plaque of the large box. This
proves the whole-plane translation assertion. Null sets can always be removed in the original countable
boxes so their conditionals are carried by the common conull set.

For the assertion about invariant labels it suffices to treat a bounded invariant function $f$. Couple two
conditional samples on the same plaque in one box using the transverse marginal of the restricted measure.
Both marginals are bounded by $\nu$ before normalization. The two negative iterates approach each other
because of the uniform contraction in $U$. Approximate $f$ in $L^1(\nu)$ by a continuous compactly
supported function and compare at negative iterates, using invariance to bound both approximation errors.
Uniform continuity in a left-invariant quotient metric proves equality of the two $f$ values almost surely.
A countable set of tests handles labels.

On a finite Hecke cover the counting lifts $\nu_s$ and $\nu_t$ are $T$-invariant. For either lift the plane
measures are the pullbacks of the respective endpoint plane measures. This follows in small sheets by
disintegration and on the entire plane by the same recurrence and dilation construction. In detail one may
start with evenly covered boxes on the base, all their sheets, and their time translates. Each translated
sheet still maps bijectively to its translated box. For their sum the derivatives of the two lifts with
respect to the sum are $T$-invariant, hence constant along the plaque conditionals of the sum by the
previous paragraph. Each lift therefore has the same plane measures as the sum at almost every point of that
lift, locally and then globally by expansion. On the common part the two endpoint measurements agree. This
gives the common-label condition in~\S~8.3.

It is important here that a correspondence is locally given by left multiplication. It commutes with right
$u(v)$ in the same coordinate $v$ at both ends. Thus there is no further linear change of the plane variable
when comparing the two conditional measures.

\subsection{Stabilizers and their conditioning}\label{sec:11.2}

Let $J(x)$ be the closed subgroup of translations preserving $\Phi(x)$ up to scalar. Closedness follows from
continuity against compactly supported tests. The scalar is unique and continuous on the subgroup, by taking
a ratio of integrals of a fixed nonnegative compact test of positive original integral. The subgroup is
measurable as a closed set. For example the condition on a translation is the vanishing of all cross
products of integrals against pairs of tests before and after translation. On a compact ball test a
uniformly convergent sum of bounded absolute discrepancies for a countable family by taking its minimum,
computed on a dense subset. This detects intersection with closed balls. We have $J(Tx)=\exp(d) J(x)$.

Almost surely $J$ is a vector subspace and the scalars are all one. For the first assertion the maximal
vector subspace $W$ of a closed subgroup is the set of vectors whose rational multiples are in the subgroup.
In the orthogonal complement the remaining subgroup is discrete, since a sequence tending to zero with
convergent unit directions would by integer multiplication give a new line. If nonzero, its shortest nonzero
length there is positive and finite, and is multiplied by $\exp(d)$ under $T$. An invariant probability
gives this event measure zero, by partitioning the positive lengths into geometric intervals. For
measurability, $W$ is the common zero set of the continuous distance tests $\dist(r v,J)$ over rational $r$,
so the preceding compact-minimum argument applies. Orthogonal projections onto $W$ and an orthonormal basis
can be chosen measurably by minimizing distances and using the coordinate vectors. The shortest positive
perpendicular length is then measurable by the same compact tests. On $W$ the logarithm of the scalar is a
continuous additive function, hence linear. Its norm is divided by $\exp(d)$ under $T$ and therefore
vanishes almost surely.

Consequently $W(x)$ is invariant under $a_t$ for each fixed $t$, depends only on $\Phi$, and is constant
along the conditional plaques by translation covariance. Conditioning on $W$
preserves~\eqref{eq:8.4},~\eqref{eq:8.6} and $a_t$ invariance almost surely, by~\S~8.3 and integration. The
conditional probabilities are invariant by the fixed subgroup $u(W)$ in each component. Indeed in any box,
disintegration by a label constant on the conditional plaques just disintegrates the transverse marginal.
The remaining plaque conditionals are unchanged, and invariant by the indicated translations wherever both
tests are inside the plaque. Integrating the derivative of any compactly supported box test in such a
direction thus gives zero. A smooth partition of unity gives the assertion for compactly supported tests on
$X$, and integrating this derivative along any finite flow segment gives invariance. This reasoning holds
simultaneously on a countable determining family of differentiable tests, extended by local $C^1$
approximation. The same conclusion holds if the conditioning includes any other $a_t$-invariant labels
satisfying the common-label condition in~\S~8.3, by the invariant-label argument in~\S~11.1. In particular
it applies when a second plane, expanding for the inverse time, is used as well.

\subsection{Excluding the zero subspace}\label{sec:11.3}

Suppose $W=0$ on a set of positive measure. Restrict and renormalize on this set. Both correspondence laws
remain valid since $W$ depends on $\Phi$. The construction of $\Phi$ agrees almost surely with the old one
on this restriction, by the invariant-label argument, and covariance still holds. Now $\Phi$ distinguishes
points of the common conull set on every one local plaque. Otherwise the difference of two plane coordinates
would be in $J$, which is zero almost surely.

Use a countable Borel partition $\mathcal{P}$ with a bounded number of successors per atom with the
following properties.

\begin{enumerate}
\item Each atom lies in one small product box of~\S~11.1, with compact closure in that box. If $x,x'$ are in
an atom there is a small unique displacement $x'=x\exp V$ using the indicated local lifts. It has norm at
most $\rho$ for a fixed small $\rho$.

\item For a pair in the same atoms at consecutive times the next displacement is $\Ad(a_1^{-1})V$.
\end{enumerate}

For construction, split into bands $j\le \log^{+}(1/\ell_1)<j+1$. In each band choose a maximal separated
net at radius $r_j=c\exp(-C(j+1))$ and disjointize the covering balls within that band. Each net is finite
by~\S~2. Use the left-invariant group metric and small product coordinates, with $C$ large and then $c$
small. The chart bound in~\S~2 puts each atom well inside a product box with injectivity through any needed
fixed enlargement of its radius. Right translation by $a_1$ is uniformly Lipschitz and changes bands by a
bounded number, so successive radii have bounded ratios. Every possible next center lies within a bounded
multiple of $r_j$ of the image of the current center. In each possible next band, disjoint smaller balls
about these centers have comparable volumes in a group chart. This gives a common finite bound $D_0$ for the
number of successors. Decrease $c$ to fit all fixed enlargement factors inside the injectivity radii. Then
the conjugated and the next local displacements must agree. Include the countably many product charts
in~\S~11.1.

Write $Z_j$ for the partition label at time $j$. Use conditional Shannon entropy averaged over the
conditioning data. We claim
\begin{equation}
H(Z_1,\ldots,Z_n\mid Z_0,\Phi)=o(n).
\tag{11.1}\label{eq:11.1}
\end{equation}
No finiteness of the entropy of $Z_0$ is needed. Encode the successor by an index from $1$ to $D_0$ in a
fixed list for the current atom.

We give details for the neutral coordinates. In an atom with box coordinates $(z,v), (\Phi,z)$ identifies
the point almost surely, by the preceding injectivity along the plane. Thus the next label has conditional
entropy zero given the current label, $\Phi$ and $z$. This follows directly by disintegrating on those three
variables, since their fibers in the conull set are singletons. There are finite transverse labels $Q$,
defined by finite small grids in $z$ in finitely many atoms and constant on the rest, for which
\[
H(Z_1\mid Z_0,\Phi,Q)<\eta
\]
for any $\eta>0$. Choose nested grids with null boundaries for the corresponding restricted transverse
distributions and exhaust the atoms. Conditional expectations on the increasing information converge in
$L^2$ for bounded tests by orthogonal projection onto an increasing sequence of closed subspaces with
dense union in the limiting subspace. Apply this to the finitely many successor indicators and use
continuity and boundedness of entropy on this finite alphabet. We use the chain rule and the decrease of
conditional entropy on adding information, which follow by expanding joint probabilities and concavity of
$-t\log t$.

Take a further initial partition $\mathcal{R}_\varepsilon$ of sufficiently small diameter $\varepsilon$,
refining $\mathcal{P}$, so initial displacements in its atoms have norm $\le \varepsilon$. This has finite
cost given $Z_0$ since only finitely many atoms exceed a prescribed diameter and they have compact closure.
Two points with this initial label and common names through $j$ have displacements
\[
V_j=\Ad(a_1^{-j})V_0.
\]
Except for the upper right block entries, all entries of $V_j$ are $O(\varepsilon)$, since they are neutral
or contracting. Its norm is $\le \rho$. Thus in any of the finitely many boxes used by $Q$ their time-$j$
transverse coordinates differ by at most $C_Q\varepsilon$. Indeed $\exp V_j$ is $O(\varepsilon)$ from the
exponential of its upper right part, which moves inside a single $U$ plaque in local group coordinates. For
clarity, take the boxes inside translated copies of a fixed larger product chart at the identity, with small
lift coordinates, so comparison of the two representatives takes place in that larger chart. The transverse
quotient map on the larger chart is smooth and constant on local right $U$ cosets. The bound uses the
displacement of the local lifts from property $1$. It needs no uniform transverse coordinate estimates on
the discarded atoms.

Hence $Q$ at time $j$ is predictable from $\mathcal{R}_\varepsilon$ and the prefix up to $j$ with error
probability tending to zero uniformly in $j$. Pick a representative per nonempty prefix cell. An error is
possible only within $C_Q\varepsilon$ of a grid boundary in a selected atom, a set of probability $o(1)$ by
stationarity and the boundary choice. Its conditional entropy is bounded by the binary entropy of the error
probability plus that probability times logarithm of the number of labels of $Q$, by recording the error
indicator. Choose $\varepsilon$ so this is $\le \eta$. Since $\Phi(T^j x)$ is a function of $\Phi(x)$, the
chain rule now gives
\[
H(Z_1,\ldots,Z_n\mid Z_0,\Phi)\le H(\mathcal R_\varepsilon\mid Z_0)+2n\eta .
\]
This proves~\eqref{eq:11.1}. To see the chain rule step explicitly, put $Q_j=Q(T^j x)$ and let $C_j$
consist of $\mathcal{R}_\varepsilon, \Phi$ and $Z_0$ through $Z_j$. Then
\[
\begin{aligned}
 H(Z_{j+1}\mid C_j)&\le H(Q_j\mid C_j)+H(Z_{j+1}\mid Z_j,\Phi(T^j x),Q_j)\\
 &\le\eta+\eta.
\end{aligned}
\]
Summation gives the displayed bound without a hypothesis on entropy along neutral leaves.

For the lower bound the conditional law given $\Phi$ carries~\eqref{eq:8.4} and~\eqref{eq:8.6} almost
surely. Choose a positive-measure subset of one initial atom with bounded lifts and uniform~\eqref{eq:10.2},
and with conditional probability of that initial atom given $\Phi$ at least some fixed $\tau>0$. This is
possible by countable exhaustion since the conditional probability is positive almost everywhere on the
atom. For every point in the subset the whole common name through $n$ has its last $k$-dimensional column
planes within $C\exp(-dn)$ of the point's plane. Indeed the expanding block of $V_0$ has that bound by
property $2$, and setting it to zero makes the exponential preserve the last coordinate space.
The exponential and the plane map are Lipschitz on these compact bounds. Apply~\eqref{eq:10.1}
with $\tau'$ the law given $\Phi$, using the original invariant law for the centers. This bounds
the mass of the name including its initial atom by $C'\exp(-d\alpha n)$. Dividing by the
conditional probability of that atom gives at most $C'\exp(-d\alpha n)/\tau$ given $Z_0,\Phi$.
The full-measure qualification is simultaneous by countability of the primes and uniformity
over these centers. If the chosen set
has measure $\delta_0>0$, integrating the negative logarithm of the conditional name probability there gives
the lower bound
\[
 H(Z_1,\ldots,Z_n\mid Z_0,\Phi)
 \ge\delta_0\big(d\alpha n-\log(C'/\tau)\big).
\]
The integrand is nonnegative elsewhere. This contradicts~\eqref{eq:11.1}. Thus $W\ne 0$ almost surely.

By~\S~11.2 the components over $W$ are now invariant under block time and a nonzero $u(W)$
almost surely. We use them for Fubini and measure classification in~\S~14.
As explained in~\S~8.4, Sections~12--13 use the original rotated probability $\nu$,
which still carries the Gram vectors and their spherical equations.

\section{Excluding a rational alternating form}\label{sec:12}

Suppose there is a rationally equivariant nonempty
finite list of lines of nondegenerate alternating column tensors on a positive measure invariant event, in
dimension $d=2g\ge 4$. The action on a matrix $B$ of such a tensor is $B\mapsto A B A^{\top}$. If there are
infinitely many stabilized ramified primes of finite exponent, restrict to the event and sample a line
uniformly as for the marks in~\S~6. The two ends of~\eqref{eq:8.6} have the same marked probability. With
probability tending to one at each end the tensor line admits a perfect integral representative at $p$.
Indeed each rational nonsingular matrix is perfect outside finitely many primes, so use bounded convergence
on a choice of lifts.

But two such lattices for the same rational pairing up to scale have exponents symmetric around a common
center. In coordinates perfect at the source, the $p$-dual of the target has opposite elementary exponents
in reverse order and is a scalar multiple of the target if the latter is perfect up to scale. Neither
$(e,\ldots,e,0)$ nor its reverse up to homothety has this symmetry when $d>2$ and $e>0$. This contradicts
the two marginal probabilities. The same argument works for symmetric invertible tensors.

If the stabilized ramified list is finite outside the exceptions of (B), infinitely many stabilized good
primes are available. We give the compression argument for that case. In the rest of~\S~12, available primes
are the stabilized good primes.

Suppose $d=2g$ with $g\ge 2$. We show that no nonzero finite-norm section from~\S~8.1 satisfying the
determinant-one spherical equations at the available primes can exist on the space marked by rational lines
of nondegenerate alternating tensors in the column tensor square. Normalize such a section $v$ to norm one.
The matrices of the tensors are skew, with action $B\mapsto A B A^{\top}$. Use $B$ as the pairing on the row
lattice.

\subsection{Compression of operators}\label{sec:12.1}

At an available odd prime $p$ call the marked point good if $B$ can be scaled to give an integral perfect
pairing on $\Z_p^d$. This is a condition on the line, independent of integral basis. Let $P$ be the
orthogonal projection onto this event, $w=Pv$. Then
\begin{equation}
\|v-w\|\longrightarrow0
\tag{12.1}\label{eq:12.1}
\end{equation}
because each rational nonsingular matrix is integral invertible at all but finitely many primes, and the
squared measure on the marked cover is finite.

At a good point choose a representative of the pairing whose determinant is a local unit. For
determinant-one moves the destination is good exactly when the new row lattice is self-dual for this same
pairing. Indeed its determinant valuation in the new basis is unchanged, so any rescaling restoring
perfection has valuation zero. The self-dual lattices are the orbit of the compact base lattice under
$\Sympl(2g,\Q_p)$, by symplectic basis completion over $\Z_p$. The elementary divisors of a pair are the
paired exponents
\[
a(\lambda)=(\lambda_1,\ldots,\lambda_g,-\lambda_g,\ldots,-\lambda_1),\qquad \lambda_1\ge\cdots\ge\lambda_g\ge0,
\]
by the symplectic Cartan decomposition~\cite{BT,Macdonald}. They specify one compact orbit. Write
$X_\lambda$ for the sum on good points over this relative type of self-dual lattices, with coefficient
$p^{-\rho_C(\lambda)}$, where
\[
\rho_C(\lambda)=\sum_i(g-i+1)\lambda_i,\qquad \rho(a(\lambda))=\sum_i(2g-2i+1)\lambda_i.
\]
Each local lattice has one ambient marked branch by~\S~1. Therefore compression $R(T)=P T P$ on the good
subspace is zero for an unpaired $\SL$ type, and
\begin{equation}
R(C_p(a(\lambda)))=p^{-b(\lambda)} X_\lambda,\qquad b(\lambda)=\sum_i(g-i)\lambda_i.
\tag{12.2}\label{eq:12.2}
\end{equation}
The $X_\lambda$ are a commuting self-adjoint representation of the spherical sums of the symplectic group.
To verify multiplication, choose a symplectic basis of the initial local lattice and follow a chain of good
vertices. In the initial coordinates these are exactly the self-dual lattices with each successive relative
position prescribed. The pairing at each step in the new coordinates is the transported pairing up to a
unit. At a prescribed endpoint all paths have the same evaluation by the rational composition and level rule
of~\S~8.1. Reversal has the same type, so the change-of-variable rule gives adjunction.

Here are details of positivity on the joint spectrum of these compressed sums. They are needed to invoke a
unitary coefficient theorem. Write $K'=\Sympl(2g,\Z_p)$, and use the self-dual lattices of the standard
local form as model vertices. Temporarily add to each good point a perfect representative of the line,
distributed by probability Haar measure on its $\Z_p$-unit multiples. A determinant-one change between good
points carries this law exactly to the corresponding law. Lift sections constantly in this extra variable.
Choose a symplectic identification of the model root with the initial lattice, with probability Haar choice
in the $K'$ torsor. These operations are measurable by choosing an identification for each of the countably
many rational line representatives and using a diagonal similitude for a unit multiple.

For any finite list of model vertices, transport them by this identification. Each determines a unique local
lattice, hence an ambient evaluated section value at the corresponding branch, transported into the initial
fiber. Integrate the Gram matrix of the list for an arbitrary good section $u$ over the starting space,
representatives and identifications. Only finite congruence quotients are needed to specify the finite
vertex images. For a pair consisting of the root and a vertex of type $\lambda$ the entry is the pairing on
$u$ of the type average, $X_\lambda$ divided by its weighted degree.

The same entry rule holds for any pair with that relative type. In fact reroot at its first vertex. The
image of that vertex is uniform among its neighbors of the prescribed type relative to the old root. The
reverse edge has the same degree. Conditional on this edge the old identification has the Haar law on a
coset of the compact stabilizer of the two vertices. Use the new lattice basis as coordinates, transporting
the perfect form with it, and use a model symplectic change taking the model root to the first vertex. The
conditional identification in the new coordinates is again Haar on the corresponding transporter of the
reverse edge, since its stabilizer is conjugate to the old one. The sheet change is valid for the integrated
pairings by~\S~8.1. More explicitly, if the evaluated matrices were $A$ and $B$, after moving to $[A]g$ they
are $I$ and $B A^{-1}$, with the same marks in the moving coordinates. The common transport by $A$ is
isometric apart from the two square roots whose product changes the reference measure. Summation over the
reverse initial neighbors with equal weights restores the full compact Haar choice, by the coset partition
of $K'$. Thus the second vertex now has the uniform relative orbit law. This calculation gives the entry
rule and a positive kernel on the vertices.

Apply this to spectral restrictions of $u$ for the commuting bounded self-adjoint $X_\lambda$. By the
spectral theorem, testing countably many lists and rational complex combinations gives positivity of the
normalized type kernel at almost every spectral point for $u$. The model vertex set is countable. Completing
its formal span modulo null vectors gives a unitary representation of $\Sympl(2g,\Q_p)$ by translation,
continuous since stabilizers of finite lists are open. The root gives a $K'$-fixed unit vector. It has the
indicated spherical character, since the squared residual of each sum is obtained by evaluating its adjoint
product through the type kernel and the spherical multiplication law. A nonzero projection onto invariant
vectors forces the trivial character by projecting these equations.

\subsection{Moment bounds}\label{sec:12.2}

We state precisely the other two classical local inputs used here.

\begin{itemize}
\item For split symplectic spherical sums use the Satake isomorphism~\cite{Satake} and Macdonald's spherical
polynomial formula~\cite{Macdonald}. With the weight above the image of $X_\lambda$ is the monic type $B_g$
Hall--Littlewood polynomial of highest weight $\lambda$ at $q=1/p$. In particular any fixed product has
bounded coefficients in the normalized basis, and $X_{(1)}^j$ has top term $X_{(j)}$ with coefficient $1$,
with remaining terms of size $|\lambda| \le j$ and $\lambda_1<j$. Indeed the Weyl symmetrization multiplies
the highest monomial by the factors $(1-q e^{-\alpha})/(1-e^{-\alpha})$ for positive dual roots and divides
the Weyl sum by the stabilizer Poincar\'e polynomial. The orbit change is triangular with leading $1$,
bounded at $q=0$, as is its finite triangular inverse. Dominance gives the stated size bound. The weighted
degree is $p^{\rho_C(\lambda)}$ times $1+O_g(q)$ by the Cartan index formula. In detail the first congruence
digit contributes the parabolic flag count for roots positive on $\lambda$, with leading coefficient one by
the split Bruhat cells. A root of value $l>0$ then costs $l-1$ more digits. This gives unweighted degree
$p^{2\rho_C(\lambda)}$ times the ratio of the Weyl and stabilizer Poincar\'e polynomials at $q$.

\item We use the strongly orthogonal roots estimate of Oh~\cite[Theorem~1.1]{Oh}. For the split simply connected group
$\Sympl(2g,\Q_p)$ of rank at least two, on the orthogonal complement of invariants, a unit
hyperspecial-fixed coefficient at $\lambda$ is bounded by
\[
\prod_{i=1}^g(1+2\lambda_i)p^{-\lambda_i}.
\]
Indeed take the strongly orthogonal positive roots $2e_i$. Neither their pairwise sums nor differences are
roots. On the Cartan representative with paired exponents $a(\lambda)$ the root $2e_i$ has valuation
$2\lambda_i$, the distance $j$ in the rank-one $\PGL_2$ tree. The spherical function there is
$p^{-j/2}(1+j(p-1)/(p+1))$, giving the displayed factor for $j=2\lambda_i$. Both compact orbit dimensions
are one, and the root groups generate $\Sympl(2g,\Q_p)$. Thus the unitary realization in~\S~12.1 meets
the hypotheses of the coefficient bound on the complement of the invariant vectors.
\end{itemize}

On the nontrivial spectral part these give
\begin{equation}
|R(C_p(a(\lambda)))|\ll_\lambda 1,\qquad |X_\lambda|\ll_\lambda p^{b(\lambda)}.
\tag{12.3}\label{eq:12.3}
\end{equation}
On the trivial part the corresponding bounds are $O_\lambda(p^{|\lambda|})$ and the actual weighted degree,
respectively. Use spectral values in these estimates. Set $x=p^{-(g-1)} X_{(1)}$, real. For fixed $j$ on
the nontrivial part,
\begin{equation}
R(S_j)=x^j+O_j(1/p),\qquad j\ge1.
\tag{12.4}\label{eq:12.4}
\end{equation}
Indeed $b(\lambda)=(g-1)|\lambda| - \sum (i-1)\lambda_i$, so every term other than the top in $X_{(1)}^j$
has $b(\lambda) \le (g-1)j-1$. This includes the empty partition for $g\ge 2$. Use~\eqref{eq:12.2}
and~\eqref{eq:12.3}.

Use $A=A_d$, regardless of its eigenvalue. This is a determinant-one type after scaling, with exponents
$d-1,-1,\ldots,-1$. It is unpaired for $d\ge 4$, so $R(A)=R(A^*)=0$. By~\eqref{eq:8.3}
and~\eqref{eq:12.4} on the nontrivial part,
\[
R(A^* A)=1+x+\cdots+x^d+O_d(1/p)\ge c>0 .
\]
Indeed $x$ stays bounded and the even sum has no real zero and positive leading coefficient. On the trivial
part $R(A^* A) \asymp p^d$ by the top term of~\eqref{eq:8.3}, with all terms nonnegative. On the two parts
respectively,
\begin{equation}
R((A^* A)^2)=O_d(1),\qquad R((A^* A)^2)=O_d(p^{2d}).
\tag{12.5}\label{eq:12.5}
\end{equation}
Indeed all product coefficients are bounded by~\eqref{eq:1.3}, including the divisors for the two
reversed cyclic steps. Every paired terminal type has $|\lambda| \le 2d$. For example~\eqref{eq:8.3} reduces
the product to $S_i S_j$ with $i,j\le d$, and the index of the enlargement over the starting lattice is
submultiplicative along the path, giving $|\lambda| \le i+j$. Now use~\eqref{eq:12.2}--\eqref{eq:12.3} or
the trivial degree. This establishes the claims uniformly for all large available primes.

\subsection{Testing the spherical equation}\label{sec:12.3}

Let $a$ be the scalar for $A$ on the unit section $v$ and put $D=(A-aI)^{*}(A-aI)$. Then $Dv=0$ and
\[
B=R(D)=R(A^* A)+|a|^2 I,\qquad R(D^2)\le C B^2.
\]
Indeed $R(A)=R(A^*)=0$ eliminates the mixed linear terms. Normality gives
\[
 |z-a|^4\le8(|z|^4+|a|^4)
 \quad\Longrightarrow\quad
 R(D^2)\le8\big(R((A^*A)^2)+|a|^4 I\big).
\]
On the nontrivial part $B$ is bounded below by $c+|a|^2$, and on the trivial part by $c p^d+|a|^2$, after
decreasing $c$ if necessary. Squaring these bounds and using~\eqref{eq:12.5} proves the inequality. It
suffices to use these estimates on the cyclic spectral space of $w$. There $B$ has bounded inverse for
large $p$. Put $y=D B^{-1} w$, extending the good input by zero. Then
\[
\langle v,y\rangle=0,\qquad\langle w,y\rangle=\|w\|^2,\qquad\|y\|^2\le C\|w\|^2.
\]
The first equality uses $Dv=0$ and the second uses $Py=B B^{-1}w=w$. For the estimate pair $R(D^2)\le
C B^2$ with $B^{-1}w$. Thus $\| w\| \le \sqrt C\| v-w\|$, contradicting~\eqref{eq:12.1}. This
excludes the alternating mark. The argument allows arbitrary complex $a$ and includes the invariant auxiliary
character. No bound on the ambient eigenvalue was imposed.

\section{The rational Lie algebra of the block time}\label{sec:13}

For a lift $g$ let $\hQ(g)$ be the smallest rational Lie subalgebra of $\slie_d(\Q)$ containing $gH_0g^{-1}$
in its real span. Existence follows by intersections and finite dimension. Measurability follows by
enumerating rational subalgebras. It transforms by rational conjugation under every rational move, including
changes of lift. We prove
\begin{equation}
\hQ(g)=\slie_d(\Q)\qquad\text{for }\nu\text{-almost every lift}.
\tag{13.0}\label{eq:13.0}
\end{equation}
For Theorem~3 use~\S~7.6 for the rational lists below. Here is the alternative proof under~(S) for
Theorem~2, independent of~\S\S~7.3--7.6. First consider rationally assigned finite lists of proper nonzero
column subspaces invariant individually by $gH_0g^{-1}$, equivariant under all rational lift changes, on an
event of positive $\nu$-measure defined by the time generator in original coordinates. Use a fixed dimension
$l$ and distribute uniformly on the list after restriction. Along time the generator in those coordinates is
unchanged, so this marked law is stationary. For a marked $l$-plane take its primitive integral exterior
vector up to sign and measure its norm after the exterior power of $g^{-1}$. This is well-defined on marked
frames. In the coordinate frame the plane splits across the two eigenspaces. If it has $j$ expanding
directions this norm changes by $\exp((kl-dj)t)$ under $a_t$. The integer $j$ is stationary. A finite
positive random variable cannot have law invariant under a nonunit dilation, by disjoint multiplicative
intervals. Thus $d$ divides $kl$, equivalently $d$ divides $k(d-l)$. Here $k$ is the block dimension
of~\eqref{eq:7.3}. By either option in~\S~1 applied to the bottom cut of rank $d-l$, such a list is
impossible. Use~\S~6 for option 1 and~\S~8.1 and~\S\S~3--6 for option 2. The argument applies to the lists
below, each of which depends only on the rational algebra of the time generator in the chosen lift.

Use the unital associative algebra $B_{\Q}$ generated by $\hQ$ in the column representation. If its radical
is nonzero, the image of the last nonzero power of that nilpotent ideal is a canonical nonzero proper
rational subspace. Indeed the representation is faithful and a nilpotent operator ideal cannot map the whole
space onto itself. This is invariant under $\hQ$ and excluded by the preceding argument. If $B_{\Q}$ is
semisimple with several simple summands, the images of the primitive central idempotents similarly give a
finite equivariant nonempty list of proper subspaces. Take all of a specified dimension. This too is
impossible on an event of positive measure. These choices are algebraic in the countable rational data and
equivariant for every rational change of coordinates. Hence almost surely $B_{\Q}$ is simple.

\subsection{Center of the associative algebra}\label{sec:13.1}

If the center is a field of degree $s\ge 2$, take a positive-measure set $E$ with one fixed original $\hQ$
in chosen Borel lifts, possible by countability if this case has positive probability. Intersect $E$ with
the preimage under the lift of a sufficiently large member of a compact exhaustion of $G$. The resulting
set still has positive measure and its lifts are bounded as required in~\eqref{eq:8.7}. Every rational
return between these lifts normalizes $\hQ$ and the field. A primitive field element $J$, scaled to be integral,
acts with each geometric multiplicity $d/s$. Outside finitely many primes the field splits over an
unramified extension with integral eigenspace splitting of the standard lattice, by excluding the polynomial
discriminant. For a returning matrix $T, T J T^{-1}$ is integral locally since it is one of finitely many
images under field automorphisms and we may exclude their denominators. Thus the row lattice of $T$ is
$J$-stable, as are all the intermediate lattices in the canonical chain of~\S~9.3.

If $s\ge 3$, take primes split completely in a normal closure. By the classical Chebotarev density
theorem~\cite{LO} there are $\gg X/\log X$ such primes through $X$ in this fixed extension, still infinitely
many after deleting the exceptions in (B). In each $J$-stable lattice the integral idempotents split it into
the $s$ summands of dimension $d/s$ by unit eigenvalue differences. The number of choices at a digit of
dimension $r$ with summand dimensions $r_i$ is
\[
\prod_i G_p(d/s,r_i)\ll p^{\sum_i r_i(d/s-r_i)}\le p^{r(d-r)/s}.
\]
For $r=1$ or $d-1$ the exponent is $d/s-1$. This gives the good-prime savings of~\S~10.5 if infinitely many
of these primes are good. For ramified primes of bounded positive $e$, the two counts in~\eqref{eq:8.8} are
$O(p^{e(d/s-1)})$, giving $\theta$ tending to zero since $s>2$. Apply~\eqref{eq:8.7} if infinitely many are
ramified. Condition (B) ensures one of these alternatives, giving $\nu(E)=0$.

For $s=2$ use instead infinitely many inert primes by the prime number theorem in fixed reduced
progressions for the quadratic character, again deleting the sparse exceptions. Each next choice is a linear
subspace over the residue field of size $p^2$, since the order generated by $J$ is unramified maximal
there. In particular a cyclic first step in either direction is impossible. For $r$ even the digit cost is
$O(p^{r(d-r)/2})$ by the Gaussian count over that field, covering all equal-prime good returns. Again
use~\eqref{eq:8.5} or~\eqref{eq:8.7}, now with zero distinct-prime cost. This excludes every nontrivial
center.

\subsection{The complex action}\label{sec:13.2}

By Artin--Wedderburn, central simplicity and scalar extension, the remaining complexified associative
algebra is one matrix algebra. In this subsection $V$ denotes a simple module and $b$ its multiplicity. We
use the standard structure and highest weight theorems for complex semisimple Lie algebras~\cite{Humphreys}.
In suitable complex coordinates its representation is on $V\otimes\ComplexField^b$ by matrices on $V$ alone,
$\dim V=r$ and $rb=d$. We have $r\ge 2$ since the complexification $\hC$ of $\hQ$ contains a nonzero
traceless time generator. The complex Lie algebra $\hC$ acts irreducibly on $V$ and is traceless there. It
is semisimple. Indeed triangularize its solvable radical. The finite multiset of radical characters is
invariant under the connected group generated by $\hC$, so each vanishes on the bracket of $\hC$ with the
radical. This ideal acts by strictly triangular matrices and its nonzero common kernel is invariant under
$\hC$. Thus it acts trivially, the radical is central and the trace condition kills its scalar action.

Let $N$ be the algebraic normalizer of $\hQ$ in $\GL_d$. The traceless part $\mathfrak n$ of its complex Lie
algebra is
\[
\mathfrak n=\hC+(1\otimes\slie_b).
\]
To see this, derivations of $\hC$ are inner and its centralizer is the full matrix algebra on the
multiplicity space. Thus $N$ has reductive identity component with Lie algebra $\mathfrak n$ plus the scalar
line. Indeed the unipotent radical would have nilpotent Lie algebra elements in a solvable ideal, here
necessarily scalar and hence zero. The semisimple $\mathfrak n$ acts faithfully and irreducibly on the
$d$-space. It is defined by rational linear equations before the coordinate change. If $\mathfrak n$ is all
$\slie_d$, the nonzero ideal $\hC$ is all $\slie_d$ as required. If the defining representation of
$\mathfrak n$ is self-dual, its invariant tensor space in the column tensor square is one-dimensional by
Schur's lemma and contains an invertible tensor. Taking the transpose gives symmetry or antisymmetry. The
line is rational by the rational defining equations, canonical in $\hQ$ and killed by the block time in
original coordinates. If alternating, this is exactly the rational line excluded by~\S~12, using the marked
marginals or~\S~8.1 as applicable. If symmetric, every matrix in $\mathfrak n$ has even rank, since
multiplication by the invariant invertible tensor makes it skew. In particular every root vector has rank at
least two.

\subsection{Two excluded diagonal patterns}\label{sec:13.3}

Hereafter suppose $\mathfrak n$ is proper and its irreducible defining module is not self-dual. We record
why neither of the following patterns can occur in $\mathfrak n$, up to permutation or nonzero scalar
multiple.

\begin{itemize}
\item A traceless two-value diagonalizable element having a singleton value.

\item A diagonalizable element with eigenvalues $1,-1,0,\ldots,0$.
\end{itemize}

For the first, take the singleton as the last coordinate. Decompose $\mathfrak n$ by the adjoint eigenvalues
into diagonal blocks and two off-diagonal blocks. The upper right column space in $\mathfrak n$, added to
the singleton line, is invariant under $\mathfrak n$ by the bracket with diagonal blocks and the action of
the lower rows. Thus it contains all columns by irreducibility. The dual argument supplies all rows and
brackets give $\slie_d$.

For the second, put the element in a Cartan. An irreducible module of a semisimple algebra is a tensor
product over its simple factors. Every factor is active on this element, since an inactive factor of
dimension at least two would repeat the singleton eigenvalues, and faithfulness excludes trivial factors.
The Weyl orbit spans the real Cartan space of the roots. Indeed the element lies in the real Cartan space
since roots evaluate by differences of real eigenvalues in the faithful module. Taking differences by the
Weyl group of one factor spans that factor by irreducibility of the reflection representation.

List the $d$ weights with multiplicities as coordinates. Each orbit element evaluates on that list as
$e_i-e_j$. Make a graph with precisely these unordered edges. The image of the Cartan by weight evaluation
is the direct sum of the zero-sum spaces on the connected components, by spanning along paths. An isolated
coordinate would be a zero weight. But the conjugate of $H_0$ in $\hC$ has no zero eigenvalue and can be put
in a Cartan of $\mathfrak n$. Conjugacy of Cartans rules out a zero weight. Thus the graph has no isolated
vertices. In particular the weights are distinct since the indicated zero-sum spaces separate every two
coordinates. The Weyl group acts by coordinate permutations and is transitive on the edges by construction.
If the graph is connected the Cartan is full diagonal. Then $\mathfrak n$ is spanned by its Cartan and a set
of matrix units, whose directed graph must be strongly connected by irreducibility. Brackets along paths
supply all matrix units off the diagonal.

If disconnected, all components have equal size. A reflection cannot move a component of size $\ge3$ to
another one since the rank of its difference from the identity would be at least two on the Cartan.
Reflections generate the Weyl group, so transitivity forces every component to have size two. The weights
then come in opposite pairs. The representation has the character of its dual on the Cartan and is self-dual
by highest weight theory. This proves both exclusions.

In particular each root vector of $\mathfrak n$ has matrix rank at least two. A rank-one root vector, by the
$\slie_2$ root triple and decomposition of its module, would act on just one two-dimensional summand with
the other summands trivial. Its coroot would give the second excluded pattern.

\subsection{Counting in a reductive normalizer}\label{sec:13.4}

As in~\S~13.1, if a remaining case has positive measure, fix one original rational $\hQ$ by countability.
Restrict its set of lifts to a compact exhaustion term in $G$ leaving a positive-measure set $E$ on $X$
with bounded lifts for~\eqref{eq:8.7}. All returns used for $E$ are in the rational points of its normalizer
up to scalar, which also belongs to that normalizer. We give the local bound on the number of row lattices
at a suitable infinite set of primes.

Pass to a fixed normal number field over which $N^0$ is split, its split maximal torus is diagonal in a
chosen basis, and representatives of every geometric component of $N$ are defined. At all but finitely many
primes admitting an embedding of the field in $\Q_p$, the basis changes and the representatives are integral
invertible. We can use the split reductive integral model and its action in this basis, excluding finitely
many more primes. In detail, take a split Chevalley model of the connected reductive group with the given
root datum and its isomorphism over the field. The representation and the basis changes extend after
clearing the finitely many denominators of their coordinate functions and the identities of the
homomorphism. Root group coordinates and a Borel with this torus may be chosen at the same time. Take
completely split primes. Chebotarev for this fixed normal field gives $\gg X/\log X$ such primes through
$X$, so deleting the exceptions of (B) leaves infinitely many.

At such a prime use the split Cartan decomposition~\cite{BT} of $N^0(\Q_p)$ into $K_p\eta(p) K_p$ for
dominant integral cocharacters $\eta$ and the split integral subgroup $K_p$. One can put component
representatives on the left, so they do not affect row lattices. The elementary divisor exponents
$\mu_1,\ldots,\mu_d$ of the matrix are precisely its weights evaluated on $\eta$, with multiplicities. For a
fixed multiset there are at most $d$! choices of $\eta$ by faithfulness. The number of row lattices in one
such double coset is at most
\[
C p^D,\qquad D=\sum_{\alpha>0}\alpha(\eta).
\]
The central part of the cocharacter has zero pairing with roots. To see the bound, left $K_p$ can be
discarded, and the index for the right factor is bounded by the index in $K_p$ of those $k$ for which
$\eta(p) k\eta(p)^{-1}$ lies in $K_p$. In the open cell take the torus and positive root coordinates
unrestricted and require divisibility by $p^{\alpha(\eta)}$ in each negative root coordinate. This gives a
subset of the intersection with relative volume $\gg p^{-D}$. Indeed the integral big cell with unit torus
coordinates has volume bounded below uniformly by the split Bruhat decomposition over the residue field.
For a root system $\Phi$ and a torus of dimension $r$ the big cell has $(p-1)^r p^{|\Phi|}$ points and the
whole group has $O(p^{\dim N})$ points. Smooth reduction has equally sized lifts at each level and the
product
coordinates on that cell give the stated divisibility factors. This proves the count.

The rank bound of~\S\S~13.2--13.3 implies
\begin{equation}
2D\le\sum_{i<j}|\mu_i-\mu_j|.
\tag{13.1}\label{eq:13.1}
\end{equation}
For each positive root with positive evaluation there are at least two matrix positions of that root weight
because its root vector has rank at least two. Distinct roots use disjoint positions by the torus
characters, and all positions used have positive difference. This proves~\eqref{eq:13.1} with repeated
module weights allowed.

For distinct primes a return forces, locally, the exponents of a single cyclic step or its reverse, up to
scalar. Subtracting the scalar part of the cocharacter derivative gives a traceless two-value element with a
singleton. This was ruled out in~\S~13.3 and is impossible in the orthogonal case too, since the spectrum
there is invariant by negation. For equal primes~\eqref{eq:13.1} bounds the number of endpoints by
$O(p^{\rho(a)})$ and~\eqref{eq:1.3} pays for them, including all possible repeated divisors. At infinitely
many split good primes use~\eqref{eq:8.5} on arbitrarily large finite subsets. If instead infinitely many
split primes have bounded positive exponent use~\eqref{eq:8.7} with empty allowed sets since neither
direction admits any distinct-prime return. One of these alternatives holds by (B), giving $\nu(E)=0$.
This proves~\eqref{eq:13.0}.

\section{From the unipotent symmetry to Haar probability}\label{sec:14}

For a typical lift $g$ let $\bQ(g)$ be the smallest rational Lie algebra containing $\Ad(g)W(x)$ in its real
span, with $x$ the point of $X$. Use the common conull set for integer times. By~\S~11, $W$ is time
invariant and nonzero almost surely. The block time acts by a scalar on this upper space, so $\bQ$ in the
original coordinates is unchanged along integer time. In the frame, the subspace
\[
\Ad(g^{-1})\big(\bQ(g)\otimes\R\big)
\]
is well defined and transforms by $\Ad(a_1^{-1})$. Its law is stationary. A positive diagonal linear map on
a Grassmannian has every recurrent point fixed, by taking the leading nonzero component in exterior
coordinates under positive iteration. This applies on each dimension stratum. The fixed space is then
invariant under all real powers by spectral decomposition. Hence the rational normalizer Lie algebra of
$\bQ$ contains $\Ad(g)H_0$ in real span, since that normalizer is given by rational linear equations. It
contains $\hQ(g)$ by minimality. By~\eqref{eq:13.0} the nonzero $\bQ$ is an ideal in $\slie_d(\Q)$, thus all
of it.

Disintegrate over $W$ using~\S~11. In almost every conditional probability, $W$ is fixed and nonzero and the
measure is invariant under $u(W)$. For almost every point with respect to this probability, Lebesgue-almost
every $N$ in $W$ has $\Ad(g)N$ alone generating the full rational Lie algebra in the same sense. Indeed each
proper rational Lie subalgebra cuts out a proper linear subspace of $W$ there and there are countably many.
By Fubini choose one nonzero $N$ for that conditional probability with the property almost everywhere. Take
$U_0=\exp(\R N)$.

Use ergodic decomposition and Ratner's measure classification theorem~\cite{Ratner} for this one-parameter
unipotent group. At a typical $g$ the component is Haar on a closed orbit of a connected group $S$
containing $U_0$. In original coordinates $S'=g S g^{-1}$ has lattice $\Lambda'=S' \cap \Gamma$. Its Lie
algebra is normalized by the real Zariski closure of $\Lambda'$, which is defined over $\Q$. Indeed the
normalizer is algebraic, and in every degree the equations vanishing on the lattice have a rational basis by
linear algebra.

We prove that this closure contains $g U_0 g^{-1}$. Take the space of polynomials of degree $\le j$ vanishing
on $\Lambda'$, stable under substitution by left multiplication by $\Lambda'$. Map $\Lambda'\backslash S'$ to
the Grassmannian by pulling this subspace back by left multiplication by the representative. Its
distribution is stationary under the corresponding unipotent linear action. It is supported on fixed points
by projective recurrence, this time using the leading powers of the polynomial time variable in exterior
coordinates. The map is continuous and Haar has full support, so the subspace at the identity is fixed too.
Evaluating at the identity gives vanishing on $g U_0 g^{-1}$ for all $j$. Thus the Lie algebra of the
closure contains $\Ad(g)N$ and, by rationality, is all $\slie_d$. The nonzero Lie algebra of $S'$ is then an
ideal in $\slie_d(\R)$, hence all of it by simplicity. The component is Haar on $X$. This argument does not
require assuming that Ratner's orbit group is rational.

Integrating over ergodic components and then over $W$ gives $\nu=m_X$. Undoing the rotations
preserves Haar. Under (B) alone, using~\S~7.6 for the rational lists, the packet limit of
mass $\lambda>0$ is therefore $\lambda m_X\otimes\omega$. Its positional projection is
$\lambda m_X$, as is the ordered trace frame measure after compact centralizer averaging.
The momentum bound of Section~7 permits projection through the vague limit, and the marginal
approximation identifies the result on compact smooth tests. If the packet limit is zero, the
same momentum bound gives zero positional limit, and the ordered frame measure is zero by
definition. This proves $c=\lambda$ in Theorem~3.

Under (S) as well, Theorem~1 gives tightness and hence $\lambda=1$. Every subsequence has a
further subsequence with the same spatial probability limit $m_X$, giving weak convergence
and the ordered frame assertion of Theorem~2. \hfill$\square$

\section{Resonant ranks and escaping solutions of the ramified identities}\label{sec:15}

The two obstructions considered here concern different parts of the proof. A ramified reversal can preserve
the height on an entire stratum of labels. Even when no such stratum exists, a sequence of levels can fail
to furnish correspondences of bounded depth. We analyze these issues separately.

Our escaping examples solve the last-digit trace equations and the reversals~\eqref{eq:1.R} on the actual
covers. They have nonzero constant terms and do not refute arithmetic quantum unique ergodicity for cuspidal
newforms. The distinction from oldforms is also important. A normalized full-level form pulled back to any
finite line cover has the same projected density as before. Changing the vector in an old representation can
raise its least level as a function, while leaving lower-level fixed vectors in the representation. Exact
newness in~\S~1.1 rules out this construction, and high energy is an independent hypothesis.

\subsection{Classification of the zero displacements}\label{sec:15.1}

Fix a primitive bottom lattice of rank $k$, put $m=d-k$ and use $\ell$ from~\S~5.2.
All values from $0$ through $e$ occur. Take the generator $(p^\ell z,w)$ modulo $p^e$
with $z,w$ primitive in their respective blocks. By~\eqref{eq:5.R} the normalized bottom
covolume changes by the factor $p^{ek/d-\ell}$, since $\log y=-d\log(\det b)/(km)$.
The reverse factor is its reciprocal because the two unnormalized inclusions compose to
multiplication by $p^e$. This gives the following classification for positive $e$.

\begin{proposition}[Resonance at a cut]
At a prime $p\mid N$, a rank $1\le k<d$ admits a label of zero displacement if and only if
\[
 d\mid k v_p(N)
 \quad\Longleftrightarrow\quad
 \frac{d}{\gcd(d,e)}\mid k,\qquad e=v_p(N).
\]
There are exactly $\gcd(d,e)-1$ such proper ranks.
\end{proposition}

\begin{proof}
The only candidate is $\ell=ek/d$ by~\eqref{eq:5.R}. When integral this lies strictly between $0$ and $e$
and is attained by the preceding choice of generator. Cancelling $\gcd(d,e)$ in the divisibility relation
proves the equivalence. The proper multiples of $d/\gcd(d,e)$ have multipliers $1,\ldots,\gcd(d,e)-1$.
\end{proof}

Thus $(d,e)=1$ is the exact condition for the absence of an exceptional rank. Divisibility by $d$ detects
resonance at rank one and is also equivalent to resonance at every rank. The real gap can be made
arbitrarily large independently of the residue label by increasing the ratio of scales of a block diagonal
frame.

\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule
$d$ & $e$ & Resonant ranks & Value of $\ell$\\
\midrule
$4$ & $1$ & none & ---\\
$4$ & $2$ & $2$ & $1$\\
$6$ & $2$ & $3$ & $1$\\
$6$ & $3$ & $2,4$ & $1,2$ respectively\\
$7$ & $6$ & none & ---\\
$d$ & $dh$ & all & $kh$ at rank $k$\\
\bottomrule
\end{tabular}
\end{center}

Linear algebra at a single source already allows both marginals to be concentrated on zero shifts. For
$d=4$ and $e=2$ let $a,b$ be any nonzero functions of projective lines of the two prime-field blocks, each
of total sum zero. On a primitive generator $(x,w)$ set the value equal to $a([z]) b([w\bmod p])$ when
$x=pz$ with $z$ nonzero modulo $p$ and $w$ primitive, and zero otherwise. On last-digit fibers the sums
vanish by the sum of $a$. Under $J$ the two block functions are transformed separately. The output is
supported on primitive columns $(u,pv)$ with $u$ and $v$ nonzero modulo $p$, with the same two functions
on the respective kernels. This follows either from the Fourier calculation in~\S~15.2 or by counting
incidence. In particular the restriction of $J$ between the two zero-displacement label sets has norm one,
including on the last-fiber zero-mean space. The numerical check in \texttt{verify.py} tests actual
entries and transforms in this example.

The two ends of a reversal are different frames. We next impose the equations across those frames, including
the transport at every other prime.

\subsection{A product construction at every interior resonance}\label{sec:15.2}

Suppose $2\le k\le d-2$ and take any nonempty finite set $S$ of sufficiently large primes, with exponents
$e_p$ satisfying $d\mid k e_p$ for every $p$. Write
\[
b_p=ke_p/d,\qquad a_p=e_p-b_p,\qquad N=\prod_{p\in S}p^{e_p}.
\]
The two exponents are positive. We construct spherical square-integrable arrays on the actual level-$N$ line
cover with the following properties.

\begin{itemize}
\item They have zero last-digit traces and satisfy~\eqref{eq:1.R} at each prime of $N$. The mixed marginals
and two-step identities follow.

\item Their projected probabilities can be supported arbitrarily far out in the cusp. The construction
allows arbitrarily many distinct primes.

\item They have a nonzero constant term at the indicated cut. We impose neither the good-prime
eigen-equations nor the joint differential equations.
\end{itemize}

For $d=4, k=2$, all $e_p=2$ this is already a family of fourth-power-free levels with no multiple-of-four
exponent. One can take $S$ to exhaust the primes above any sufficiently large fixed threshold. In dimension
four even that finite omission can be avoided by the rank-two count below.

\subsubsection{Existence of the block inputs}

Use spherical cuspidal newforms with trivial central character on the blocks of dimensions $m$ and $k$, of
exact levels $\prod p^{a_p}$ and $\prod p^{b_p}$. Take them invariant also under reflection in the Euclidean
coordinates by working with the full compact subgroup of the real projective group. Thus each evaluates
intrinsically on Euclidean lattices up to scaling with the indicated labels. Write them as $f_A$ and $f_B$.

We justify existence at these exact levels. For split adjoint $\PGL_n$, $n\ge 2$, apply the congruence
cuspidal Weyl law of Lindenstrauss and Venkatesh~\cite[Theorem~1]{LV} at each fixed line level. At infinity
take the full maximal compact $\mathrm{PO}(n)$ at every level, including level one. The leading coefficient
of the spherical count relative to level one is the index, namely the multiplicative sequence with
\[
D_n(0)=1,\qquad D_n(j)=p^{(j-1)(n-1)}\frac{p^n-1}{p-1}\qquad(j\ge1).
\]
Indeed the finite level condition stabilizes a projective primitive row, and the finite determinant units
are unrestricted. The adelic description is the rational lattice description of~\S~1 with unoriented bases,
so the integral component group causes no relative factor.

The cuspidal $\GL_n$ factors are generic. Use the conductor theorem~\cite{JPSS,Jacquet} and Reeder's
oldform dimension theorem~\cite{Reeder} in the convention of~\S~1.1. Thus $K_1(p^t)$ fixes the last
coordinate row $e_n$ modulo $p^t$. For an irreducible generic representation $\pi_p$ of conductor exponent $c$,
\[
 \dim \pi_p^{K_1(p^t)}=
 \begin{cases}
 0 & t<c,\\
 \binom{j+n-1}{n-1} & t=c+j,\quad j\ge0 .
 \end{cases}
\]
With trivial central character this also gives the dimension for the projective stabilizer $K_0(p^t)$.
At unramified primes the spherical dimension is one. Thus the counting functions with multiplicity
are the convolution over levels of the exact-conductor counts with
these local dimensions. Only finitely many levels are involved for each inversion, and the Archimedean
eigenvalue is unchanged.

The generating function of the dimensions is $(1-z)^{-n}$. Inverting, the local leading factor at $j$ in the
exact count is
\[
\sum_{i=0}^{\min(n,j)}(-1)^i\binom ni D_n(j-i).
\]
For $j\ge 1$ the total absolute contribution from $i\ge 1$ divided by $D_n(j)$ is $\le (2^n-1)/p^{n-1}$,
since each step down costs at least $p^{n-1}$. This proves positivity at all sufficiently large $p$,
uniformly in the exponent. For $n=2$ and $j=1$ the exact coefficient is $p-1$ for every prime. The product
of these leading factors is positive, giving existence without a uniform Weyl remainder. Only the elementary
case $n=2, j=1$ is needed for the dimension-four example. Both inputs satisfy the reversal law on their
own line covers by the proof of~\eqref{eq:1.R}, which works in dimension two as well.

\subsubsection{The product on the marked space}

Use the mark and height $x=\log y$ of~\S~2, without a gap cutoff. Take the projected lattice $A$ and bottom
lattice $B$ with each separately rescaled to volume one for evaluations of the block functions. At $p$
suppress the subscripts on $a,b,e$. Use only the lines with generators
\[
(p^b z,w),\qquad z\ \text{primitive modulo }p^a,\qquad w\ \text{primitive modulo }p^e.
\]
The induced block lines are $[z\bmod p^a]$ and $[w\bmod p^b]$. They are intrinsic. Changing the lifts of the
projected basis changes the bottom coordinate by a multiple of $p^b$. The ambiguity of a scalar generator
does not affect either line. On these labels at every prime put
\[
F_T=C_T\psi(x-T)f_A(A,[z])f_B(B,[w]),
\]
using the tuples of induced lines and a fixed nonzero smooth function $\psi$ supported in $(0,1)$. Put zero
on all other labels. This is independent of the upper radical coordinate in adapted coordinates. The block
measures and the uniform label counts show it has finite positive marked norm. Indeed for fixed $x$ the
measure is a constant times the product of the block invariant probabilities, the compact variables and the
upper torus, by the density formula in~\S~2. The admitted labels push to the uniform product on the block
lines after normalization, by block transitivity. Use $C_T$ for norm one. The induced marked shape law of
the squared norm is independent of $T$.

At each $p$ the last-fiber mean is zero. If $a\ge 2$, variation of the top last digit gives all lifts for
the $z$ coordinate uniformly, while the bottom block label stays unchanged. If $a=1$ the top digit ranges
over all prime-field vectors, and the zero vector contributes zero. One can use primitive representatives
with a fixed unit bottom coordinate normalized to one in either check.

Apply the unitary Fourier transform of~\S~1.1 to the primitive vectors extended by zero.
Write $\mathrm e_t(r)=\exp(2\pi i r/p^t)$ and $w=w_0+p^b w_1$ with $w_1$ modulo $p^a$.
At a column $(u,v)$ the extra bottom digits give
\[
 \sum_{w_1\bmod p^a}\mathrm e_e(p^b w_1\cdot v)=p^{ak}\ind_{\{p^a\mid v\}} .
\]
Writing $v=p^a v_0$ leaves phases $\mathrm e_a(z\cdot u)$ and $\mathrm e_b(w_0\cdot v_0)$.
Converting the two sums to unitary transforms contributes $p^{am/2}$ and $p^{bk/2}$.
The net exponent is
\[
 -ed/2+ak+am/2+bk/2=(ak-bm)/2=0 .
\]
By the block zero traces the result vanishes unless $u,v_0$ are primitive. On that stratum
$J F_T$ is the product with the two block $J$ transforms on $[u\bmod p^a]$ and
$[v_0\bmod p^b]$. The calculation applies to arbitrary last-fiber mean-zero block arrays,
in particular proving the norm-one assertion of~\S~15.1.

\subsubsection{Reversal on actual lattices}

Use the inclusion $Y=\Lambda_L$ before real normalization. Its projection and bottom intersection are
\[
p^b A_z,\qquad p^a B_w,
\]
where $A_z$ and $B_w$ are the line preimages at moduli $p^a$ and $p^b$ in the original block lattices. For
the first, project the line generator and $p^e\Lambda$. For the second, a multiple of the generator has zero
projection modulo $p^e$ exactly when the multiplier is a multiple of $p^a$. Separate real normalization of
each block gives precisely its own reversal. The variable $x$ is unchanged by~\eqref{eq:5.R}.

The incoming hyperplane on $Y$ is the kernel of the coefficient of the given generator modulo $p^e$. On the
bottom block the coefficient is $p^a$ times the coefficient of $w$ modulo $p^b$. On projected lifts it is,
modulo $p^a$, the coefficient of $z$. This gives exactly the two opposite labels just computed. Conversely
the hyperplane zero-shift condition is that its defining column has bottom valuation $a$, since the bottom
index of its preimage is then $p^{e-a}=p^b$. Thus off the indicated stratum both sides of~\eqref{eq:1.R}
are zero. At the other primes the inclusions give the usual coprime transports, with extra prime-power
scalars irrelevant for projective labels. This can also be seen by writing an adapted basis of $Y$ over each
other local ring and reducing the bottom coordinate modulo the prescribed power there. The phase
in~\eqref{eq:1.R} is the product of the two block phases.

\subsubsection{Summing over the marks}

Sum $F_T$ over all primitive rank $k$ bottom marks at the given frame and labels, counting each unoriented
mark once. Denote the result by $G_T$. The sum is locally finite because the marked covolume on its support
is at most $\exp(-kmT/d)$, and integral exterior vectors form a lattice. Each $p$-reversal bijects marks by
the real spans of the sublattices, or equivalently by the rational change of coordinates. The incidence
operation at its target commutes with summation. Hence $G_T$ satisfies all the same~\eqref{eq:1.R} and zero
traces on the actual level cover.

We control the multiplicity when several marks contribute at the same frame. Write $s_A,s_B$ for the first
minima of the two
volume-one shapes and $s=\min(1,s_A,s_B)$. On the marked support with $T\ge 1$,
\[
\ell_1(\Lambda)\ge\exp(-m(T+1)/d)\,s .
\]
Indeed a row either projects nontrivially to $A$ or belongs to $B$. By the exterior estimate in~\S~2 the
nonzero ambient $k$-vectors have minimum length $\ge c_d\ell_1(\Lambda)^k$. Packing balls in this exterior
lattice gives the bound
\[
\#\{\text{marks in the common covolume range}\}\le C_d(1+s^{-k})^{\binom{d}{k}}.
\]
In fact, the radius of the exterior ball is $e^{-kmT/d}$, whereas the lower bound on the exterior minimum is
$c_d e^{-km(T+1)/d}s^k$. Their ratio is $O_d(s^{-k})$, independently of $T$. The square of the sum is
bounded by the multiplicity times the sum of squares. The displayed weight is integrable in the marked
squared norm uniformly in $T$ for fixed block inputs. For instance use classical rapid decrease on Siegel
sets for smooth compact-finite cuspidal automorphic eigenforms~\cite{MS}. In reduction coordinates the
inverse minimum grows at most polynomially in the standard height, and on a fixed finite cover one uses
finitely many such sets. Thus $G_T$ belongs to $L^2$.

To check nonvanishing, retain a compact set of block shapes with positive marked squared mass, independent
of $T$. There the bottom lattice has last minimum $O(\exp(-mT/d))$ and the projected upper minimum is $\gg
\exp(kT/d)$. Every other rank $k$ primitive mark contains a row outside $B$. Its last minimum is at least
that projected minimum, and its other $k-1$ minima are bounded below by a constant times $\exp(-mT/d)$. The
covolume comparison in~\S~2 puts it outside the entire support range for large $T$. Hence this region
contributes without cancellation. Every point of the support of $G_T$ has a rank $k$ sublattice of covolume
$\le \exp(-kmT/d)$ and therefore $\ell_1\le C_d\exp(-mT/d)$. After normalization the mass escapes entirely
as $T$ grows. For varying levels take $T$ large enough separately at each level.

Finally, integrating $G_T$ against itself unfolds one factor to the marked $F_T$. Absolute convergence
follows by the same multiplicity bound and Cauchy--Schwarz. Since $F_T$ is independent of the real radical
variables with labels held fixed, this pairing would vanish by cuspidality of $G_T$. One may use a full
period-$N$ cell to make this last assertion sheet by sheet. Its squared norm is positive, so $G_T$ has a
nonzero constant term. This proves the precise limitation of the example.

\subsection{A simultaneous construction on complete flags}\label{sec:15.3}

There is an elementary construction for $e=dh$ with any $h\ge 1$, requiring no lower rank automorphic form.
In contrast to a single zero label, it gives exact functions on the cover, compactly supported for each
cutoff. Use any finite set $S$ of primes $p\ge 11$ and any $h_p\ge 1$ with $N=\prod p^{d h_p}$.

For each $p$ choose $d$ even primitive multiplicative characters $\chi_i$ modulo $p^h$ whose product is
trivial. For $h=1$ take a generator of the character group modulo signs. For $h\ge 2$ a generator of that
same quotient character group has conductor $p^h$. Use inverse pairs for even $d$ and additionally powers
$1,1,-2$ of a generator for a triple if $d$ is odd. All are primitive, including the $-2$ power since $p$ is
odd and the order at $h=1$ exceeds two. Extend by zero off units.

Take a complete primitive flag in a row lattice and an adapted basis whose last $j$ rows give the rank $j$
mark. For each $p$ put $h=h_p$ and take the coordinates $X_i$ of a line generator modulo $p^{dh}$.
On the support write
\[
X_i=p^{(d-i)h}\tilde r_i,\qquad \tilde r_i\in(\Z/p^{ih}\Z)^\times,\qquad
r_i=\tilde r_i\bmod p^h .
\]
Set $f_p(X)=\prod_i\chi_i(r_i)$ there and zero unless all the indicated valuations occur exactly.
The higher $(i-1)h$ digits of each unit $\tilde r_i$ are free. A scalar unit has no effect.
Upper triangular integral basis changes preserving the flag have diagonal signs. Earlier coordinates mixed
into a later one have at least $h$ extra digits of divisibility. Thus the function is intrinsic. Its last
reduction trace is zero by variation of $X_1$ and primitivity of $\chi_1$, normalizing the unit last
coordinate. The first $i$ with smallest valuation among the upper $d-j$ coordinates is $d-j$, giving
$\ell=jh$ at every rank $j$.

For column coordinates $Y_i$ modulo $p^{dh}$ the normalized Fourier transform is supported on
\[
Y_i=p^{(i-1)h}\tilde s_i,\qquad \tilde s_i\in(\Z/p^{(d-i+1)h}\Z)^\times,\qquad
s_i=\tilde s_i\bmod p^h .
\]
There it equals a common phase times $\prod_i\chi_i(s_i)^{-1}$, independently of the higher digits of
$\tilde s_i$. Indeed summing the extra $(i-1)h$ digits of $\tilde r_i$ forces $p^{(i-1)h}\mid Y_i$.
The remaining primitive Gauss sum vanishes on nonunits and has
modulus $p^{h/2}$ on units. To check this, multiplication by a unit congruent to one at the previous level
with nontrivial character kills each nonunit frequency, using any nontrivial character value for $h=1$.
Unit substitution and Plancherel give the modulus. The digit counts and the $d$ such moduli cancel the
factor $p^{-d^2h/2}$. This is exactly $J$ on these inputs.

On a supported line choose a triangular basis matrix for its preimage, with diagonal $p^{(d-1)h}$
throughout. Choose any unit lift $u_i$ of $r_i^{-1}$ modulo $p^h$. Take row $i$ congruent modulo $p^{dh}$
to $p^{(i-1)h}u_i X$. Earlier entries vanish modulo this modulus, and the diagonal has the stated residue.
Choose those entries exactly zero and the diagonal exactly as prescribed. Its determinant gives the entire
index, hence it is a basis. The coefficient column defining the incoming hyperplane has
$\tilde s_i=u_i\bmod p^{(d-i+1)h}$ and $s_i=r_i^{-1}$. The transform therefore agrees with the source
function up to its common phase. After normalization all successive one-dimensional quotient lengths of the flag are
unchanged by the triangular matrix. At other primes this matrix has common unit diagonal and upper
triangular shape, preserving their functions.

Conversely the supported hyperplanes have the same zero displacements at every rank. Indeed on the last $j$
rows the least column valuation is $(d-j)h$, giving preimage index $p^{jh}$. By inverse reversal zero
displacement for every rank forces exactly the original row valuations. The minimum among the first $i$
entries has to be $(d-i)h$ for each $i$, a strictly decreasing list. Both sides therefore vanish together
off support.

Multiply the product of these line functions by a nonzero smooth compactly supported function of the
logarithms of the successive flag quotient lengths, with their sum zero. Use a support on which those
lengths, in row order, decrease by factors greater than a large $R$ at every step. For any vector whose
first nonzero coordinate is $i$, its projection perpendicular to the later rows has length at least the
$i$-th quotient length. Reducing each lift by the later rows gives basis lengths at most a fixed dimensional
constant times the corresponding quotient length. For sufficiently large $R$ the flag is therefore the
unique one determined by successive minima. Summing over flags gives a well-defined nonzero spherical
function on the line cover. The compact support in the scale variables and reduction of the triangular
coordinates imply compact support on that quotient. The identities just proved, with the bijection on flags,
give the full reversal and trace conditions. The shortest row tends uniformly to zero as $R$ grows because
the quotient lengths have product one. Normalization then gives escaping probabilities.

Again the function is independent of the upper unipotent coordinates on a marked flag. Unfolding its squared
norm against that flag sum gives a nonzero minimal-parabolic constant term. The construction shows why a
gain derived only from the ramified identities cannot handle this range, even with arbitrarily many distinct
ramified primes and genuine zero traces at both ends.

\subsection{The separate difficulty of unbounded depth}\label{sec:15.4}

Consider the family
\[
N_j=\bigg(\prod_{p\le j}p\bigg)^{dj+1}.
\]
Every positive exponent is coprime to $d$. Nevertheless every fixed prime is eventually ramified to depth
tending to infinity, and every fixed large prime window eventually has no supplier for any fixed $b$. Thus
pointwise nonresonance does not imply a uniform supply at bounded depth. No assertion about the existence
of a particular sequence of forms at
those levels is needed for it.

Even a very small nonzero height displacement can accompany a large loss of the gap. In a rank-one cut take
orthogonal blocks with bottom generator of length $t$ and projected upper lattice with orthogonal basis of
common length $s$, scaled to volume one. Give the line at $e=dh+1$ the generator $(p^h z,1)$, where $z$ is
the first upper basis direction in integer coordinates. The bottom intersection after the move is $p^{e-h}
B$ and the projected upper minimum is $p^h s$ before normalization. Thus
\[
\begin{aligned}
 \frac{D_{\mathrm{target}}}{D_{\mathrm{source}}}&=p^{2h-e}=p^{-(d-2)h-1},\\
 x_{\mathrm{target}}-x_{\mathrm{source}}&=-\frac{\log p}{d-1}.
\end{aligned}
\]
In particular no cutoff error estimate based on the displacement of $x$ alone proves uniform locality of the
gap. The weight cap in~\S~5.2 also depends on the maximum shift. Merely letting $b$ tend to infinity after
the maximum loses uniformity of the tail.

For identification the degree of the line cover is
\[
p^{(d-1)(e-1)}\frac{p^d-1}{p-1}.
\]
Fixed-$p$ extraction of~\eqref{eq:8.6} at diverging depth therefore has no fixed finite endpoint cover. The
cleared matrices would also exceed the polynomial height bound of the cone argument at fixed radius. Giving
the newvectors a large real energy with no relation to their conductors supplies no missing inequality.

A short relation still exists. At a fixed ramified $p$ use the zero sum of the hyperplane values over the
lifts of the preceding hyperplane. Pull back by reversal. Besides the original frame the other lifts give
distinct neighbors of relative type $(1,0,\ldots,0,-1)$. In fact the corresponding index-$p^e$ preimages
have intersection of index $p$ in each. For $e\ge 2$ put the first equation in the form $z_d=0$ modulo
$p^e$. The second adds $p^{e-1}$ times a nonzero linear form on the first $d-1$ coordinates modulo $p$. For
$e=1$ use two independent equations. The number of lifts including the original is $r=p^{d-1}$ for $e\ge
2$ and $(p^d-1)/(p-1)$ for $e=1$.

For an unmarked frame $x\in X$ let $\mathcal N_p(x)$ be the full list of neighbors of type
$(1,0,\ldots,0,-1)$ at $p$, standard elsewhere, as in~\S~1.2 on $X$. Put
\[
 (T_p\varphi)(x)=\sum_{y\in\mathcal N_p(x)}\varphi(y).
\]
For the projected squared mass $\nu$ and every nonnegative $\varphi\in C_c(X)$ we have
\[
 \int_X\varphi\,d\nu\le (r-1)\int_X T_p\varphi\,d\nu .
\]
Indeed the marked value is minus the sum of its $r-1$ siblings. Apply Cauchy--Schwarz, multiply by the
test at the source and interchange the two members of each ordered sibling pair in the integral.
For each fixed mark the siblings project to distinct members of $\mathcal N_p(x)$, so the full sum
bounds their contribution after forgetting the mark. Both projections of this fixed correspondence are
proper finite covers, hence $T_p\varphi\in C_c(X)$. The inequality therefore passes to vague limits
at fixed $p$ and $r$, even when $e\ge2$ tends to infinity. This is domination of Radon measures,
$\nu\le(r-1)T_p^*\nu$, and consequently for every Borel set $E$
\[
 \nu(E)\le (r-1)\int_X\sum_{y\in\mathcal N_p(x)}\ind_E(y)\,d\nu(x).
\]
This is much weaker than a preserved unit-mass coupling. In particular it is satisfied by the examples
in~\S\S~15.2--15.3.

\subsection{Scope of the conclusions}\label{sec:15.5}

Theorem~1 is uniform for every $0<r\le1$, including below any level-dependent scale. It remains open
whether tightness holds if the fixed exponent bound $b$ in (S) is replaced by a growing cap $(\log P)^a$
for any fixed $a>0$, with the same prime count and nonresonance condition. Even this weaker supply
condition fails for the levels $N_j$ of~\S~15.4, as one sees by fixing the window and letting $j\to\infty$.

Theorem~3 identifies the surviving mass under (B), including the allowed sparse exceptions of arbitrary
depth. The real argument of~\S\S~7.3--7.6 needs a finite distribution of the actual exterior-vector
lengths. Mass lost at infinity
gives no such distribution. Thus the argument cannot give tightness by itself.

In particular, tightness for general $d$-th-power-free levels in composite dimension remains open here when
interior resonances deprive some cut of a sufficient supply of primes. The example $d=4$, $e=2$, $k=2$
illustrates the difficulty. Nonescape at arbitrary depth also remains open, even for families in which each
positive exponent is coprime to $d$. The examples in~\S\S~15.2--15.3 satisfy the local identities on the
entire line cover. Their nonzero constant terms leave open the possibility that cuspidality together with
the remaining spectral equations prevents escape.

\section*{Finite computations}
The accompanying program \texttt{verify.py} reads \texttt{main.tex} in the same directory.
It compares the active text of each part with a stored digest and uses parameters from the
formulas in exact integer and rational calculations. Its 22 groups include this source check
and finite tests of incidence, mixed marginals, flag counts, signed boundary coefficients,
localization, weighted shifts, radial weights and resonance constructions. The proofs are
independent of these computations. The tests establish no uniform analytic estimate, limiting
argument, representation-theoretic input or measure classification.

\section*{Acknowledgments}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}